\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,longtable,array}
\usepackage[colorlinks=true,linkcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\cG}{\mathcal G}
\newcommand{\cC}{\mathcal C}
\newcommand{\bd}{\partial_0}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\hull}{hull}

\newcommand{\fr}{\operatorname{fr}}
\newcommand{\cB}{\mathcal B}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}
\newcommand{\cD}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\bi}{\partial_\infty}
\newcommand{\nn}{\mathsf n}
\newcommand{\sG}{\mathsf G}
\newcommand{\sE}{\mathsf E}
\newcommand{\nd}{\beta}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\area}{area}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\inte}{int}
\numberwithin{equation}{section}

\title{The Weyl problem in hyperbolic space and the rigidity of circle domains}
\author{Tejasvi Singh Tomar}
\date{}
\hypersetup{pdftitle={The Weyl problem in hyperbolic space and the rigidity of circle domains}}
\begin{document}
\begin{abstract}
Luo and Wu conjectured that every complete planar surface of curvature at least $-1$ is isometric to the boundary of a closed convex set in hyperbolic $3$-space whose ideal boundary has only points and round discs as components, uniquely up to isometries. The uniqueness fails in general. We prove the conjecture for surfaces with at most countably many ends, without regularity assumptions; the existence is also due to Zhao. Moreover, all isometries from the boundary of such a set onto the boundaries of such sets are induced by isometries of the space if and only if the complement of its ideal boundary is a conformally rigid circle domain. We also show that the gluing maps of the convex hulls of Jordan curves are exactly the conformal weldings of Jordan curves. For each such map the curves with this gluing map correspond bijectively, modulo M\"obius maps, to those with this welding. Hence, by a theorem of Hu and Liu, a Jordan curve is determined by the gluing map of its hull, up to isometries, if and only if it is conformally removable.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
\subsection{The problem}
Let $\cC$ be the set of all closed convex sets $K\subsetneq\HH^3$ of dimension at least two. The boundary $\partial K$ carries its path metric; if $K$ is contained in a plane, $\partial K$ is the double of $K$. It is a surface of curvature at least $-1$ in the sense of Alexandrov. For compact sets the metric determines the set: Alexandrov proved that every metric of curvature at least $-1$ on the sphere occurs, and Pogorelov and Milka~\cite{Pog73,Mil80} that the set is unique up to isometries of $\HH^3$. For surfaces that are not compact Alexandrov~\cite[Ch.~XII, Sec.~2]{Ale06} proved the existence: every complete surface of curvature at least $-1$ that is homeomorphic to a domain in the sphere is isometric to $\partial K$ for some $K\in\cC$. The set $K$ is far from unique. For every Jordan curve in $\Sph=\partial_\infty\HH^3$ the boundary of the convex hull consists of two hyperbolic planes, as Thurston observed. Hence each closed Jordan domain in $\Sph$ is the ideal boundary of a set $K$ for which $\partial K$ is isometric to the hyperbolic plane.

Luo and Wu proposed a condition at infinity under which the surface should determine the set. A closed subset of $\Sph$ is of \emph{circle type} if each of its components is a point or a closed round disc. They conjecture~\cite[Conjecture~3]{LW24} that every complete planar surface of curvature at least $-1$ is isometric to $\partial K$ for a closed convex set $K$ whose ideal boundary $\bi K$ is of circle type, and that $K$ is unique up to isometries. For curvature $-1$, when $K$ is the convex hull of $\bi K$, both parts of the conjecture appear already in the work of Luo, Sun and Wu~\cite[Conjectures~1.5 and~1.6]{LSW}. The uniqueness does not hold for all surfaces~\cite[Thm.~1.5]{TomE}. In this paper we show that it holds if the complement of the ideal boundary is a conformally rigid circle domain, and that rigidity is equivalent to the stronger property that every isometry of the boundaries is induced by an isometry of the space. The uniqueness theorem behind this also gives a correspondence between the gluing maps of the hulls of Jordan curves and conformal weldings (Theorem~\ref{jw:thm:main}). The first result concerns the case of countably many ends, for which Luo and Wu wrote that they believe in the uniqueness~\cite[Sec.~1.2]{LW24}.

\begin{theorem}\label{r:thm:countable}
Let $S$ be a complete planar surface of curvature at least $-1$ with at most countably many ends. There is a set $K\in\cC$ of circle type such that $\partial K$ is isometric to $S$, and $K$ is unique up to isometries of\/ $\HH^3$. Moreover every isometry between $S$ and $\partial K$ is obtained from a given one by composition with an isometry of\/ $\HH^3$ that preserves $K$.
\end{theorem}
Isometries of $\HH^3$ that reverse the orientation are included, and they are necessary: a set $K$ and its mirror image have isometric boundaries. The results on which the proof depends are listed in Section~\ref{sec:quoted}.

The metric need not be smooth. For compact surfaces this is the theorem of Alexandrov, Pogorelov and Milka, which is an input of the proof; for compact sets with interior points~\cite[Cor.~1.3]{TomZ} contains a proof of the uniqueness by a different method. The existence for countably many ends is also contained in a theorem of Zhao~\cite[Thm.~1.1]{Zha26b}, and for curvature $-1$ in a theorem of Luo and Wu~\cite[Thm.~1.1]{LW24}.

The uniqueness follows from a more general theorem. A circle domain is \emph{rigid} if every conformal map from it onto a circle domain is a M\"obius map. He and Schramm~\cite{HS93} proved that a circle domain with countably many boundary components is rigid. We show that the convex set is determined whenever the complement of its ideal boundary is a rigid circle domain (Theorem~\ref{r:thm:A}), and that rigidity is also necessary if one asks that every isometry of the boundaries is induced by an isometry of $\HH^3$ (Theorem~\ref{r:thm:C}). Finally we describe all sets of circle type with a given non-compact boundary $S$: together with the orientation-preserving isometries from $S$, and up to orientation-preserving isometries of $\HH^3$, they correspond bijectively to the conformal maps of a domain that is associated with $S$ onto circle domains, up to M\"obius maps of the image (Theorem~\ref{r:thm:B}). Thus the theory of the Weyl problem with circles at infinity is parallel to that of circle domains, although the nearest point retraction from $\Sph\setminus\bi K$ to the surface $\partial K$ is in general not conformal.

\subsection{Definitions}
A closed set $X\subsetneq\Sph$ is of \emph{circle type} if each of its components is a point or a closed round disc of positive radius, different from $\Sph$. The empty set is allowed. Let $\cD(X)$ be the set of the discs, $U_X=\Sph\setminus X$, and let $r_D$ be the reflection in $\partial D$; the same letter denotes the reflection of $\HH^3$ in the plane over $\partial D$. Let $G_X$ be the group generated by all $r_D$, $D\in\cD(X)$, and
\begin{equation}\label{r:eq:L}
L_X=\Sph\setminus\bigcup_{g\in G_X}gU_X .
\end{equation}
For $K\in\cC$ let $\bi K\subset\Sph$ be the ideal boundary, the set of the limit points of $K$ at infinity, $S_1(K)$ the boundary of $\{d(\cdot,K)\le1\}$, $\pi_K\colon S_1(K)\to\partial K$ the nearest point projection, and $\cG^1_K\colon S_1(K)\to\Sph\setminus\bi K$ the homeomorphism that maps $x$ to the end of the exterior normal ray at $x$. The closed convex hull of $X\subset\Sph$ in $\HH^3$ is denoted by $\hull(X)$. A set $K\in\cC$ is of \emph{circle type} if $\bi K$ is. We write
\[
U_K=\Sph\setminus\bi K,\qquad x_K=(\cG^1_K)^{-1}\colon U_K\to S_1(K),\qquad r_K=\pi_Kx_K\colon U_K\to\partial K .
\]
Thus $U_K=U_X$ if $X=\bi K$ is of circle type. A \emph{circle domain} is a domain in $\Sph$ such that each component of its boundary is a point or a circle. A circle domain $U$ is \emph{rigid} if every conformal map from $U$ onto a circle domain is the restriction of a M\"obius map.

An isometry $A$ of $\HH^3$ with $A(K)=K'$ induces an isometry $\partial K\to\partial K'$ of the path metrics; if $K$ is flat, the sheets are determined by the sides of the plane. We have $Ax_K=x_{K'}A$, $A\pi_K=\pi_{K'}A$ and $Ar_K=r_{K'}A$. An isometry $I\colon\partial K\to\partial K'$ is \emph{induced} if it is equal to the isometry that belongs to some $A$ with $A(K)=K'$. The boundary $\partial K$ is oriented such that $r_K$, extended by the identity on $\bi K$, has degree one. Hence
\begin{equation}\label{r:eq:orient}
A\colon\partial K\to\partial K'\text{ preserves the orientation if and only if $A$ is a M\"obius map on }\Sph ,
\end{equation}
also for flat sets. In particular the exchange of the two sheets of a flat set reverses the orientation.

A \emph{complete planar surface of curvature at least $-1$} is a connected oriented surface $S$, homeomorphic to an open subset of $\Sph$, with a complete length metric of curvature at least $-1$ in the sense of Alexandrov. If $K\in\cC$ and $\partial K$ is connected, $\partial K$ is such a surface.

\subsection{Uniqueness}
\begin{theorem}\label{r:thm:A}
Let $K\in\cC$ have an ideal boundary of circle type, and let the circle domain $U_K$ be rigid. Then, for every $K'\in\cC$ whose ideal boundary is of circle type, every isometry $I\colon\partial K\to\partial K'$ of the path metrics is induced by an isometry $A$ of\/ $\HH^3$ with $A(K)=K'$.
\end{theorem}
Half-spaces, flat sets, compact sets and sets with one or two ideal points are included. The condition on $\bi K'$ cannot be omitted: if $E$ is a closed Jordan domain in $\Sph$ that is not a round disc, one component of $\partial\hull(\partial E)$ bounds a convex set with the ideal boundary $E$, and it is isometric to the boundary of a half-space. A plane is not of circle type, since its ideal boundary is a circle; for planes, whose boundary is the disjoint union of two hyperbolic planes, the statement is false.

\begin{corollary}\label{r:cor:classes}
The conclusion of Theorem~\textup{\ref{r:thm:A}} holds if $K,K'\in\cC$ are of circle type and $X=\bi K$ has one of the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $X$ has at most countably many components.
\item The frontier of $X$ has $\sigma$-finite length.
\item Every compact subset of the set of the point components of $X$ is CNED in the sense of~\cite{Nta23}.
\item The frontier of $X$ is conformally removable.
\end{enumerate}
\end{corollary}
\begin{proof}
In each case $U_X$ is rigid: (a) is a theorem of He and Schramm~\cite{HS93}, (b) is~\cite{HS94}, (c) is~\cite[Theorem~1.2]{Nta23}, and (d) is~\cite[Theorem~1.1]{OAIb}. The boundary of $U_X$ is the frontier of $X$ by Lemma~\ref{r:lem:conn}.
\end{proof}
In~(d) a closed set $E\subsetneq\Sph$ is \emph{conformally removable} if every homeomorphism of $\Sph$ that preserves the orientation and is conformal on $\Sph\setminus E$ is a M\"obius map.

\subsection{Realization}
Let $S$ be a complete planar surface of curvature at least $-1$ that is not compact. By Theorem~\ref{r:thm:alex} below there are $K_0\in\cC$ and an orientation-preserving isometry $I_0\colon S\to\partial K_0$. We call $(K_0,I_0)$ a \emph{realization} of $S$ and put
\begin{equation}\label{r:eq:cstar}
(S,c^*):=U_{K_0},\qquad r_0=I_0^{-1}r_{K_0}\colon(S,c^*)\to S .
\end{equation}
So $(S,c^*)$ is a domain in $\Sph$ together with the map $r_0$ to $S$, which is proper, of degree one, and has contractible fibres. A conformal map of $(S,c^*)$ is a conformal map of the domain $U_{K_0}$. If $K_0$ has interior points, $r_0$ can be replaced by a homeomorphism that is close to it (\cite[Lemma~25.1]{TomE}), and $c^*$ is then a conformal structure on $S$. A different realization changes $(S,c^*)$ by a quasiconformal map with a universal dilatation that is compatible with the maps $r_0$ up to a universal distance in $S$ (Proposition~\ref{r:prop:indep}). Whether $(S,c^*)$ is conformal to a circle domain does not depend on the realization.

\begin{definition}\label{r:def:adapted}
Let $(K_0,I_0)$ be a realization of $S$, let $X'$ be of circle type, and let $i\colon(S,c^*)\to U_{X'}$ be a conformal homeomorphism. A triple $(w,K',J)$ is \emph{adapted} to $i$ if the following holds.
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item\label{r:A1} $w$ is a quasiconformal homeomorphism of $\Sph$ whose Beltrami coefficient is zero almost everywhere on $L_{X'}$, and for $D\in\cD(X')$ the set $w(D)$ is a closed round disc and $w\,r_D\,w^{-1}=r_{w(D)}$.
\item\label{r:A2} $K'\in\cC$, $\bi K'=w(X')$, and $J\colon S\to\partial K'$ is an orientation-preserving isometry.
\item\label{r:A3} There is a constant $C$ with
\[
d_{\partial K'}\bigl(r_{K'}(w\,i(z)),\,J\,r_0(z)\bigr)\le C\qquad(z\in(S,c^*)) .
\]
\end{enumerate}
\end{definition}

\begin{theorem}\label{r:thm:R}
There are universal constants $q_0$ and $C_0$ with the following property. Let $S$ be a complete planar surface of curvature at least $-1$ that is not compact, $(K_0,I_0)$ a realization of $S$, $X'$ of circle type and $i\colon(S,c^*)\to U_{X'}$ a conformal homeomorphism. Then there is a triple $(w,K',J)$ that is adapted to $i$, where $w$ is $q_0$-quasiconformal and~\textup{\ref{r:A3}} holds with $C=C_0$. In particular $S$ is isometric to $\partial K'$, and $\bi K'$ is of circle type.
\end{theorem}

Let $\mathcal S(S)$ be the set of conformal homeomorphisms $i$ from $(S,c^*)$ onto circle domains, where $i$ and $Mi$ are identified for M\"obius maps $M$. Let $\mathcal R(S)$ be the set of pairs $(K',J)$, where $K'\in\cC$ is of circle type and $J\colon S\to\partial K'$ is an orientation-preserving isometry, and where $(K',J)$ and $(A(K'),AJ)$ are identified for orientation-preserving isometries $A$ of $\HH^3$.

\begin{theorem}\label{r:thm:B}
Let $S$ be a complete planar surface of curvature at least $-1$ that is not compact. For every pair $(K',J)$ in $\mathcal R(S)$ there are $i$ and $w$ such that $(w,K',J)$ is adapted to $i$. The class of $i$ depends only on that of $(K',J)$, and this defines a bijection $\mathcal R(S)\to\mathcal S(S)$.
\end{theorem}

\begin{theorem}\label{r:thm:C}
Let $K\in\cC$ be of circle type. The following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every isometry from $\partial K$ onto the boundary of a set of circle type in $\cC$ is induced by an isometry of\/ $\HH^3$.
\item The circle domain $U_K$ is rigid.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{r:thm:exist}
Let $S$ be a complete planar surface of curvature at least $-1$ that is not compact. There is a set $K'\in\cC$ of circle type with $\partial K'$ isometric to $S$ if and only if $(S,c^*)$ is conformal to a circle domain.
\end{theorem}

\begin{remark}[all surfaces]\label{r:rem:koebe}
$(S,c^*)$ is a domain in $\Sph$. By the theorem that every domain in $\Sph$ is conformal to a circle domain~\cite[Theorem~1.1]{OAIa}, Theorem~\ref{r:thm:exist} shows that \emph{every} complete planar surface of curvature at least $-1$ is isometric to the boundary of a set of circle type. By Theorem~\ref{r:thm:unmarked} this set is not unique in general. Zhao~\cite{Zha26b} proved the existence if the conformal structure of $S$ itself is that of a circle domain. (In the proof of~\cite[Thm.~3.2]{Zha26b} for surfaces with two boundary curves a theorem of~\cite{LLR26} is used for a surface with two ends; one can use~\cite[Thm.~1.2]{TomE} there.) By Theorem~\ref{r:thm:exist} it follows that in this case also $(S,c^*)$ is conformal to a circle domain.
\end{remark}

Theorem~\ref{r:thm:B} is a statement on marked sets. For sets without a marking we have the following result; it is proved in Section~\ref{r:sec:unmarked}. A closed set $X\subsetneq\Sph$ is \emph{removable for quasiconformal homeomorphisms} if every homeomorphism of $\Sph$ that is quasiconformal on $\Sph\setminus X$ is quasiconformal on $\Sph$.
\begin{theorem}\label{r:thm:unmarked}
Let $K\in\cC$ be of circle type, $X=\bi K$. Suppose that the frontier of $X$ has positive area, or that $X$ is totally disconnected and not removable for quasiconformal homeomorphisms. Then there are uncountably many sets $K'\in\cC$ of circle type, no two of which are related by an isometry of\/ $\HH^3$, such that $\partial K'$ is isometric to $\partial K$. If $K=\hull(X)$, these sets $K'$ are hulls of sets of circle type.
\end{theorem}

\subsection{Jordan curves}\label{jw:sec:intro}
Theorem~\ref{r:thm:B} concerns sets of circle type. For the hulls of Jordan curves there is a similar correspondence, in which the circle domains are replaced by the complements of Jordan curves.

Let $\Delta$ be the unit disc and $G_\Delta$ the group of M\"obius transformations that preserve $\Delta$. For an oriented Jordan curve $C\subset\Sph$ let $\Omega^+$ be the component of $\Sph\setminus C$ on the left of $C$ and $\Omega^-$ the other one. As in~\cite[Sec.~1.3]{TomE}, the boundary of $\hull(C)$ has the two components $\partial^\pm\hull(C)=r_C(\Omega^\pm)$, the two sheets of the double if $C$ is a round circle. Isometries $\iota^\pm\colon\Delta\to\partial^\pm\hull(C)$ extend to homeomorphisms $\theta^\pm\colon\partial\Delta\to C$ \cite[Prop.~18.2(a)]{TomE}, and we choose them such that $\theta^\pm$ preserve the orientations. The \emph{gluing map} of $C$ is $\Phi_C=(\theta^-)^{-1}\theta^+$. Let $R^+\colon\Delta\to\Omega^+$ be conformal and $R^-\colon\Delta\to\Omega^-$ anticonformal; by the theorem of Carath\'eodory they extend to the closed disc, with boundary maps that preserve the orientations. The \emph{conformal welding} of $C$ is $\varphi_C=(R^-)^{-1}R^+$ on $\partial\Delta$. Both maps are orientation-preserving homeomorphisms of $\partial\Delta$, determined by $C$ up to $f\mapsto gfk$ with $g,k\in G_\Delta$. We call the double cosets $G_\Delta\Phi_CG_\Delta$ and $G_\Delta\varphi_CG_\Delta$ the \emph{gluing class} and the \emph{welding class} of $C$. They do not change if $C$ is replaced by its image under a M\"obius transformation, that is, under an orientation-preserving isometry of $\HH^3$.

For an orientation-preserving homeomorphism $f$ of $\partial\Delta$ let $\mathcal Y(f)$ be the set of oriented Jordan curves with gluing class $G_\Delta fG_\Delta$, and $\mathcal W(f)$ the set of oriented Jordan curves with welding class $G_\Delta fG_\Delta$, both modulo M\"obius transformations. A closed set $L\subsetneq\Sph$ is \emph{removable} if every homeomorphism of $\Sph$ that is conformal on $\Sph\setminus L$ is a M\"obius transformation~\cite[Sec.~1.4]{TomE}. A quasiconformal (qc) map is conformal on $Y$ if its Beltrami coefficient vanishes almost everywhere on $Y$, which is an empty condition if $Y$ has zero area. The map $r_Y$ is the retraction onto $\partial\hull(Y)$.

\begin{theorem}\label{jw:thm:main}
Let $f$ be an orientation-preserving homeomorphism of $\partial\Delta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $f$ is the gluing map of an oriented Jordan curve if and only if it is the conformal welding of an oriented Jordan curve.
\item Let $Y$ be an oriented Jordan curve with gluing class $G_\Delta fG_\Delta$ and $S=\partial\hull(Y)$. There are a qc homeomorphism $p$ of\/ $\Sph$ that is conformal on $Y$ and an orientation-preserving conformal homeomorphism $P\colon S\to\Sph\setminus p(Y)$ such that $d_S(r_Y(z),P^{-1}p(z))$ is bounded for $z\in\Sph\setminus Y$. The class of $p(Y)$ modulo M\"obius transformations does not depend on the choice of $(p,P)$, and $[Y]\mapsto[p(Y)]$ defines a bijection $\kappa\colon\mathcal Y(f)\to\mathcal W(f)$. One can choose $p$ to be $q_3$-qc with a universal constant $q_3$.
\item An oriented Jordan curve $Y$ is determined by its gluing class up to orientation-preserving isometries of\/ $\HH^3$ if and only if $Y$ is removable. If $Y$ is not removable, there are continuum many classes of oriented Jordan curves modulo M\"obius transformations with the gluing class of $Y$.
\end{enumerate}
\end{theorem}
Part~(c) is the analogue for gluing maps of the theorem of Hu and Liu~\cite[Thms.~1.1 and~1.6]{HL26} for conformal weldings, and its proof uses that theorem. Bonsante, Danciger, Maloni and Schlenker asked whether the gluing map determines a quasicircle~\cite[Sec.~1.2]{BDMS}; this was answered in~\cite[Thm.~1.4]{TomE}. Quasicircles are removable, so part~(c) contains that answer, and it shows that removability is exactly the condition. Curves of positive area are not removable~\cite[Lemma~2.3(a)]{TomE}; for them the injectivity of $\kappa$ rests on Theorem~\ref{u:thm:main}. That every quasisymmetric map is the gluing map of a quasicircle is~\cite[Thm.~A]{BDMS}.

\subsection{Surfaces homeomorphic to the plane}\label{d:sec:intro}
If $\partial K$ is homeomorphic to the plane, the ideal boundary of $K$ is connected, and the conformal type of the surface decides whether it is a point.
\begin{theorem}\label{r:thm:type}
Let $K\in\cC$ and let $\partial K$ be homeomorphic to the plane. Then $\partial K$, with the conformal structure of its path metric, is conformal to $\C$ if and only if $\bi K$ is a point.
\end{theorem}
\begin{corollary}\label{r:cor:disc}
Let $S$ be a complete surface of curvature at least $-1$ that is homeomorphic to the plane. There is a set $K\in\cC$ with $\partial K$ isometric to $S$ whose ideal boundary is a closed round disc if $S$ is conformal to the unit disc, and a point if $S$ is conformal to $\C$. It is unique up to isometries of\/ $\HH^3$, and every isometry between the boundaries of two such sets is induced by an isometry of\/ $\HH^3$.

If the metric of $S$ is smooth with curvature larger than $-1$, then $S$ has a smooth proper isometric embedding into $\HH^3$ whose limit set at infinity is a round circle in the first case and a point in the second. Among the proper $C^2$ isometric embeddings with this property it is unique up to composition with isometries of\/ $\HH^3$.
\end{corollary}
Theorem~\ref{r:thm:type} is contained in a criterion of Zhao~\cite[Prop.~2.8]{Zha26b} for all closed convex sets whose ideal boundary has finitely many components, with a reference to~\cite[Prop.~4.2]{Zha26a} for the proof; we give a self-contained proof in Section~\ref{d:sec:disc}. The existence in Corollary~\ref{r:cor:disc} is contained in~\cite[Thms.~1.1 to~1.3]{Zha26b}, and the uniqueness is also stated there, with a reference to~\cite{LLR26} and~\cite{Zha26a}; see Section~\ref{sec:rel1}. Here it is that of Theorem~\ref{r:thm:countable}. For smooth metrics on the disc whose curvature lies in a compact subset of $(-1,0)$ and has bounded derivatives Mesbah~\cite[Thm.~1.4]{Mes25} proved the existence for every prescribed Jordan curve at infinity. The second part of the corollary answers Questions~4.9 and~4.11 of Schlenker~\cite{Sch20} for smooth metrics and proper embeddings.

\subsection{Relation to earlier work}\label{sec:rel1}
For convex hulls of finite sets the uniqueness is a theorem of Rivin~\cite{Riv93}. Luo, Luo, Rao and Zhao~\cite[Thms.~3.1 and~1.5]{LLRZ26} proved it for the hulls of countable closed sets, by an index argument, and for the hulls of the unions of the complement of an open round disc and a closed discrete subset of this disc, by a maximum principle. For closed convex sets with ideal boundaries of circle type with countably many components the uniqueness is formulated by Zhao~\cite[Thm.~1.1]{Zha26a}; the author of that preprint notes in the third version that the proof given there is incomplete. If the ideal boundary of $K$ is NED, that is, a null set for extremal distances in the sense of Ahlfors and Beurling, $K$ is determined among all sets in $\cC$ by the metric of its boundary~\cite[Thm.~1.2]{TomE}. A set that contains a disc is not NED, and the methods of~\cite{TomE} need that $\bi K$ has area zero.

The existence of a set of circle type for every $S$ is related to the conjecture of Koebe that every domain in $\Sph$ is conformal to a circle domain. Luo and Wu~\cite[Thm.~1.1]{LW24} proved that for curvature $-1$ it is equivalent to this conjecture, and Zhao~\cite[Thm.~1.1]{Zha26b} proved the existence for all $S$ that are conformal to a circle domain. The conjecture of Koebe is proved in~\cite[Thm.~1.1]{OAIa}, where also the consequence for surfaces of curvature $-1$ is stated~\cite[Cor.~8.1]{OAIa}. Theorem~\ref{r:thm:exist} gives a different derivation of the existence from this conjecture, in terms of the domain $(S,c^*)$; see Remark~\ref{r:rem:koebe}.

The rigidity of circle domains is known under several conditions~\cite{HS93,HS94,NY20,Nta23}, among them the conformal removability of the boundary~\cite[Thm.~1.1]{OAIb}. The converse of the last statement does not hold: Rajala~\cite{Raj24} constructed a rigid circle domain whose boundary is not removable. So the exact condition in Theorem~\ref{r:thm:C} is not a removability condition for $\bi K$. Among all sets in $\cC$, and not only those of circle type, the exact condition for convex hulls is that $\bi K$ is NED~\cite[Thm.~1.3]{TomE}.

\subsection{Method}
Let $K$ be of circle type and suppose that $\bi K$ contains discs and that $K$ is not a half-space. We remove from $K$ the open half-spaces over these discs and reflect the remaining set in the planes over the discs. The union $\widetilde N$ of all images under the group generated by the reflections is again a closed convex set, and its boundary consists of copies of $\partial K$ (Proposition~\ref{r:prop:tilde}). This is the analogue of the reflection of a circle domain in its boundary circles, which was used by He and Schramm~\cite{HS94} and by Bonk, Kleiner and Merenkov~\cite{BKM09}. The ideal boundary of $\widetilde N$ has no interior points, but it can have positive area.

Let $I\colon\partial K\to\partial K'$ be an isometry. By~\cite[Thm.~25.2]{TomE} it is close to a quasiconformal homeomorphism between the complements of the ideal boundaries. If the circle domain of $K$ is rigid, this map extends to a quasiconformal homeomorphism $F$ of $\Sph$ that is equivariant for the reflections and conformal almost everywhere on $\bi\widetilde N$ (Lemma~\ref{r:lem:ext}). Part~\ref{part:unique} contains the rigidity theorem that is applied to $\widetilde N$: if the ideal boundary of a convex set $N$ has no interior points and an isometry of the boundaries is at bounded distance from the extension of a quasiconformal homeomorphism of $\Sph$ that is conformal almost everywhere on $\bi N$, the isometry is induced by an isometry of $\HH^3$ (Theorem~\ref{u:thm:main}). For this we cut two convex sets with isometric boundaries at a large distance $R$, join the compact pieces by a path of metrics that changes only near the cut, and estimate the displacement near a fixed point, as in~\cite{TomE}. In~\cite{TomE} the estimate is based on the small area of a neighbourhood of the ideal boundary. Here the area can be positive. We show that in most directions of $\bi N$ the two pieces are almost congruent near the cut, because the map is almost conformal there on the scale $e^{-R}$, and that the other directions have small total area. One needs also that the auxiliary changes of the metrics preserve the conformality at infinity. This is deduced from the theorem of J\"orgens on convex solutions of $\det\Hess\phi=1$.

For the realization (Theorem~\ref{r:thm:R}) we start with an arbitrary convex set $K_0$ whose boundary is $S$, truncate it at a finite distance from the hull of its ideal boundary and smooth it. The metrics of these smooth sets are realized over a given circle domain by the theorems of~\cite{TomB} for curvature larger than $-1$. Their uniqueness part makes the realizations invariant under the reflections, and the discs remain round in the limit.

\subsection{Quoted results and open questions}\label{sec:quoted}
The proofs depend on two preprints of the author, \cite{TomB} and~\cite{TomE}, which are not yet refereed, and on the results that are quoted there, among them the author's paper~\cite{TomZ} on compact manifolds with convex boundary. From~\cite{TomE} we use mainly the comparison map~\cite[Thm.~25.2]{TomE}, large parts of the proof of its Theorem~1.2 and, for Theorem~\ref{jw:thm:main}, the model of the hull boundary and the realization theorem~\cite[Thms.~34.1 and~35.1]{TomE}; from~\cite{TomB} the existence and uniqueness of realizations with a prescribed Beltrami coefficient~\cite[Thm.~1.17]{TomB} and tools for paths of metrics. Part~(c) of Theorem~\ref{jw:thm:main} uses the preprint of Hu and Liu~\cite{HL26}. The theorem of He and Schramm on circle domains with countably many boundary components~\cite{HS93} is used for Theorem~\ref{r:thm:countable}, where the general case of the conjecture of Koebe is not needed. Their theorems~\cite{HS93,HS94} are also used for Corollary~\ref{r:cor:classes}, and for simple cases in the proofs of Theorems~\ref{r:thm:B} and~\ref{r:thm:C}. The existence of a realization, without a condition at infinity, is the theorem of Alexandrov (Theorem~\ref{r:thm:alex}); for its formulation in this generality we refer to~\cite[Sec.~1.1]{Zha26b}. The theorems of~\cite{OAIa,OAIb,Zha26b} are used only in Corollary~\ref{r:cor:classes}(d) and Remark~\ref{r:rem:koebe}, and~\cite{Zha26a} is not used.

If the circle domain of $K$ is not rigid, there are a set $K'$ of circle type and an isometry of the boundaries that is not induced. The theorem does not exclude that $K'=K$, with an isometry of $\partial K$ that is not induced. It is not known in general whether $K'$ can be chosen such that it is not the image of $K$ under an isometry of $\HH^3$. Theorem~\ref{r:thm:unmarked} gives such sets in two cases. It would also be interesting to describe the domain $(S,c^*)$ in terms of the metric of $S$ for variable curvature, as in Remark~\ref{r:rem:hyp} for curvature $-1$.

\subsection{Organization}
Part~\ref{part:unique} contains the proof of Theorem~\ref{u:thm:main}. Part~\ref{part:circle} contains the proofs of the theorems of this introduction. Its Sections~\ref{r:sec:top} to~\ref{r:sec:unique} concern the uniqueness, and Sections~\ref{r:sec:exist} to~\ref{r:sec:unmarked} the realization, the bijection and the criterion. The reader who is interested in circle type sets can begin with Part~\ref{part:circle} and use Theorems~\ref{u:thm:map} and~\ref{u:thm:main} as given. Section~\ref{jw:sec:jordan} contains the proof of Theorem~\ref{jw:thm:main} on Jordan curves, and Section~\ref{d:sec:disc} the proofs of Theorem~\ref{r:thm:type} and Corollary~\ref{r:cor:disc}.

\part{Rigidity of convex sets with a marking}\label{part:unique}
\section{Conventions}\label{u:sec:conv}
We write \cite{TomE} and \cite{TomB} for Paper~E and Paper~B. Their results are taken as proved there, and their notation is used. The table lists what is needed most.

\begin{center}\small
\begin{longtable}{>{\raggedright}p{3.7cm}>{\raggedright\arraybackslash}p{11cm}}
Symbol&Meaning\\\hline
$d$, $B(x,r)$&distance and open balls of $\HH^3$; the closed ball $\HH^3\cup\Sph$ is that of the projective model\\
$\cC$&the closed convex sets $K\neq\HH^3$ of dimension at least two\\
flat&contained in a plane; then $\partial K$ is formed with the double of $K$, see~\cite[Def.~3.1]{TomE}\\
$\bi K$, $\partial K$, $\bd K$&ideal boundary; boundary in $\HH^3$ with its path metric; $\bd K=\partial K\cup\bi K$, a sphere\\
$S_1(K)$, $\pi_K$&the boundary of $\{d(\cdot,K)\le1\}$; the nearest point projection $S_1(K)\to\partial K$\\
$\cG^1_K$, $x_K$, $r_K$&$\cG^1_K\colon S_1(K)\to\Sph\setminus\bi K$ maps $x$ to the end of the exterior normal ray at $x$, a homeomorphism by~\cite[Lemma~3.2]{TomE}; $x_K=(\cG^1_K)^{-1}$; $r_K=\pi_Kx_K$\\
$c_x$, $\area$, $o$&visual metric of $x\in\HH^3$ on $\Sph$; $\area$ refers to $c_o$ with a fixed point $o$\\
$p(z,R)$&the point at distance $R$ from $o$ on the ray $[o,z)$, $z\in\Sph$\\
$A(p)$&area of the path disc of radius one around $p$ in a boundary surface\\
$K_e\ge T$ on $\partial K$&the curvature bound of~\cite[Sec.~22.2]{TomE}; it depends only on the path metric\\
$\eta$-thin, $\sigma_p$, tip, tube&see~\cite[Sec.~25]{TomE}
\end{longtable}
\end{center}

\emph{Surfaces.} Distances in surfaces are path distances, with the value $\infty$ for points in different components. Boundary surfaces and the surfaces $S_1(K)$ are oriented as in~\cite[Lemma~3.3]{TomE}. For a flat set this means that each sheet is oriented by the normal on its side. A map to $\partial K$ is also regarded as a map to $\HH^3$, and convergence of points of boundary surfaces is that of~\cite[Sec.~3.3]{TomE}, which distinguishes the two sheets of a flat set.

\emph{Quasiconformal maps.} We write ``qc'' for quasiconformal. Qc maps preserve the orientation, and ``$q$-qc'' gives the bound of the dilatation. A qc map is \emph{conformal on} a measurable set $E$ if its Beltrami coefficient vanishes almost everywhere on $E$. On sets of zero area this is an empty condition. Qc maps and their inverses preserve null sets and are almost everywhere differentiable with invertible differential \cite[(Q8)]{TomE}. Consequently $w^{-1}$ is conformal on $w(E)$ if $w$ is conformal on $E$, and $w'w$ is conformal on $E$ if in addition $w'$ is conformal on $w(E)$.

\emph{Frames.} A map $W\colon\HH^3\to\HH^3$ \emph{belongs} to a qc homeomorphism $w$ of $\Sph$ if $w$ is $1$-normalized at $(x,W(x))$ for all $x$, see~\cite[Lemma~25.3]{TomE}. The map that belongs to $w_j$, $F$, $\dots$ is denoted by $W_j$, $W_F$, $\dots$. Two sets or points are \emph{$C$-close} if their distance is at most $C$, for sets in the sense of Hausdorff.

\emph{Constants.} $c,C>0$ may change from line to line. The quantities on which they depend are named; ``universal'' means a number.

\section{The uniqueness theorem}\label{u:sec:results}
\begin{theorem}\label{u:thm:main}
Let $N,N'\in\cC$ have interior points, and let $L=\bi N$ have no interior points in $\Sph$. Let $F$ be a qc homeomorphism of $\Sph$ with $F(L)=\bi N'$ that is conformal on $L$, and let $I\colon\partial N\to\partial N'$ be an orientation-preserving isometry of the path metrics with
\begin{equation}\label{u:eq:H}
\sup_{p\in\partial N}d(W_F(p),I(p))<\infty .
\end{equation}
Then there is an isometry $A$ of\/ $\HH^3$ with $A(N)=N'$ and $A=I$ on $\partial N$.
\end{theorem}
The boundaries may be disconnected, and the area of $L$ is arbitrary. The theorem gives one isometry for all components of $\partial N$. The version for flat sets is Theorem~\ref{u:thm:null}.

\begin{remark}\label{u:rem:hyp}
(a) The bound~\eqref{u:eq:H} is a bound in $\HH^3$ and does not control lifts to coverings. It is also not part of the hypotheses that $F$ maps the component of $\Sph\setminus L$ that belongs to a component $\Sigma$ of $\partial N$ to the one that belongs to $I(\Sigma)$. The second property follows, see Lemma~\ref{u:lem:sides}.

(b) If $L$ has zero area, conformality on $L$ is an empty condition. If $L$ has positive area, it cannot be omitted: by~\cite[Thm.~1.9]{TomE} there are sets that are not congruent and have isometric boundaries. Their comparison maps have different Beltrami coefficients on $L$.

(c) The boundary $\partial N$ may have planar components. A half-space is excluded, because its ideal boundary has interior points; the proof uses that $N$ is the closed convex hull of $\partial N$ (Lemma~\ref{u:lem:hullbd}).

(d) If $I$ reverses the orientation and the hypotheses hold for a map $F$ that is qc up to the orientation, we compose with a reflection of $N'$.
\end{remark}

\emph{Outline.} By an approximation (Section~\ref{u:sec:marked}) the theorem is reduced to sets with $K_e\ge T>0$. For these the sets $N$ and $N'$ are cut near a sphere of radius $R$, and the boundary metrics of the two cut sets are joined by a path of metrics. The displacement along the path is bounded by an energy with a weight of total mass of order one. If $L$ is null, the weight of the layer where the metric changes tends to zero. If $L$ has positive area, this is false. Then most points of the cut sphere see almost only $L$. Near them $F$ is close to a M\"obius transformation, because it is conformal on $L$, and the two cut spheres are almost congruent if both are cut in the same way (Section~\ref{u:sec:cut}). The strain is small there, and the remaining points have small total weight. All intermediate markings have to be conformal on the ideal boundary. This is proved by a result on conformal limits (Section~\ref{u:sec:closing}).

\subsection{Where Paper~E uses the NED property}\label{u:sec:list}
The proof of~\cite[Thm.~1.2]{TomE} for sets with NED ideal boundary uses this property, the connectedness of $\partial N$ that follows from it, and $\area(L)=0$ in the following places. The last column says what replaces them.

\begin{center}\small
\begin{longtable}{>{\raggedright}p{3.5cm}>{\raggedright}p{5.2cm}>{\raggedright\arraybackslash}p{5.9cm}}
Place in \cite{TomE}&What is used&Replacement\\\hline
\cite[Prop.~24.1]{TomE}&NED of $\bi K'$, connectedness&not needed, $F$ is given\\
\cite[Thm.~25.2]{TomE}&$\partial K$ connected; the map extends to $\Sph$ by~\cite[Lemma~20.2]{TomE}&Theorem~\ref{u:thm:map} for each component; extension by Lemma~\ref{u:lem:glue}\\
\cite[Lemma~25.6]{TomE} to~\cite[Lemma~25.11]{TomE}&local isometry&also for homotheties, Theorem~\ref{u:thm:map}\\
\cite[Lemma~25.12]{TomE}&$\partial N$ connected, extension&Lemma~\ref{u:lem:relative}\\
\cite[Lemma~26.1]{TomE}&one base point&finitely many base points, Lemma~\ref{u:lem:disp}\\
\cite[Lemma~26.2]{TomE}&$\area(L)=0$: the mass of the layer is small&Lemmas~\ref{u:lem:weight} and~\ref{u:lem:bad}: the mass near bad directions is small\\
\cite[Lemma~27.1]{TomE}&$w(\bi N_*)$ is NED and does not separate $\Sph$&part of Definition~\ref{u:def:marked}; Lemmas~\ref{u:lem:marked}, \ref{u:lem:limit}\\
\cite[Thm.~27.2]{TomE}, Step~1&connectedness, extension, $4q$-qc&Proposition~\ref{u:prop:F0} and~\eqref{u:eq:FP}\\
\cite[Thm.~27.2]{TomE}, Step~7&the weighted sum over the cut sphere tends to $0$&symmetric cut and good points, Sections~\ref{u:sec:cut} to~\ref{u:sec:layer}\\
\cite[Sec.~29]{TomE}, beginning&no disc in $L$; one base disc&Lemma~\ref{u:lem:hullbd}; finitely many base points\\
\cite[Sec.~29]{TomE}, ``The second set''&core curves separate the side of $x_0$ from the other&Lemmas~\ref{u:lem:sides}, \ref{u:lem:second}\\
\cite[Prop.~31.1]{TomE}, Steps~4 and~7&$\area(L)=0$; \cite[Lemma~27.1]{TomE}&Lemma~\ref{u:lem:bad}; Lemma~\ref{u:lem:limit}; Proposition~\ref{u:prop:rough}\\
\cite[Sec.~31.2]{TomE}, Steps~3 and~4&$\eps_R\to0$; hull of $\partial N$&Theorem~\ref{u:thm:UT}\\
\cite[Prop.~32.1]{TomE}, Step~5&property (D) for the limit&Proposition~\ref{u:prop:first}\\
End of~\cite[Thm.~1.2]{TomE}&$\partial K'$ connected&Lemma~\ref{u:lem:hullbd}
\end{longtable}
\end{center}

\begin{lemma}\label{u:lem:hullbd}
Let $N\in\cC$ have interior points.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\bi N\neq\emptyset$, every component of $\partial N$ is non-compact.
\item If $\bi N$ has no interior points in $\Sph$, $N$ is the closed convex hull of $\partial N$, and every point of $\bi N$ is a limit of points of $\partial N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A compact component of $\partial N=\bd N\setminus\bi N$ is open and closed in the sphere $\bd N$. So it is $\bd N$, and $\bi N=\emptyset$.

(b) If $p\in\inte N$ is not in the closed hull of $\partial N$, there is an open half-space that contains $p$ and does not meet $\partial N$. It is connected and therefore contained in $N$, and $\bi N$ contains a disc, a contradiction. If $\zeta\in\bi N$, there are $\zeta_j\in\Sph\setminus\bi N$ with $\zeta_j\to\zeta$, and $r_N(\zeta_j)\to\zeta$ by~\cite[Lemma~3.3]{TomE}.
\end{proof}
The set $\partial N$ is closed in $\HH^3$ and locally the graph of a Lipschitz function. Its components are therefore locally finite in $\HH^3$, and they can accumulate only at $\bi N$.

\section{Boundary values and gluing}\label{u:sec:glue}
\begin{lemma}\label{u:lem:W}
Let $w$ be a $q$-qc homeomorphism of $\Sph$, and let $W$ belong to it.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x_n\in\HH^3$ and $x_n\to\zeta\in\Sph$, then $W(x_n)\to w(\zeta)$.
\item Let $w_j$ be $q$-qc, $w_j\to w$ uniformly, and let $W_j$ belong to $w_j$. If $x_j\to x\in\HH^3$, all limit points of $W_j(x_j)$ have distance at most $C(q)$ from $W(x)$, and $W_j(x_j)$ is bounded.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\zeta_n$ be the end of the ray from $o$ through $x_n$. Then $\zeta_n\to\zeta$. By~\cite[Lemma~25.3]{TomE}(c),(d) and the stability of quasi-geodesics \cite[(S1)]{TomE} $W(x_n)$ has distance at most $C$ from the ray $[W(o),w(\zeta_n))$, and $d(W(o),W(x_n))\to\infty$. Since $w(\zeta_n)\to w(\zeta)$, the claim follows.

(b) $w_j$ is $1$-normalized at $(x_j,W_j(x_j))$, and the $w_j$ converge to a homeomorphism; so $W_j(x_j)$ is bounded. The $1$-normalization passes to limits. Hence $w$ is $1$-normalized at $(x,y)$ for each limit point $y$, and~\cite[Lemma~25.3]{TomE}(b) applies.
\end{proof}

The next lemma glues maps along the ideal boundary. Lemma~\cite[Lemma~4.1]{TomE} cannot be used directly. It needs curves of bounded length for the metric $t_{\Omega'}$, while a bound of a distance in $\HH^3$ gives no bound for path distances in $S_1(K')$, since other parts of this surface may be near.

\begin{lemma}[gluing]\label{u:lem:glue}
Let $K,K'\in\cC$, $L=\bi K$, $\Omega=\Sph\setminus L$, $L'=\bi K'$, $\Omega'=\Sph\setminus L'$. Let $G$ be a $q_G$-qc homeomorphism of $\Sph$ with $G(L)=L'$ that is conformal on $L$, and let $\phi\colon\Omega\to\Omega'$ be an orientation-preserving homeomorphism that is $q$-qc on each component. Let $\Phi=(\cG^1_{K'})^{-1}\phi\,\cG^1_K\colon S_1(K)\to S_1(K')$, and suppose $d(W_G(x),\Phi(x))\le C_3$ for all $x\in S_1(K)$. Then the map $\widehat\phi$ with $\widehat\phi=\phi$ on $\Omega$ and $\widehat\phi=G$ on $L$ is a $q$-qc homeomorphism of $\Sph$ that is conformal on $L$.
\end{lemma}
\begin{proof}
If $L=\emptyset$, nothing is to show. If $L$ is a point, so is $L'$, $\phi$ extends to a homeomorphism, and points are removable. Let $L$ have at least two points. Let $z\in\Omega$, $x=(\cG^1_K)^{-1}(z)$ and $y=\Phi(x)$. By~\cite[Lemma~3.2]{TomE} $\dist_{c_x}(z,L)\ge\frac\pi2$ and $\dist_{c_y}(\phi(z),L')\ge\frac\pi2$. Since $d(W_G(x),y)\le C_3$, $G$ is $d$-normalized at $(x,y)$ with $d=d(C_3)$. By the equicontinuity in~\cite[(Q2)]{TomE}, applied to $G^{-1}$, $\dist_{c_y}(G(z),L')\ge c_1>0$, where $c_1$ depends on $q_G$ and $C_3$.

We take half-space coordinates in which $\infty\in L'$. Let $y=(a,s)$ with $a\in\C$, $s>0$. Then $c_y=2s|d\xi|/(s^2+|\xi-a|^2)$. The points $G(z)$ and $\phi(z)$ have $c_y$-distance at least $c_1$ from $\infty$, so they lie in $\{|\xi-a|\le Cs\}$. They have $c_y$-distance at least $c_1$ from every $l\in L'\setminus\{\infty\}$, and $c_y\le2|d\xi|/s$. Therefore their Euclidean distance from $l$ is at least $cs$. With $d'(\xi)=\dist(\xi,L'\setminus\{\infty\})$ we get
\[
|\phi(z)-G(z)|\le C\min\bigl(d'(G(z)),d'(\phi(z))\bigr).
\]
Hence the homeomorphism $k=\phi G^{-1}$ of $\Omega'$ satisfies $|k(\xi)-\xi|\le Cd'(\xi)$ and $|k^{-1}(\xi)-\xi|\le Cd'(\xi)$. These are the two inequalities displayed in the proof of~\cite[Lemma~4.1]{TomE}. The rest of that proof uses only them, the choice of the coordinate and~\cite[(Q6)]{TomE}. It shows that $k$, extended by the identity on $L'$, is a qc homeomorphism of $\Sph$; it preserves the orientation, because it does so on $\Omega'\neq\emptyset$. Hence $\widehat\phi=kG$ is a qc homeomorphism. Since $\widehat\phi=G$ on $L$, \cite[Lemma~4.3]{TomE} gives $\mu_{\widehat\phi}=\mu_G=0$ almost everywhere on $L$. On $\Omega$ the dilatation is that of $\phi$. By~\cite[(Q6)]{TomE} $\widehat\phi$ is $q$-qc.
\end{proof}
In the applications of the lemma it is not known in advance that $\phi$ and $G$ map a component of $\Omega$ to the same component of $\Omega'$.

\section{The comparison map for several components and for homotheties}\label{u:sec:map}
For $K,K'\in\cC$ with interior points, a homeomorphism $I\colon\partial K\to\partial K'$ and sufficiently small functions $\eps,\eps'$ let $\Phi_0=\pi'^{-1}_{\eps'}I\pi_\eps\colon S_1(K)\to S_1(K')$ as in~\cite[Sec.~25]{TomE}. Here $\pi_\eps$ and $\pi'_{\eps'}$ are the homeomorphisms of~\cite[Lemma~25.1]{TomE}, which are close to $\pi_K$ and $\pi_{K'}$.

\begin{theorem}[comparison map]\label{u:thm:map}
Let $K,K'\in\cC$ have interior points, and let $I\colon\partial K\to\partial K'$ be an orientation-preserving homeomorphism that satisfies one of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $I$ multiplies the path metric by a number $\lambda\in[1/\sqrt2,\sqrt2]$. In this case let $q,C,D$ be universal.
\item $\partial K$ is a sphere, and~\cite[(I1)]{TomE} to~\cite[(I4)]{TomE} hold. In this case let $q,C,D$ depend on $\varpi_0,a_0$.
\end{enumerate}
Suppose that $\bi K\neq\emptyset$ or $\diam K\ge D$. If $\eps,\eps'$ are sufficiently small, the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are a set $Z\subset S_1(K)$ such that $Z$ and $Z'=\Phi_0(Z)$ are $C$-dense in each component of $S_1(K)$ and $S_1(K')$, and a homeomorphism $\Phi\colon S_1(K)\to S_1(K')$ that is $q$-qc on each component, with $\Phi=\Phi_0$ on $Z$ and path distance at most $C$ from $\Phi_0$. In particular $d(\Phi(x),I(\pi_K(x)))\le C$.
\item Every $z\in Z$ has a neighbourhood $E_z$ of diameter at most $C$, and different sets $E_z$ have distance at least $100$. On each component, for suitable lifts $\widetilde\Phi$, $\widetilde\Phi_0$ to the universal coverings of $S_1(K)\setminus Z$ and $S_1(K')\setminus Z'$, the distance of $\widetilde\Phi$ and $\widetilde\Phi_0$ for the hyperbolic metric is at most $C$ over $S_1(K)\setminus\bigcup E_z$.
\item The map $\phi=\cG^1_{K'}\Phi(\cG^1_K)^{-1}$ is $4q$-qc on each component of $\Sph\setminus\bi K$. If $\phi$ is the restriction of a $q_1$-qc homeomorphism $F$ of $\Sph$, then $d(W_F(p),I(p))\le C_1$ on $\partial K$ and $d(W_F(x),\Phi(x))\le C_1$ on $S_1(K)$, where $C_1$ depends on $C$, $q$ and $q_1$.
\end{enumerate}
\end{theorem}
\begin{proof}
In case~(ii) this is~\cite[Thm.~25.2]{TomE}. Let~(i) hold. If $K$ is compact, $S_1(K)$ is a sphere of diameter at least $D-2$, $K'$ is compact by Lemma~\ref{u:lem:hullbd}(a), since $\partial K'$ is compact, and its diameter is large as well: the path diameter of $\partial K'$ is at least $D/\sqrt2$, and it is at most $\pi\sinh(\diam K')$, because $K'$ is contained in a ball of radius $\diam K'$ and the nearest point projection of the sphere to $\partial K'$ does not increase lengths. So $\diam K'\ge D'$ for each given $D'$, if $D$ is larger than a number that depends on $D'$, and $D$ is chosen such that the lemmas of~\cite[Sec.~25]{TomE} apply to both sets. If $\bi K\ne\emptyset$, all components of $S_1(K)$ and $\partial K$ are non-compact by Lemma~\ref{u:lem:hullbd}(a). Let first $I$ be an isometry. We go through~\cite[Sec.~25]{TomE} and say what several components change.

\emph{Several components.} \cite[Lemma~25.1]{TomE} gives a homeomorphism $S_1(K)\to\partial K$. The proper homotopy in Step~(5) of its proof takes place in each component, so $\pi_\eps$ maps each component of $S_1(K)$ to the component of $\partial K$ under it with degree one. \cite[Lemma~25.4]{TomE} and~\cite[Lemma~25.5]{TomE} are local statements on $K$. If $K$ is thin at $p$ and no end of $\sigma_p$ is near, the part of $\partial K$ near $p$ is an annulus and lies in one component. \cite[Lemma~25.6]{TomE} and~\cite[Lemma~25.7]{TomE} concern path discs. The sets $Z$ and $E_z$ are defined by path distances in $S_1(K)$, and $Z$ is locally finite in $\HH^3$, since the area of $S_1(K)\cap B(y,s)$ is finite \cite[Lemma~3.5]{TomE}(b).

In~\cite[Lemma~25.8]{TomE}(a) let $K_*$ be the limit of the sets $K_j$, $S_j$ the component of $S_1(K_j)$ that contains the base point, $S_*$ that of $S_1(K_*)$, $\Omega_*=\cG^1_*(S_*)$, and let $\mathsf E$ be the limit of the sets $\Sph\setminus\cG^1_j(S_j\setminus Z_j)$. These sets now contain the images of the other components. Suppose that $\zeta\in\mathsf E\cap\Omega_*$ is a limit of points $\zeta_j$ in such images. By Step~1 of the proof of~\cite[Lemma~3.9]{TomE}, which holds for closed convex sets of every dimension, $(\cG_j^1)^{-1}(\zeta_j)$ converges to $(\cG^1_*)^{-1}(\zeta)\in S_*$. Since $S_1(K_j)\to S_1(K_*)$ on compact sets as $C^1$ graphs, these points are for large $j$ joined to the base point in $S_1(K_j)$, a contradiction. So $\mathsf E\cap\Omega_*=\cG_*^1(Z_*\cap S_*)$ as in \cite{TomE}. The rest of the proof needs three marks on $S_*$. They exist, because $S_j$ contains points at every path distance from the base point if it is not compact, and points at a large path distance if $K_j$ is compact. In~\cite[Lemma~25.11]{TomE}, Case~1, $I_*$ is a homeomorphism of the components of $\partial K_*$ and $\partial K'_*$ that contain the limits of the base points. The construction of $\Phi$ from $\Phi_0$ uses the universal covering of one component of $S_1(K)\setminus Z$ at a time. This proves~(a) and~(b).

\emph{Part~\textup{(c)}.} The dilatations of $\cG^1_K$, $\cG^1_{K'}$ are less than $2$, which gives the first claim. Let $x_1\in S_1(K)$. In its component there are $x_2,x_3$ whose path distances from $x_1$ are $l$ and $2l$ (if $K$ is compact and $D$ is large, there are points with mutual path distances in $[l,3l]$, as in \cite{TomE}). For large universal $l$ the path distances of the points $\Phi(x_i)$ are in $[1,C]$, since $\Phi_0$ and $\Phi_0^{-1}$ map points at distance at most one to points at bounded distance. By the compactness argument in the proof of~\cite[Thm.~25.2]{TomE}(c) $F$ is $d$-normalized at $(x_1,\Phi(x_1))$; two points of $S_1(K_j)$ with path distance in $[1,C]$ do not converge to the same point of $S_1(K_*)$, since the convergence is that of $C^1$ graphs. The claim for $\Phi$ follows from~\cite[Lemma~25.3]{TomE}(b), and that for $I$ from~(a).

\emph{Homotheties.} Now let $I$ multiply the path metric by $\lambda\in[1/\sqrt2,\sqrt2]$. Then $I^{-1}$ multiplies it by $\lambda^{-1}$, which is in the same interval. \cite[(I1)]{TomE} holds for $I$ and $I^{-1}$ with $\varpi_0(s)=\sqrt2s$, and $Q=\emptyset$. The arguments above and~\cite[Lemma~25.7]{TomE}, \cite[Lemma~25.8]{TomE}, the net map and the extension in the proof of~\cite[Thm.~25.2]{TomE} use only~\cite[(I1)]{TomE}. The local isometry~\cite[(I2)]{TomE} is used only in the four places that follow. Let $\eta$ be small, $p\in\partial K$ thin, and let $\eta'$ denote numbers that tend to $0$ with $\eta$. The numerical inequalities below that contain an error term hold with a margin of at least $\frac14$ for all $\lambda$ in this interval, and $\eta$ is chosen after them, such that the errors $C\eta'$ are smaller than the margins. In a tube the path distance of two points is between the difference of their axial coordinates and this difference plus $C\eta$.

\emph{\textup{(1)} The analogue of~\cite[Lemma~25.6]{TomE}.} We show:
\begin{enumerate}[label=\textup{(\Roman*)}]
\item $K'$ is $\eta'$-thin at $I(p)$.
\item If $e$ is a tip of $K$, an end of $\sigma_{I(e)}$ has distance at most $3$ from $I(e)$, and there is a tip of $K'$ at distance less than $4$ from $I(e)$.
\item If there is no tip of $K$ in $B(p,60)$, there is no tip of $K'$ at path distance at most $56\lambda$ from $I(p)$, and with a suitable direction of the axis of $K'$
\[
\bigl|(\zeta'(I(p'))-\zeta'(I(p'')))-\lambda(\zeta(p')-\zeta(p''))\bigr|\le C\eta'
\]
for $p',p''$ in the path disc of radius $40$ around $p$.
\end{enumerate}
The same holds for $I^{-1}$. (I) The unit disc around $I(p)$ is contained in the image of the disc of radius $\sqrt2$ around $p$, whose area is at most $C\eta$ by the proof of~\cite[Lemma~25.5]{TomE}(a). So $A(I(p))\le C\eta$, and the first claim of this lemma gives~(I). (II) $K$ is $C\eta$-thin at $e$ and has an end at distance at most $1+C\eta$ from $e$. By~(I) $K'$ is $\eta'$-thin at $I(e)$. If both ends of $\sigma_{I(e)}$ had distance more than $3$ from $I(e)$, there would be two points at path distance $2.7$ from $I(e)$ with mutual distance at least $5$. Their preimages have the path distance $2.7/\lambda\ge1.9$ from $e$ and mutual path distance at least $5/\lambda\ge3.5$. But the points of $\partial K$ on the short side of $e$ have path distance at most $1+C\eta$ from $e$, and two points on the long side at the same path distance from $e$ have path distance at most $C\eta$, a contradiction. The second claim follows, since there is a tip at distance less than $1$ from the end. (III) Suppose that $e'$ is a tip of $K'$ at path distance at most $56\lambda$ from $I(p)$. Then $I^{-1}(e')$ has path distance at most $56$ from $p$, and by~(II) for $I^{-1}$ there is a tip of $K$ in $B(p,60)$, a contradiction. So the path disc of radius $40\lambda$ around $I(p)$ is in a tube at axial distance at least $16\lambda-C\eta'\ge11$ from its ends. By the remark on path distances $\zeta'I$ is up to $C\eta'$ a function of $\zeta$ that multiplies distances by $\lambda$, hence an affine function up to $C\eta'$.

\emph{\textup{(2)} \cite[Lemma~25.9]{TomE}} holds for tubes without tips at distance less than $30$. In fact, let $p$ be a point of such a tube of $K$. As in~(III) there is no tip of $K'$ at path distance at most $26\lambda$ from $I(p)$, and $26\lambda\ge18$. The map $I$ maps shortest curves to shortest curves and the core to the core. In the proof in \cite{TomE} the curve $\pi_\eps\gamma$ is divided into pieces of axial length at most $\frac12$. The images of the shortest curves with the same ends have axial length at most $\frac{\sqrt2}2+C\eta'<1$, and~\cite[Lemma~25.4]{TomE} applies to them. The rest of the proof is unchanged.

\emph{\textup{(3)} \cite[Lemma~25.10]{TomE}.} Let $\pi(z)$ be thin and not a tip, $z'=\Phi_0(z)$, $\zeta(z)=\zeta'(z')=0$. There is no tip of $K$ in $B(\pi(z),100)$. By~(III) for the points $p$ with $|\zeta(p)|\le39$ the set $T'=\{|\zeta'|\le40\lambda\}$ is contained in one tube of $K'$ at distance at least $10$ from its ends. The only mark in $T'$ is $z'$, since the marks of $Z'$ have mutual distances at least $1000$. Let $T=\{|\zeta|\le40\}$ and
\[
m_0(\zeta,\theta)=(\lambda\zeta,\ \theta-\theta(z)+\theta'(z')) .
\]
By~\cite[(25.1)]{TomE} and~(III) $|\zeta'(\Phi_0(x))-\lambda\zeta(x)|\le\frac14$. \emph{Step~1.} The curves $\Phi_0(\{\zeta=\pm8\})$ lie in $\{8\lambda-\frac12<|\zeta'|<8\lambda+\frac12\}$, and the homeomorphism $\mathsf h$ is chosen to be the identity outside $\{8\lambda-1<|\zeta'|<8\lambda+1\}$, where $8\lambda-1>4$. \emph{Step~2} is unchanged: $m_0^{-1}\mathsf h\Phi_0$ is a homeomorphism of $\mathsf A=\{|\zeta|\le8\}$ that fixes $\partial\mathsf A$ and $z$, the numbers $a,b$ of the twists are bounded by~(2) for the same arcs, and $m=m_0\mathsf T_-^a\mathsf T_+^b$ is $C$-bi-Lipschitz. \emph{Step~3.} The pieces of the first kind, in $\{5\le|\zeta|\le20\}$, are mapped into $\{5\lambda-\frac14\le|\zeta'|\le20\lambda+\frac14\}$, two annuli without marks. Those of the second kind are treated by the isotopy of $\mathsf h$ in $\{8\lambda-1\le|\zeta'|\le8\lambda+1\}$, where there are no marks. For $\Phi_0^{-1}$ the statement concerns curves in $\{|\zeta'|\le20\lambda\}$ with ends in $\{|\zeta'|\ge5\lambda-\frac14\}$, and the proof is the same with $m^{-1}$ and $m_0(\mathsf A)=\{|\zeta'|\le8\lambda\}$. By~(II) for $I^{-1}$ there is no tip of $K'$ at path distance less than $96\lambda$ from $I(\pi(z))$. So the tips of $K'$ have distance at least $76\lambda-1>30$ from the points with $|\zeta'|\le20\lambda$, and~(2) applies to $\Phi_0^{-1}$.

\emph{\textup{(4)} \cite[Lemma~25.11]{TomE}.} Case~1 uses only~\cite[(I1)]{TomE} and~(I); for a subsequence $\lambda_j$ converges. In Case~2 nothing changes for $\Phi_0$. For $\Phi_0^{-1}$ let $\gamma'$ be a curve of length at most $250$ with ends in $\Phi_0(\mathsf P)$ in the thin part of $S_1(K')$. Suppose first that there is a tip $e'$ of $K'$ at distance at most $500$ from $\gamma'$. By~(II) for $I^{-1}$ there is a tip of $K$ near $I^{-1}(e')$. Let $z$ be the mark of its class, so $\pi(z)$ is a tip. By~(II) a tip of $K'$ has distance less than $4$ from $I(\pi(z))$; it belongs to the class of $e'$, and $I(\pi(z))$ has axial distance at most $5$ from $e'$. A point $x\in\mathsf P$ in this tube is not in $E_z$, so it has axial distance at least $100$ from $\pi(z)$, on the long side, and $\Phi_0(x)$ has axial distance at least $100\lambda-6\ge64$ from $e'$. Let $E''$ be the part of $S_1(K')$ at axial distance less than $50$ from $e'$ or beyond $e'$. This is a disc with a round boundary that contains $z'=\Phi_0(z)$ and does not contain the ends of $\gamma'$. As $\gamma'$ has distance at least $c(L)$ from $z'$, the retraction of $E''\setminus\{z'\}$ to $\partial E''$ gives a curve of bounded length that is homotopic to $\gamma'$ and lies in a tube at distance at least $49$ from the tip. If $\gamma'$ meets $E''$, there is no other mark near it, since marks have mutual distances at least $1000$, and~(2) applies to the new curve. If $\gamma'$ does not meet $E''$, (2) or~(3) applies to $\gamma'$. If there is no tip of $K'$ at distance at most $500$ from $\gamma'$, then by~(II) no mark at distance at most $400$ from $\gamma'$ belongs to a tip of $K$, and~(2) and~(3) apply.
\end{proof}

\begin{proposition}\label{u:prop:F0}
Let $N,N',L,F,I$ be as in Theorem~\textup{\ref{u:thm:main}}, $L\neq\emptyset$. Let $\Phi_0,\Phi,Z,\phi$ be as in Theorem~\textup{\ref{u:thm:map}(i)} for $I$. Then $\phi$, extended by $F$ on $L$, is a $4q$-qc homeomorphism $F_0$ of $\Sph$ with universal $q$. It is conformal on $L$, $F_0(L)=\bi N'$, and with a universal $C$
\[
d(W_{F_0},I)\le C\ \text{ on }\partial N,\qquad d(W_{F_0},\Phi)\le C\ \text{ on }S_1(N).
\]
\end{proposition}
\begin{proof}
For $x\in S_1(N)$ Theorem~\ref{u:thm:map}(a) and~\cite[Lemma~25.3]{TomE}(c) give
\[
d(\Phi(x),I(\pi_N(x)))\le C,\qquad d(W_F(x),W_F(\pi_N(x)))\le C(q_F),
\]
where $q_F$ is the dilatation of $F$. So $d(W_F(x),\Phi(x))$ is bounded by a number that depends on $F$. Lemma~\ref{u:lem:glue} with $G=F$ gives the extension, its dilatation and the conformality on $L$. Theorem~\ref{u:thm:map}(c) gives the universal bounds.
\end{proof}

\subsection{Sides of curves}
A Jordan curve $c\subset\partial N$ with an orientation divides the sphere $\bd N$ into its left side $B^+$ and its right side $B^-$, two open discs.
\begin{lemma}\label{u:lem:sides}
Let $N,N',L,F,I$ be as in Theorem~\textup{\ref{u:thm:main}}. The map $\widehat I\colon\bd N\to\bd N'$ with $\widehat I=I$ on $\partial N$ and $\widehat I=F$ on $L$ is an orientation-preserving homeomorphism. Let $c\subset\partial N$ be an oriented Jordan curve, and let $B'^\pm$ be the sides of $I(c)$ in $\bd N'$. Then
\[
I(\partial N\cap B^\pm)=\partial N'\cap B'^\pm,\qquad F(L\cap B^\pm)=\bi N'\cap B'^\pm .
\]
\end{lemma}
\begin{proof}
$\widehat I$ is a bijection. It is continuous on the open set $\partial N$ and on $L$. Let $x_n\in\partial N$ and $x_n\to\zeta\in L$. By Lemma~\ref{u:lem:W}(a) $W_F(x_n)\to F(\zeta)$, and by~\eqref{u:eq:H} $I(x_n)$ has bounded distance from $W_F(x_n)$. So $I(x_n)\to F(\zeta)$, and $\widehat I$ is continuous. A continuous bijection between compact Hausdorff spaces is a homeomorphism. It preserves the orientation of the sphere, because it does so on the non-empty open set $\partial N$. Therefore it maps the left side of $c$ to the left side of $I(c)$ and the right side to the right side.
\end{proof}

\section{Displacement with several base points}\label{u:sec:disp}
In \cite{TomE} displacements are estimated on one path disc around one point. Let $\mathcal E_0=\{p_0,\dots,p_m\}$ and $\mathcal E=\{p_0,\dots,p_l\}$, $l\ge m$, be finite sets of points of a surface, which may lie in different components of a part of it. We denote by $G^0_r$ and $G_r$ the unions of the path discs of radius $r$ around the points of $\mathcal E_0$ and of $\mathcal E$.
\begin{lemma}\label{u:lem:disp}
Let $X_t\colon S\to\partial N_t$, $t\in[t_0,t_1]$, be a path as in~\cite[(K1)]{TomE}, with the fields $g'$, $f$ of~\cite[Lemma~26.1]{TomE}, $t'\in\{t_0,t_1\}$, $\mathcal E_0\subset\mathcal E\subset S$ finite and $G_r^0,G_r$ formed with $h_{t'}$. Let $o\in\HH^3$, and suppose that for given functions $c(r),C(r)>0$ and numbers $r_1\in(0,\frac14]$, $\rho_1,r_*\ge1$, $r_*\ge\rho_1$, $\rho_2,\varkappa>0$ the following holds.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item $h_t=h_{t'}$ on $G_{r_*+1}$ for all $t$; discs of radius $b\le1$ around points of $G_{r_*}$ have $h_{t'}$-area at least $c(r_*)b^2$.
\item $B(o,2r_1)$ is contained in the convex hull of $X_{t'}(G^0_{\rho_1})$, $X_{t'}(p_k)\in B(o,\rho_1)$ for $k\le m$, and $K_e\ge\varkappa$ on $\partial N_t$.
\item There is a function $E(t)$ with $\int E(t)^{1/2}dt\le\eps^{1/2}$ such that for all $t$ and all isometries $a$ for which $aX_t$ is \emph{centred}, that is, $d(aX_t,X_{t'})\le\delta_1$ on $G^0_{\rho_1}$,
\[
\int_{a(N_t)\cap B(o,r)}|a_*g'|^2dv+\int_{\partial a(N_t)\cap B(o,r)}Hf^2da\le C(r)E(t)\qquad(r>0).
\]
\item $d(aX_t(p_k),o)\le\rho_2$ for $m<k\le l$ and all centred $aX_t$.
\end{enumerate}
Here $\delta_1=\delta_1(r_1,\rho_1)$ is so small that $B(o,\frac32r_1)$ is contained in the convex hull of the image of $G^0_{\rho_1}$ under every centred map. If $\eps\le\eps_1$, there are isometries $A_t$ with $A_{t'}=\id$, continuous in $t$, such that all $A_tX_t$ are centred and
\[
\sup\{d(A_tX_t(p),X_{t'}(p)):p\in G_{r_*}\}\le C_*\,\eps^{1/4}.
\]
$C_*$ and $\eps_1$ depend only on $r_*,r_1,\rho_1,\rho_2,l,\varkappa,c(r_*)$ and the function $C(\cdot)$. The isometries $A_t$ do not depend on $\mathcal E\setminus\mathcal E_0$.
\end{lemma}
\begin{proof}
For $m=l=0$ this is~\cite[Lemma~26.1]{TomE}. In its proof $A_t$ is the solution of a differential equation that contains only the projection of the field over $B(o,r_1)$ to the Killing fields; so $A_t$ does not depend on $\mathcal E\setminus\mathcal E_0$. As long as $A_tX_t$ is centred, the proof gives the bound $CE(t)^{1/2}$ for the normalized field $Z_t$ in $L^2(\partial N_t\cap B(o,r))$, on the whole part of $\partial N_t$ in the ball. We only have to choose $r$. If $aX_t$ is centred, $aX_t(p_k)\in B(o,\rho_1+1)$ for $k\le m$, and $aX_t(p_k)\in\overline{B(o,\rho_2)}$ for $k>m$ by~(D4). By~(D1) $X_t$ does not increase the distances from $p_k$ in the disc of radius $r_*+1$ around $p_k$. Hence $aX_t(G_{r_*+1})\subset B(o,r)$ with $r=r_*+2\rho_1+\rho_2+3$. Integration over $t$ bounds the difference of $A_tX_t$ and $X_{t'}$ in $L^2(G_{r_*+1})$ by $C\eps^{1/2}$, and the passage to the pointwise bound in \cite{TomE} is local. The continuity argument at the end of the proof uses only the bound on $G^0_{\rho_1}$.
\end{proof}

\section{Bad directions}\label{u:sec:bad}
For a closed set $E\subset\Sph$ and $p\in\HH^3$ let
\[
\nd_E(p)=c_p\text{-}\area(\Sph\setminus E)\in[0,4\pi].
\]
Since $c_x\le e^{d(x,y)}c_y$,
\begin{equation}\label{u:eq:move}
\nd_E(x)\le e^{2d(x,y)}\nd_E(y).
\end{equation}
If $P$ is a closed convex set with interior points, $P\ne\HH^3$, $x\in\HH^3$ and $d(x,\partial P)\le\rho$, then
\begin{equation}\label{u:eq:near}
\nd_{\bi P}(x)\ge2\pi e^{-2\rho},
\end{equation}
because the open half-space beyond a supporting plane at $y\in\partial P$ does not meet $P$, so $\nd_{\bi P}(y)\ge2\pi$. For $p\neq o$ let $D_p\subset\Sph$ be the $c_o$-disc of radius $e^{-d(o,p)}$ around the direction of $p$ from $o$.

\begin{lemma}\label{u:lem:bad}
Let $N\in\cC$ have interior points, $o\in N$, $L=\bi N$, $\eps>0$ and $\Lambda\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\area\{z\in L:\nd_L(p(z,R))\ge\eps\}\to0$ for $R\to\infty$.
\item Let $\mathsf B_R(\eps,\Lambda)$ be the union of the discs $D_p$ over all $p\in N$ with $|d(o,p)-R|\le\Lambda$ and $\nd_L(p)\ge\eps$. Then $\area\mathsf B_R(\eps,\Lambda)\to0$ for $R\to\infty$.
\item For large $R$ let $L_c=L_c(R)\subset L$ be closed sets such that for every $\zeta\in L\setminus L_c$ the point $p(\zeta,R)$ has distance at most $\Lambda_1$ from $\partial N$, with $\Lambda_1$ independent of $R$ and $\zeta$. Then $\area(L\setminus L_c)\to0$. Let $\mathsf B^c_R(\eps,\Lambda)$ be the union of the discs $D_p$ over all $p\in N$ with $|d(o,p)-R|\le\Lambda$ and $\nd_{L_c}(p)\ge\eps$. Then $\area\mathsf B_R^c(\eps,\Lambda)\to0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The density of the area of $c_{p(z,R)}$ with respect to that of $c_o$ at $\zeta$ is $k_R(\theta)=(\cosh R-\sinh R\cos\theta)^{-2}$, where $\theta$ is the angle between $z$ and $\zeta$. It is decreasing in $\theta$, has the integral $4\pi$, and tends to zero uniformly on $\{\theta\ge\theta_0\}$ for $\theta_0>0$. These kernels are an approximate identity. At every density point $z$ of $L$, hence almost everywhere on $L$, we get $\nd_L(p(z,R))\to0$. Convergence almost everywhere implies convergence in measure.

(b) Let $z\in D_p$ with $p$ as in~(b). Then $d(p,p(z,R))\le\Lambda+C$, and $\nd_L(p(z,R))\ge e^{-2(\Lambda+C)}\eps$. If $z\in L$, $z$ is in a set whose area tends to $0$ by~(a). If $z\notin L$, then $z\in L^{\delta_R}\setminus L$, where $L^\delta$ is the $\delta$-neighbourhood of $L$ and $\delta_R\to0$, because the closure of $N$ in the closed ball meets $\Sph$ in $L$. As $L$ is closed, $\area(L^{\delta_R}\setminus L)\to0$. If $L=\emptyset$, there are no such $p$ for large $R$.

(c) By~\eqref{u:eq:near} $\nd_L(p(\zeta,R))\ge2\pi e^{-2\Lambda_1}$ for $\zeta\in L\setminus L_c$, and the first claim follows from~(a). Let $p$ be as in the definition of $\mathsf B_R^c$. Then $\nd_L(p)\ge\eps/2$ and $D_p\subset\mathsf B_R(\eps/2,\Lambda)$, or $c_p\text{-}\area(L\setminus L_c)\ge\eps/2$. In the second case $c_{p(z,R)}\text{-}\area(L\setminus L_c)\ge\eps''=\frac12e^{-2(\Lambda+C)}\eps$ for $z\in D_p$. By Fubini's theorem and since $k_R$ is symmetric in $z$ and $\zeta$,
\[
\int_{\Sph}c_{p(z,R)}\text{-}\area(L\setminus L_c)\,da(z)=4\pi\area(L\setminus L_c).
\]
Hence the area of the set of these $z$ is at most $4\pi\area(L\setminus L_c)/\eps''\to0$.
\end{proof}

\begin{lemma}\label{u:lem:unif}
For $q\ge1$ there is a function $\delta_q$ with $\delta_q(\eps)\to0$ for $\eps\to0$ such that the following holds for all $q$-qc homeomorphisms $w$ of $\Sph$, all closed $E\subset\Sph$ on which $w$ is conformal, and all $p\in\HH^3$. If $\nd_E(p)\le\eps$, there is a M\"obius transformation $S$ with $\sup_{\Sph}\dist_{c_p}(S^{-1}w,\id)\le\delta_q(\eps)$. Moreover for all $p,y\in\HH^3$ with $d(W(p),y)\le c_0$
\begin{equation}\label{u:eq:trans}
\nd_{w(E)}(y)\le C(q,c_0)\,\nd_E(p)^{1/q}.
\end{equation}
\end{lemma}
\begin{proof}
If the first claim is false, there are $\delta>0$ and $w_j,E_j,p_j$ with $\nd_{E_j}(p_j)\to0$ for which no $S$ exists with $\delta$ in the place of $\delta_q(\eps)$. We may assume $p_j=o$, and after composition with M\"obius transformations that $w_j$ is $1$-normalized at $(o,o)$. By~\cite[(Q2)]{TomE} a subsequence converges uniformly to a $q$-qc homeomorphism $w$. The Beltrami coefficients of $w_j$ vanish outside sets whose areas tend to zero, so they tend to zero almost everywhere for a further subsequence. By~\cite[(Q1)]{TomB} $w$ has the coefficient $0$, so it is a M\"obius transformation $S$, and $S^{-1}w_j\to\id$ uniformly, a contradiction. The estimate~\eqref{u:eq:trans} is the distortion of area~\cite[(Q4)]{TomB} for the set $\Sph\setminus E$ and the compact set of the $q$-qc maps that are $d(c_0)$-normalized at $(o,o)$, after isometries that map $p$ and $y$ to $o$.
\end{proof}

\section{Conformal limits}\label{u:sec:closing}
The first lemma derives conformality of a limit from closeness to M\"obius transformations at scales that tend to $0$.
\begin{lemma}[closing lemma]\label{u:lem:closing}
Let $w_j$ be $q$-qc homeomorphisms of $\Sph$ with $w_j\to w$ uniformly, $w$ a homeomorphism. Let $E\subset\Sph$ and $G_j\subset E$ be measurable with $\area(E\setminus G_j)\to0$, let $R_j\to\infty$ and $\eps_j\to0$. Suppose that for each $z\in G_j$ there is a M\"obius transformation $S$ with $\sup_{\Sph}\dist_{c_p}(S^{-1}w_j,\id)\le\eps_j$, $p=p(z,R_j)$. Then $w$ is conformal on $E$.
\end{lemma}
\begin{proof}
The claim is local. We use complex coordinates $x$ on a disc $D\subset\Sph$ and on a neighbourhood of $w(\overline D)$, such that $w_j(D)$ lies in a fixed bounded set for large $j$, and a smaller concentric disc $D'$. Let $r_j=e^{-R_j}$ and $z\in G_j\cap D'$. On $\{|x-z|\le\Lambda r_j\}$ the metric $c_p$ is comparable with $|dx|/r_j$, with constants that depend on $\Lambda$. So there are $\Lambda_j\to\infty$ and $\eps_j'\to0$, independent of $z$, with $\Lambda_jr_j\to0$ and
\[
|S^{-1}w_j(x)-x|\le\eps_j'r_j\qquad\text{for }|x-z|\le2\Lambda_jr_j .
\]
The set $S^{-1}w_j(\{|x-z|<2\Lambda_jr_j\})$ contains $\{|x-z|<\Lambda_jr_j\}$. Hence $S$ maps the latter disc into the bounded set $w_j(D)$, and it is holomorphic and injective there. By the theorem of Koebe
\[
|S(z+u)-S(z)-S'(z)u|\le C|S'(z)|r_j/\Lambda_j\qquad(|u|\le2r_j).
\]
We insert $z+u=S^{-1}w_j(z+u')$, $|u'|\le r_j$, $|u-u'|\le\eps'_jr_j$, and get
\begin{equation}\label{u:eq:simil}
|w_j(z+u')-S(z)-S'(z)u'|\le\eps_j''|S'(z)|r_j\qquad(|u'|\le r_j),\qquad\eps_j''\to0 ,
\end{equation}
uniformly in $z\in G_j\cap D'$. Let $k\ge0$ be a smooth function with support in the unit disc and integral $1$, and let $v_j(z)=\int w_j(z-r_jy)k(y)\,dy$ on $D'$. The same average of the affine function in~\eqref{u:eq:simil} has the derivatives $\partial=S'(z)$ and $\bar\partial=0$ at $z$. In the average the derivatives fall on $k$ and give a factor $r_j^{-1}$. Therefore, for large $j$ and $z\in G_j\cap D'$,
\[
|\partial v_j(z)-S'(z)|+|\bar\partial v_j(z)|\le C\eps_j''|S'(z)|,\qquad|\bar\partial v_j(z)|\le2C\eps_j''|\partial v_j(z)| .
\]
By~\cite[(Q8)]{TomE} $\int_D|Dw_j|^2\le q\area(w_j(D))\le C$, and so $\int_{D'}|Dv_j|^2\le C$. As $v_j\to w$ uniformly on $D'$, $Dv_j\to Dw$ weakly in $L^2(D')$. For bounded measurable $\psi$ that vanishes outside $E\cap D'$
\[
\Bigl|\int\psi\,\bar\partial w\Bigr|=\lim_j\Bigl|\int\psi\,\bar\partial v_j\Bigr|\le\sup|\psi|\,\limsup_j\Bigl(C\eps_j''\int_{D'}|\partial v_j|+C\area(E\setminus G_j)^{1/2}\Bigr)=0 .
\]
Hence $\bar\partial w=0$ almost everywhere on $E\cap D'$.
\end{proof}

\begin{lemma}\label{u:lem:horo}
Let $g_0$ be the Euclidean metric on $\R^2$ and $X\colon\R^2\to\HH^3$ a smooth isometric immersion with positive definite shape operator $B$. Then $X$ is an embedding onto a horosphere, or it is a covering of the surface at a constant distance $r>0$ from a geodesic. In the second case there is $\tau\ne0$ with $X(v+\tau)=X(v)$ for all $v$.
\end{lemma}
\begin{proof}
By the Gauss equation $\det B=1$. In Euclidean coordinates the Codazzi equation says that $\partial_kb_{ij}$ is symmetric in all indices, so $b=\Hess\phi$ with a smooth convex function $\phi$ on $\R^2$ and $\det\Hess\phi=1$. By the theorem of J\"orgens~\cite{Jor54} $\phi$ is a quadratic polynomial, and $B$ is constant with the eigenvalues $\kappa\le\kappa^{-1}$. A horosphere has $\kappa=1$, and the surface at distance $r$ from a geodesic is flat with $\kappa=\tanh r$. The fundamental theorem of surface theory gives the claim.
\end{proof}

\begin{proposition}[conformal limits]\label{u:prop:conf}
Let $P\in\cC$ have interior points, $o\in P$, $E=\bi P$, and $R_n\to\infty$. Let $M_n$, $M_n'$ be compact convex sets with interior points, $X_n\colon\partial M_n\to\partial M_n'$ homeomorphisms, $\lambda_n\in[1,\sqrt2]$, and let $w_n$ be $q$-qc homeomorphisms of $\Sph$ with $d(W_n,X_n)\le C_0$ on $\partial M_n$ that converge uniformly to a homeomorphism $w$. Suppose that for every $\rho\ge1$ the following holds, where $z$ runs through all points of $E$ with $B(p(z,R_n),\rho+2)\subset P$.
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item The surfaces $\partial M_n\cap B(p(z,R_n),\rho)$ are smooth, and their distance in $C^k$ from the sphere $\partial B(o,R_n)$ tends to $0$ for $n\to\infty$ and every $k$, uniformly in $z$.
\item For $n\ge n(\rho)$ the image of this surface under $X_n$ is a smooth part of $\partial M_n'$, and $X_n$ multiplies the Riemannian metric on it by $\lambda_n^2$.
\end{enumerate}
Then $w$ is conformal on $E$.
\end{proposition}
\begin{proof}
\emph{Step 1: many directions.} For $z\in E$ we have $p(z,R_n)\in P$. By~\eqref{u:eq:near} and Lemma~\ref{u:lem:bad}(a) the area of the set of all $z\in E$ for which $B(p(z,R_n),\rho+2)$ is not contained in $P$ tends to $0$ for fixed $\rho$. So there are $\rho_n\to\infty$, which may be chosen to grow as slowly as we like, such that the set $G_n$ of all $z\in E$ with $B(p(z,R_n),\rho_n+2)\subset P$ satisfies $\area(E\setminus G_n)\to0$, and (S1), (S2) hold on the balls of radius $\rho_n$.

\emph{Step 2: closeness to isometries.} For $z\in G_n$ let $q_z\in\partial M_n$ be the point nearest to $p(z,R_n)$. We claim: for every $\rho'\ge1$ there is $n'(\rho')$ such that for $n\ge n'(\rho')$ and $z\in G_n$ there is an isometry $A$ of $\HH^3$ with $d(A(x),X_n(x))\le1$ for all $x$ in the path disc of radius $\rho'$ around $q_z$ in $\partial M_n$.

Otherwise there are such $z_n\in G_n$ for infinitely many $n$. Let $a_n,b_n$ be isometries with $a_n(p(z_n,R_n))=o$ and $b_nX_n(q_{z_n})=o$. For a subsequence $\lambda_n\to\lambda$, the balls $a_nB(o,R_n)$ converge to a horoball $\cH$, and by~(S1) the surfaces $a_n\partial M_n$ converge smoothly on compact sets to the horosphere $\partial\cH$, which is isometric to the Euclidean plane. The maps $\widehat X_n=b_nX_na_n^{-1}$ are $\sqrt2$-Lipschitz on path discs, and for a further subsequence they converge locally uniformly to a map $\widehat X\colon\partial\cH\to\HH^3$. By~(S2) the path discs of radius one around the points $\widehat X_n(v)$, $v$ in a compact set, are smooth, embedded exponential discs with $K\to0$, $|\nabla^kK|\to0$. By~\cite[Lemma~26.3]{TomE} their shape operators are bounded from above and from below by positive constants, with bounds for all derivatives, and $b_nM_n'$ contains a ball of a fixed radius $r'$ that touches $b_n\partial M_n'$ at $\widehat X_n(v)$. So the convergence is smooth, and $\widehat X$ is an isometric immersion of $(\R^2,\lambda^2g_0)$ with $B>0$. Lemma~\ref{u:lem:horo} applies.

Suppose that $\widehat X(v+\tau)=\widehat X(v)$ with $\tau\neq0$. The points $\widehat X_n(v)$ and $\widehat X_n(v+\tau)$ of $b_n\partial M_n'$ have in $\HH^3$ a distance that tends to $0$. The convex set $b_nM_n'$ contains a ball of radius $r'$ in $B(\widehat X_n(v),2)$. Near $\widehat X_n(v)$, in a ball of a fixed radius, its boundary is therefore a radial graph with a fixed Lipschitz constant, and the path distance of the two points in $b_n\partial M_n'$ tends to $0$ as well. But it is at least $\min(\lambda_n|\tau|(1-o(1)),\rho_n/4)$ for large $n$, because $X_n$ multiplies the lengths of curves in the disc of radius $\rho_n/2$ around $q_{z_n}$ by $\lambda_n$, and a curve that begins at $\widehat X_n(v)$ and leaves the image of this disc has at least the length $\rho_n/4$. This is a contradiction. So $\widehat X$ is an isometry of $(\partial\cH,\lambda^2g_0)$ onto a horosphere.

In the upper half-space let $\partial\cH$ be $\{t=1\}$ and, after an isometry, $\widehat X(x,1)=(\lambda Ux+a,1)$ with $U\in O(2)$. The isometry $A(x,t)=(\lambda Ux+a,\lambda t)$ satisfies $d(A,\widehat X)=\log\lambda\le\frac12\log2<\frac12$ on $\partial\cH$. By the uniform convergence on the disc of radius $\rho'+1$ the claim holds for $z_n$ and large $n$ with $b_n^{-1}Aa_n$, a contradiction.

\emph{Step 3: closeness on $\Sph$.} By Step~2 there are $\rho_n'\to\infty$, $\rho_n'\le\min(\rho_n,R_n)$, for which the claim holds with $\rho'=\rho_n'$ for all large $n$ and all $z\in G_n$. Let $z\in G_n$, $A$ as in the claim, $s_n=\frac12\log\rho_n'$, $p'=p(z,R_n-s_n)$. We show
\begin{equation}\label{u:eq:close}
\sup_{\Sph}\dist_{c_{p'}}(A^{-1}w_n,\id)\le\eps_n,\qquad\eps_n\to0\text{ independent of }z\in G_n .
\end{equation}
Let $\eta\in(0,\frac12)$, and let $\zeta\in\Sph$ be such that the angle $\theta$ at $p'$ between $[p',\zeta)$ and $[p',o]$ is at least $\eta$. The ray $[p',\zeta)$ meets $\partial B(o,R_n)$ at a point $x$; let $\ell=d(p',x)\ge s_n$ and $D=R_n-s_n$. Then
\[
\cosh R_n=\cosh D\cosh\ell-\sinh D\sinh\ell\cos\theta\ge(1-\cos\eta)\cosh D\cosh\ell .
\]
For $\theta\ge\frac\pi2$ this holds because the second term is not positive, and for $\eta\le\theta\le\frac\pi2$ because $\sinh D\sinh\ell\le\cosh D\cosh\ell$. Hence $e^\ell\le C(\eta)e^{s_n}$. The angle $\varphi$ at $o$ between $x$ and $z$ is small and satisfies $\sinh R_n\sin\varphi=\sinh\ell\sin\theta$. Thus the distance of $x$ from $p(z,R_n)$ on the sphere is at most $C(\eta)e^{s_n}=C(\eta)(\rho_n')^{1/2}$, and $x$ has distance at most $1$ from a point of $\partial M_n$ in the path disc of radius $\rho'_n$ around $q_z$ for $n\ge n_1(\eta)$. By $d(W_n,X_n)\le C_0$ and Step~2 the map $W=A^{-1}W_n$, which belongs to $A^{-1}w_n$ up to a possible change of the orientation, satisfies $d(W(x),x)\le C$ for all these $x$, where $C$ depends on $q,C_0$ only.

There are two geodesics through $p'$, orthogonal to each other and to $[p',o]$. We apply this to their intersections $x$ with the sphere. By~\cite[Lemma~25.3]{TomE}(c) and the stability of quasi-geodesics $W(p')$ is in the $C$-neighbourhood of both geodesics, so $d(W(p'),p')\le C$. For $\zeta$ as above $W$ maps $[p',\zeta)$ into the $C$-neighbourhood of $[W(p'),A^{-1}w_n(\zeta))$ by~\cite[Lemma~25.3]{TomE}(d). Hence $[p',A^{-1}w_n(\zeta))$ passes at distance at most $C$ from $x$, and since $d(p',x)\ge s_n$, the $c_{p'}$-distance of $\zeta$ and $A^{-1}w_n(\zeta)$ is at most $Ce^{-s_n}$. The remaining $\zeta$ form a $c_{p'}$-disc $\Delta_\eta$ of radius $\eta$. The homeomorphism $A^{-1}w_n$ moves the points of $\Sph\setminus\Delta_\eta$ by at most $Ce^{-s_n}$, so it maps $\Delta_\eta$ into the disc of radius $\eta+Ce^{-s_n}$ with the same centre. The left side of~\eqref{u:eq:close} is therefore at most $2\eta+2Ce^{-s_n}$ for $n\ge n_1(\eta)$. As $\eta$ is arbitrary, \eqref{u:eq:close} follows. If $A$ reversed the orientation, $A^{-1}w_n$ would have degree $-1$ and would not be close to $\id$. So $A$ acts on $\Sph$ as a M\"obius transformation for large $n$.

\emph{Step 4.} Lemma~\ref{u:lem:closing} for $w_n$, $G_n$ and the radii $R_n-s_n\to\infty$ gives the claim.
\end{proof}

\section{Marked sets and the first approximation}\label{u:sec:marked}
\subsection{Marked sets}
\begin{definition}\label{u:def:marked}
Let $N_*\in\cC$ have interior points, let $\bi N_*$ have no interior points in $\Sph$, and let $o\in N_*$. A \emph{marked set} $(P,\xi,w)$ over $(N_*,o)$ with the constants $(q,c_0)$ consists of a set $P\in\cC$ with interior points, a homeomorphism $\xi\colon\partial N_*\to\partial P$, a $q$-qc homeomorphism $w$ of $\Sph$ and a point $o_P\in P$ with
\begin{gather*}
d(W(x),\xi(x))\le c_0\ (x\in\partial N_*),\qquad d(W(o),o_P)\le c_0,\\
\bi P=w(\bi N_*),\qquad w\text{ is conformal on }\bi N_* .
\end{gather*}
\end{definition}
The conditions in the first line are those of~\cite[Sec.~27]{TomE}. There the first condition in the second line follows from the NED property. In general $w(\bi N_*)$ may separate $\Sph$, and the condition has to be carried through all constructions. The set $\bi P$ has no interior points.
\begin{lemma}\label{u:lem:marked}
Let $(P,\xi,w)$ be marked over $(N_*,o)$. Then $W(N_*)$ and $P$ are $C(q,c_0)$-close. Hence every $y\in P$ has a foot, that is, a point $p\in N_*$ with $d(W(p),y)\le C(q,c_0)$, and~\cite[(27.1)]{TomE} holds with a function $\lambda(l)=c_6(q,c_0)(l+1)$.
\end{lemma}
\begin{proof}
A line through a point of $N_*$ meets $N_*$ in a segment, ray or line with ends in $\partial N_*\cup\bi N_*$. By~\cite[Lemma~25.3]{TomE}(c),(d) $W$ maps it into a bounded neighbourhood of the geodesic whose ends are the points $\xi(\cdot)\in\partial P$, resp.\ $w(\cdot)\in\bi P$. This geodesic lies in $P$. The converse holds in the same way with $w^{-1}$ and $\xi^{-1}$, since $w^{-1}(\bi P)=\bi N_*$. The last claim follows from~\cite[Lemma~25.3]{TomE}(c).
\end{proof}

\begin{lemma}\label{u:lem:limit}
Let $M_j,M_j'\in\cC$ have interior points, let $\xi_j\colon\partial M_j\to\partial M_j'$ be homeomorphisms and $w_j$ $q$-qc with $w_j(\bi M_j)=\bi M_j'$ and $d(W_j,\xi_j)\le c_0$ on $\partial M_j$. Let $\overline M_j\to\overline M$, $\overline M_j'\to\overline{M'}$, where $M,M'\in\cC$ and $M'$ has interior points, and let there be $b_j\in\partial M_j$ such that $b_j$ and $\xi_j(b_j)$ are bounded. After passing to a subsequence, $w_j\to w$ uniformly with a $q$-qc $w$, and with $C=C(q,c_0)$
\begin{enumerate}[label=\textup{(\alph*)}]
\item $w(\bi M)=\bi M'$, and $W(M)$ and $M'$ are $C$-close;
\item a sequence $q_j\in\partial M_j$ is bounded if and only if $\xi_j(q_j)$ is bounded;
\item if $\xi\colon\partial M\to\partial M'$ is a map such that $\xi_j(q_j)\to\xi(q)$ whenever $q_j\in\partial M_j$, $q_j\to q\in\partial M$, then $\xi$ is onto and $d(W,\xi)\le C$ on $\partial M$.
\end{enumerate}
The set $M$ may be flat.
\end{lemma}
\begin{proof}
$w_j$ is $1$-normalized at $(b_j,W_j(b_j))$, and both points are bounded. By~\cite[(Q2)]{TomE} a subsequence converges to a homeomorphism. (b) follows from~\cite[Lemma~25.3]{TomE}(c).

(a) By the proof of Lemma~\ref{u:lem:marked} $W_j(M_j)$ and $M_j'$ are $C$-close. Let $y\in M'$, $y=\lim y_j$, $y_j\in M_j'$. There are $m_j\in M_j$ with $d(W_j(m_j),y_j)\le C$. They are bounded, and by Lemma~\ref{u:lem:W}(b) a limit point $m\in M$ satisfies $d(W(m),y)\le C$. The converse is the same. Now let $y_n\in M'$, $y_n\to\zeta'\in\bi M'$, and $m_n\in M$ with $d(W(m_n),y_n)\le C$. Then $m_n\to\zeta\in\bi M$ for a subsequence, and by Lemma~\ref{u:lem:W}(a) $\zeta'=w(\zeta)$. Conversely, if $m_n\in M$, $m_n\to\zeta\in\bi M$, points of $M'$ near $W(m_n)$ converge to $w(\zeta)$.

(c) Let $y\in\partial M'$. It is the limit of points $y_j=\xi_j(q_j)\in\partial M_j'$, since $M'$ has interior points. By~(b) $q_j$ is bounded. A bounded sequence $q_j\in\partial M_j$ has a subsequence that converges to a point $q\in\partial M$ in the sense of~\cite[Sec.~3.3]{TomE}, also if $M$ is flat, and $y=\xi(q)$. The last claim follows from Lemma~\ref{u:lem:W}(b).
\end{proof}

\subsection{The first approximation}
\begin{proposition}\label{u:prop:first}
Let $N\in\cC$, and let $L=\bi N$ be not empty and without interior points in $\Sph$. The set $N$ may be flat. For $T\in(0,\frac12]$ there are $N_T\in\cC$ with interior points and $K_e\ge T$, an orientation-preserving homeomorphism $X_T\colon\partial N\to\partial N_T$ that multiplies the path metric by $(1-T)^{-1/2}$, and a qc homeomorphism $w_T$ of\/ $\Sph$ that is conformal on $L$, with
\[
w_T(L)=\bi N_T,\qquad d(W_{w_T},X_T)\le C\ \text{ on }\partial N ,
\]
where $C$ and the dilatation of $w_T$ are universal. Every regular point $p\in\partial N$ has a neighbourhood $\mathcal U_p\subset\partial N$ with
\[
\int_{\mathcal U_p}d(X_T(x),x)\,da(x)\le C_pT^{1/4}\qquad(0<T\le\tfrac12),
\]
where $\mathcal U_p$, $C_p$ do not depend on $T$. This holds for one choice of $X_T$ for each $T$ and all $p$ in all components.
\end{proposition}
All points of $\partial N$ are regular if $N$ has interior points; for flat $N$ these are the points that are not on the relative boundary, and they are dense.
\begin{proof}
We follow the proof of~\cite[Prop.~32.1]{TomE} for $K=N$.

\emph{Step 1: approximation.} \cite{TomE} uses smooth compact convex sets $N_n$ with $K_e>0$ and $\overline N_n\to\overline N$. We choose them as follows. Let $o\in N$, $Q=N\cap\overline{B(o,n)}$ and $s=\frac1{2n}$. By Step~1 of the proof of~\cite[Lemma~4.4]{TomB}, which uses only that the given set is closed, convex and not empty, $d_Q=d(\cdot,Q)$ is of class $C^{1,1}$ on $\{d_Q\ge s/4\}$, $|\nabla d_Q|=1$, and $\Hess e^{d_Q}\ge\tanh(s/4)\,g$ almost everywhere on $\{\frac s4\le d_Q\le3\}$. Let $F_\nu$ be the average of $e^{d_Q}$ with a kernel of mass one and radius $\nu$. By Step~2 there, for small $\nu=\nu(n)<\frac s4$, $\Hess F_\nu\ge\frac12\tanh(s/4)g$ and $\langle\nabla F_\nu,\nabla d_Q\rangle\ge\frac12$ on $\{\frac s2\le d_Q\le2\}$, and $|F_\nu-e^{d_Q}|\le C\nu$. The set
\[
N_n=\{d_Q\le\tfrac s2\}\cup\{F_\nu\le e^s,\ d_Q\le2\}
\]
is the union of $Q$ and of initial segments of the normal rays of $Q$. It is compact and connected, its boundary $\{F_\nu=e^s\}$ is smooth with positive definite shape operator, it is locally convex and hence convex by~\cite[(A6)]{TomE}, and it is $\frac1n$-close to $Q$.

Let $h_n$ be the metric of $\partial N_n$. The metrics $h_n/(1-t)$, $0\le t\le\frac12$, satisfy $K_e>t$, and by~\cite[(K1)]{TomE} they are realized by a smooth path $X_{n,t}\colon\partial N_n\to\partial N_{n,t}$ with $X_{n,0}=\id$. We fix $p_0\in\partial N$ and $p_n\in\partial N_n$ with $p_n\to p_0$.

\emph{Steps 2 and 3} are those of \cite{TomE}, which hold for every $K\in\cC$: the energy bound~\cite[(32.1)]{TomE}, and the thickness: for $r>0$ there are $c_r>0$ and $n_r$ such that for $n\ge n_r$, $t\in(0,\frac12]$ and $x\in N_{n,t}$ with $d(x,X_{n,t}(p_n))\le r$ the set $N_{n,t}\cap\overline{B(x,1)}$ contains a ball of radius $c_r\sqrt t$.

\emph{Step 3a: markings for all $t$.} $\partial N_n$ is a sphere, $\diam N_n\to\infty$, and $X_{n,t}$ multiplies the path metric by $\lambda=(1-t)^{-1/2}\in[1,\sqrt2]$. It preserves the orientation, because this is so for $t=0$. Since $\bi N_n=\emptyset$, Theorem~\ref{u:thm:map}(i),(c) gives for $n\ge n_0$ and all $t$ $4q$-qc homeomorphisms $w_{n,t}$ of $\Sph$ with $d(W_{n,t},X_{n,t})\le C$ on $\partial N_n$, with universal $q,C$. By~\cite[Lemma~25.3]{TomE}(c)
\begin{equation}\label{u:eq:rough}
d(X_{n,t}(x),X_{n,t}(x'))\le C\,d(x,x')+C,\qquad d(x,x')\le C\,d(X_{n,t}(x),X_{n,t}(x'))+C
\end{equation}
for $x,x'\in\partial N_n$, with the distances of $\HH^3$. This is the reason for the homotheties in Theorem~\ref{u:thm:map}: the path distance of points of $\partial N_n$ near different components of $\partial N$ tends to infinity with $n$.

\emph{Step 4: displacement.} The path is normalized by $\kappa_{o_t}[V_{n,t}]=0$, $o_t=X_{n,t}(p_n)$, as in \cite{TomE}. Let $p\in\partial N$, $p'_n\in\partial N_n$, $p'_n\to p$, $r\ge1$, and let $G$ be the path disc of radius $r$ around $p'_n$ in $\partial N_n$. In \cite{TomE} only $p'_n=p_n$ is considered. By~\eqref{u:eq:rough} and since $X_{n,t}$ is $\sqrt2$-Lipschitz, $X_{n,t}(G)\subset B(o_t,r')$ with $r'=C(d(p,p_0)+r+2)$ for large $n$. The points $x_i\in X_{n,t}(G)$ in Step~4 of \cite{TomE} have distance at most $r'$ from $o_t$, and $[o_t,x_i]\subset N_{n,t}$. We use the thickness of Step~3 for the radius $r'+2$ in the place of $2r+2$. Then~\cite[Lemma~8.1]{TomE}(b),(c) give as there $\int_{X_{n,t}(G)}|Z_{n,t}|\,da\le Ct^{-3/4}$ and
\begin{equation}\label{u:eq:disp}
\int_Gd(X_{n,T}(x),x)\,da_{h_n}(x)\le C(r,p,p_0,N)\,T^{1/4}\qquad(n\ge n(r,p)).
\end{equation}

\emph{Step 5: the limit.} Let $T$ be fixed. By~\eqref{u:eq:disp} for $p=p_0$ and the lower bound~\cite[Lemma~3.10]{TomE}(b) of the area of $G$, $X_{n,T}(p_n)$ is bounded. For a subsequence $\overline N_{n,T}\to\overline N_T$. The set $N_T$ has interior points by Step~3, $N_T\neq\HH^3$, and $K_e\ge T$ as in \cite{TomE}. Let $\{p^k\}$ be dense in $\partial N$, in all components, and $\partial N_n\ni q_n^k\to p^k$. By~\eqref{u:eq:rough} $X_{n,T}(q_n^k)$ is bounded for each $k$. For a further subsequence these sequences converge, and by~\cite[Lemma~3.9]{TomE} there is a map $X_T\colon\partial N\to\partial N_T$ such that $x_n\to x\in\partial N$ implies $X_{n,T}(x_n)\to X_T(x)$, and
\[
d_{\partial N_T}(X_T(x),X_T(x'))=(1-T)^{-1/2}d_{\partial N}(x,x')\in[0,\infty] .
\]
We apply Lemma~\ref{u:lem:limit} to $M_j=N_n$, $M'_j=N_{n,T}$, $\xi_j=X_{n,T}$, $w_j=w_{n,T}$. For a subsequence $w_{n,T}\to w_T$, $w_T(L)=\bi N_T$, $d(W_{w_T},X_T)\le C$, and $X_T$ is onto. Hence $X_T$ is a bijection that multiplies distances, and a homeomorphism. This replaces the use of~\cite[Prop.~24.1]{TomE} and of property (D) in \cite{TomE}.

\emph{Orientation.} By the above $X_{n,T}\to X_T$ locally uniformly in the charts of~\cite[Lemma~3.10]{TomE}(a) at regular points. In these charts $\partial N$ is a graph and $\partial N_n$ is a graph over the same disc. If $N$ is flat, the graphs of the upper functions of $N_n$ converge to the upper sheet and those of the lower functions to the lower sheet. The exterior normals of $N_n$ point upwards on the first and downwards on the second graphs, so the projections of these graphs to the sheets preserve the orientation for the orientation of the double in Section~\ref{u:sec:conv}. A homeomorphism that is a locally uniform limit of orientation-preserving homeomorphisms preserves the orientation. Hence $X_T$ does so near every regular point, and on every component of $\partial N$.

\emph{Conformality on $L$.} If $N$ is flat, $L$ is contained in a circle and has zero area. Let $N$ have interior points. We verify the hypotheses of Proposition~\ref{u:prop:conf} for $P=N$, $M_n=N_n$, $M_n'=N_{n,T}$, $R_n=n$, $X_n=X_{n,T}$, $w_n=w_{n,T}$, $\lambda_n=(1-T)^{-1/2}$, along the subsequence of Step~5. (S2) holds, since $X_{n,T}$ multiplies the smooth metric of $\partial N_n$ by $(1-T)^{-1}$ everywhere. (S1): let $B(p(z,n),\rho+2)\subset N$. If $y\in B(p(z,n),\rho+1)$ and $d(o,y)>n$, the point of $[o,y]$ on $\partial B(o,n)$ is in $N$. So it is the point of $Q$ nearest to $y$, and $d_Q(y)=d(o,y)-n$. On $B(p(z,n),\rho)\cap\{d_Q\ge\frac s2\}$ the function $F_\nu$ is therefore the average of $e^{d(o,\cdot)-n}$, a smooth function whose derivatives of each order are bounded there independently of $n\ge1$. For $\nu(n)\to0$ the difference of $F_\nu$ and this function tends to $0$ with all derivatives, and $s\to0$, which gives~(S1).

\emph{The integral estimate} follows from~\eqref{u:eq:disp} as at the end of the proof in \cite{TomE}, with $p'_n\to p$ in the place of $p_n$. $N_T$ and $X_T$ have been chosen before $p$.
\end{proof}

\section{Weight and thin tubes}\label{u:sec:tubes}
\subsection{The weight for subfamilies}
\begin{lemma}\label{u:lem:weight}
Let $o,o_P\in\HH^3$, $\Lambda\ge1$, $R\ge\Lambda+1$, let $w$ be a $q$-qc homeomorphism of\/ $\Sph$ and $d(W(o),o_P)\le c_0$. Let $p_i,y_i\in\HH^3$, $i\in\mathsf I$, be finitely many points with $|d(o,p_i)-R|\le\Lambda$, $d(y_i,W(p_i))\le c_0$, such that a ball of radius one contains at most $n_1$ of the $y_i$. There is a smooth function $\varphi$ on $\HH^3$ with $0<\varphi\le1$, $|d\varphi|\le\varphi$, $\varphi^2-|d\varphi|^2\ge\cosh(d(o_P,\cdot)+1)^{-4}$, $|d\varphi|\le\frac12\varphi$ on the $4$-neighbourhood of $\bigcup B(y_i,1)$, and with
\[
\sum_{i\in\mathsf J}\sup_{B(y_i,4)}\varphi^2\le C\area\Bigl(\bigcup_{i\in\mathsf J}D_{p_i}\Bigr)^{1/q}\qquad\text{for every }\mathsf J\subset\mathsf I,\qquad C=C(q,c_0,\Lambda,n_1).
\]
\end{lemma}
\begin{proof}
In the proof of~\cite[Lemma~26.2]{TomE}, part ``Weight'', $\varphi$ is constructed from the points $y_i$ only, and $\sup_{B(y_i,4)}\varphi^2\le Ce^{-2d(o_P,y_i)}$ is shown for each $i$. In the part ``Mass'' it is shown that $w(D_{p_i})$ has $c_{o_P}$-area at least $C^{-1}e^{-2d(o_P,y_i)}$, and that at most $C$ of the discs $D_{p_i}$ contain a given point. Both hold for every subfamily. By~\cite[(Q4)]{TomB}, for the compact set of maps that are normalized at $(o,o_P)$,
\[
\sum_{i\in\mathsf J}e^{-2d(o_P,y_i)}\le C\,c_{o_P}\text{-}\area\Bigl(w\Bigl(\bigcup_{i\in\mathsf J}D_{p_i}\Bigr)\Bigr)\le C\area\Bigl(\bigcup_{i\in\mathsf J}D_{p_i}\Bigr)^{1/q}.
\]
The ideal boundary enters in \cite{TomE} only through the inclusion $D_{p_i}\subset X^{\delta_R}$, which is not used here.
\end{proof}

\subsection{The cut}
From here to the end of Section~\ref{u:sec:layer} $N,N',L,I,F$ are as in Theorem~\ref{u:thm:main}, $L\neq\emptyset$, and $K_e\ge T$ on $\partial N$ with $T\in(0,\frac12]$. Then $K_e\ge T$ on $\partial N'$. We replace $F$ by the map $F_0$ of Proposition~\ref{u:prop:F0} and denote it by $F$. So the dilatation $4q$ of $F$ and the bound $C_F$ of $d(W_F,I)$ are universal. $L'=\bi N'=F(L)$ has no interior points.

\emph{Base points.} By Lemma~\ref{u:lem:hullbd}(b) and the theorem of Carath\'eodory there are a finite set $\mathcal E_0=\{x_0,\dots,x_m\}\subset\partial N$, points $o\in N,o'\in N'$ and $r_1,\rho_1>0$ such that
\begin{equation}\label{u:eq:base}
B(o,4r_1)\subset\conv G^0_{\rho_1},\quad B(o',4r_1)\subset\conv I(G^0_{\rho_1}),\quad d(o,x_k),d(o',I(x_k))<\rho_1\ (k\le m),
\end{equation}
where $G_r^0$ is the union of the path discs of radius $r$ around the points of $\mathcal E_0$. One takes the vertices of tetrahedra in $\partial N$ and in $\partial N'$ and the preimages of the latter. The points $x_k$ may lie in different components.

\emph{The cut of $N$} is that of~\cite[Sec.~29]{TomE}. We use its notation: a constant $D_0$ in the definition of thinness, $a_1(T)$, $\eta_1(T)$, $\mathsf m_c$, the sets $E_{x,s}$, the points $x_i\in\partial N$ with $|d(o,x_i)-R|\le\mathsf m_c$ and mutual distances at least $10$, the diameters $g_i\le C\eta_1$, the numbers $s_i\in[d(o,x_i),d(o,x_i)+g_i]$, $E_i=E_{x_i,s_i}$ and
\[
N_c=N\setminus\bigcup E_i,\qquad L_c=\bi N_c .
\]
Here $D_0$ is chosen larger than a constant that depends on $q,C_F$. This is allowed, since both are universal; it has nothing to do with the constant of the same name in the proof of Theorem~\ref{u:thm:map}. The definition of $E_{x,s}$, the choice of the $x_i$ and the proof that the closures of the $E_i$ are disjoint use only the convexity of $N$, $o\in N$, and the thinness near $x_i$. \cite[Lemma~29.1]{TomE} holds with the same proof, since no component of $\partial N$ is mentioned there. The sets $E_i$ may contain whole components of $\partial N$ and points of $L$ in their closure; they may also be bounded.

\emph{The sections.} Let $\mathsf Z_i=N\cap\partial B(o,s_i)\cap B(x_i,2)$. It is open and closed in $N\cap\partial B(o,s_i)$ and has diameter at most $C\eta_1$. Near $x_i$ the surface $\partial N$ is a radial graph over an axis in the interior of $N$, with slopes at most $C\eta_1$, and $N$ contains points at distance at least $\frac{29}{10}$ beyond $x_i$. So $d(o,\cdot)$ is strictly increasing on the lines of constant angle in $\partial N$, and $k_i=\partial N\cap\mathsf Z_i$ is a graph over the circle of angles, a core curve of the tube. $\mathsf Z_i$ is the disc in $\partial B(o,s_i)$ that is bounded by $k_i$ and star-shaped about the axis. By the concavity of the widths, as in the proof of~\cite[Lemma~29.1]{TomE}(c), the sections of $N$ at distance at most one from $x_i$ have diameters between $cg_i$ and $Cg_i$. Hence
\begin{equation}\label{u:eq:areag}
c\,g_i\le A(x_i)\le C\,g_i ,
\end{equation}
and the path distance of two points of this part of the tube is between the difference of their axial coordinates and this difference plus $Cg_i$.

\emph{Ideal points.} If $\zeta\in L$, the ray $[o,\zeta)$ is in $N$. If it meets $\mathsf Z_i$, a neighbourhood of $\zeta$ in the closure of $N$ belongs to the closure of $E_i$ and $\zeta\in\bi E_i$. If it meets no $\mathsf Z_i$, it is contained in $N_c$. Therefore $L$ is the disjoint union of $L_c$ and the sets $\bi E_i$, which are open and closed in $L$. If $\zeta\in L\setminus L_c$, $[o,\zeta)$ meets some $B(x_i,2)$, and
\begin{equation}\label{u:eq:cutideal}
d(p(\zeta,R),\partial N)\le\mathsf m_c+4 .
\end{equation}
So the hypothesis of Lemma~\ref{u:lem:bad}(c) is satisfied for $L_c$ with $\Lambda_1=\mathsf m_c+4$, for fixed $T$ and $\mathsf m_c$.

\emph{The cut of $N'$.} Since $A(I(x_i))=A(x_i)<a_1$, $N'$ is $\eta_1$-thin at $I(x_i)$, and $d(o',I(x_i))\to\infty$ uniformly in $i$ for $R\to\infty$, because $d(W_F,I)\le C_F$. Let $s_i'\in[d(o',I(x_i)),d(o',I(x_i))+g_i]$ be such that $\partial N'\cap\partial B(o',s_i')$ has zero area, and let $E'_i\subset N'$ and $\mathsf Z_i'$ be defined with $o'$, $I(x_i)$ and $s'_i$. Let $c_i\subset\partial N$ be a core curve of the tube at $x_i$ at axial distance $C_8g_i$ before the cut, where $C_8$ is a large universal constant, oriented such that the part of the tube beyond $c_i$ is on its left. Let $B_i^+\subset\bd N$ be its left side, and $B_i'^+$ the left side of $I(c_i)$ in $\bd N'$.

\begin{lemma}\label{u:lem:second}
For $R$ larger than a number that depends on $N,N',o,o',F$ the following holds for all $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The surface $\partial N'$ contains points of the tube at $I(x_i)$ at distance at least $2$ beyond $I(x_i)$, as seen from $o'$. $B_i^+$ is the union of $\overline{E_i}\cap\bd N$ and a part of the tube of length at most $Cg_i$, and $B_i'^+$ is the union of $\overline{E_i'}\cap\bd N'$ and such a part. Closures are taken in the closed ball.
\item $I(\partial N\cap B_i^+)=\partial N'\cap B_i'^+$ and $F(\bi E_i)=\bi E_i'$.
\item The closures of the sets $E_i'$ are disjoint, $N_c'=N'\setminus\bigcup E'_i$ is closed and convex, $K_e\ge T$ on $\partial N_c'$, and $F(L_c)=\bi N'_c$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Directions.} Let $\zeta$ be the axial coordinate at $x_i$ increasing away from $o$, $\zeta(x_i)=0$, and $\zeta'$ that at $I(x_i)$, increasing away from $o'$. We show that $\zeta'I$ is increasing in $\zeta$ on the tube, up to errors $C\eta_1$. The tube may end at distance about $3$ beyond $x_i$, but before $x_i$ it has length at least $D_0/2$, since $[o,x_i]\subset N$ is close to its axis. Let $p^+=x_i$, and let $p^-\in\partial N$ be a point of the tube with $|\zeta(p^-)+D_0/4|\le1$. The segment $[o,p^+]$ passes at distance at most $1$ from $p^-$. By~\cite[Lemma~25.3]{TomE}(c) and the stability of quasi-geodesics $[W_F(o),I(p^+)]$ passes at distance at most $C$ from $I(p^-)$, where $C$ is universal. The path distance of $I(p^+)$ and $I(p^-)$ is that of $p^+$ and $p^-$, and $N'$ is thin at $I(x_i)$. Near a segment the path distance on the boundary exceeds the distance in $\HH^3$ by at most $3$. So $d(I(p^+),I(p^-))\ge\frac{D_0}4-5$, and
\[
d(W_F(o),I(p^+))-d(W_F(o),I(p^-))\ge\tfrac{D_0}4-C\ge2
\]
by the choice of $D_0$. The distance $d(W_F(o),o')$ is finite and does not depend on $R$. The gradient of $d(o',\cdot)-d(W_F(o),\cdot)$ at $y$ is the difference of two unit vectors whose angle is that under which $o'$ and $W_F(o)$ are seen from $y$. It tends to $0$ for $d(o',y)\to\infty$. Hence $d(o',I(p^+))-d(o',I(p^-))\ge1$ for all $i$ if $R$ is large, and $I(p^-)$ lies before $I(x_i)$ in the tube of $N'$, as seen from $o'$. This proves the claim on the directions.

(a) $\partial N$ contains points of the tube at path distance at least $\frac{29}{10}$ beyond $x_i$. Their images lie beyond $I(x_i)$ at the same path distance, which gives the first claim. So the remarks on sections before the lemma hold for $N'$ at $I(x_i)$ as well, and since $A(I(x_i))=A(x_i)$, \eqref{u:eq:areag} shows that the sections of $N'$ at distance at most one from $I(x_i)$ have diameters between $cg_i$ and $Cg_i$. The set $V_i=\bd N\cap(E_i\cup\bi E_i)$ is open and closed in $\bd N\setminus k_i$: for a limit point $x\in\partial N\setminus k_i$ of $V_i$ either $d(o,x)>s_i$, and $x\in E_i$, or $d(o,x)=s_i$ and $x\in\mathsf Z_i\cap\partial N=k_i$; for ideal points this has been shown above. $V_i$ contains the part of the tube beyond $k_i$ and not the part before $k_i$. So it is one of the two components of $\bd N\setminus k_i$, and $\overline{E_i}\cap\bd N=V_i\cup k_i$. As $c_i$ is before $k_i$, $B_i^+$ is the union of this set and the annulus between $c_i$ and $k_i$. The same holds for $N'$, $E'_i$ and $k'_i=\partial N'\cap\mathsf Z_i'$. The curve $I(c_i)$ consists of points whose path distance from $I(x_i)$ is between $(C_8-C)g_i$ and $(C_8+C)g_i$. By the first claim it is before $k'_i$, at axial distance between $cg_i$ and $Cg_i$ from it. Since $I$ preserves the orientation and maps the part beyond $c_i$ to the part beyond $I(c_i)$, the latter is on the left of $I(c_i)$.

(b) is Lemma~\ref{u:lem:sides} for $c_i$, since $L\cap B_i^+=\bi E_i$ and $L'\cap B_i'^+=\bi E_i'$ by~(a).

(c) We first show $B_i^+\cap B_l^+=\emptyset$ for $i\neq l$. The closures of $E_i$ and $E_l$ in $\HH^3$ are disjoint, and $\bi E_i\cap\bi E_l=\emptyset$, since a ray that meets $\mathsf Z_i$ and $\mathsf Z_l$ would contain common points of $E_i$ and $E_l$. The two annuli are disjoint, because they are $C\eta_1$-close to $x_i$ and $x_l$ and $d(x_i,x_l)\ge10$. Suppose that a point $u$ of the annulus at $x_i$ is in $\overline{E_l}$. Then $[o,u]$ meets $\mathsf Z_l$, which is $C\eta_1$-close to $x_l$, and $d(o,u)-s_l\ge10-C\eta_1$. For $v\in\mathsf Z_i$ the point of $[o,v]$ at distance $s_l$ from $o$ is in $N$ and $C\eta_1$-close to that of $[o,u]$, so it is in $\mathsf Z_l$, and $d(o,v)=s_i>s_l$. Hence $v\in E_l\cap\overline{E_i}$, a contradiction.

Suppose now that $x$ is in the closures of $E'_i$ and $E'_l$ in $\HH^3$, $i\ne l$. Then $d(o',x)\ge s_i'$, and $[o',x]$ meets the compact set $\mathsf Z_i'$; the same holds for $l$. We prolong $[o',x]$ beyond $x$ to its last point $\bar x$ in the closure of $N'$. It belongs to $\bd N'$ and to $\overline{E'_i}\cap\overline{E'_l}$, hence to the open sets $B'^+_i$ and $B'^+_l$ of $\bd N'$. So $B'^+_i\cap B'^+_l$ is open in $\bd N'$ and not empty. Since $L'$ has no interior points in $\Sph$, every point of $L'$ is a limit of points of $\partial N'$ by Lemma~\ref{u:lem:hullbd}(b), and the intersection contains a point of $\partial N'$. By~(b) $B_i^+\cap B^+_l\neq\emptyset$, a contradiction.

The sets $E'_i$ are open in $N'$, and there are finitely many. As their closures are disjoint, $N'_c$ is near each of its points equal to $N'$ or to $N'\cap\overline{B(o',s_i')}$ for one $i$, and it is star-shaped with respect to $o'$. As in~\cite[Lemma~29.1]{TomE}(a) it is convex with $K_e\ge T$. The description of the ideal points holds for $N'$ and $o'$ as well, so $F(L_c)=\bi N'_c$ follows from $F(L)=L'$ and~(b).
\end{proof}

\cite[Lemma~29.1]{TomE} holds for $N'_c$ on the image of the layer. For~(a) this has been shown. For~(b) let $x'=I(x)\in\partial N'\cap\partial N'_c$. In the first part of the proof in \cite{TomE} it is shown that $A(x)\ge ca_1$, and $A(x')=A(x)$; the second part applies to $N'$. In~(c) the points of $N'$ in the tube at distance at least $2$ beyond the cut, up to $C\eta_1$, replace those at distance $\frac52$.

We fix the discs $A_i\subset\partial N_c$ and $A'_i\subset\partial N_c'$ that are bounded by $c_i$ and $I(c_i)$ and contain the caps $\mathsf Z_i$ and $\mathsf Z_i'$. They have diameter at most $Cg_i$, and by Lemma~\ref{u:lem:second} $I$ maps $\partial N_c\setminus\bigcup A_i$ onto $\partial N_c'\setminus\bigcup A_i'$. Let $\xi'\colon\partial N_c\to\partial N_c'$ be equal to $I$ off the discs $A_i$ and a homeomorphism $A_i\to A_i'$ on them.
\begin{corollary}\label{u:cor:start}
$(N_c,\id,\id)$ with $o_P=o$ and $(N_c',\xi',F)$ with $o_P=o'$ are marked sets over $(N_c,o)$ in the sense of Definition~\textup{\ref{u:def:marked}}, with a universal $q$, and with a $c_0$ that is universal in the first case and depends on $N,N',o,o',F$, but not on $R,\mathsf m_c$, in the second case.
\end{corollary}
\begin{proof}
$L_c\subset L$ has no interior points, $F$ is conformal on it, and $F(L_c)=\bi N_c'$ by Lemma~\ref{u:lem:second}(c). The bound for $d(W_F,\xi')$ follows from $d(W_F,I)\le C_F$, since the discs $A_i,A_i'$ have diameter at most $C$.
\end{proof}

\section{Rough boundaries}\label{u:sec:rough}
\begin{proposition}\label{u:prop:rough}
Let $(P,\xi,w)$ be a marked set over $(N_c,o)$ with the constants $(q,c_0)$, $K_e\ge T_1$ on $\partial P$, $T_1\le\frac12$, and let one of the paths $(a)$, $(b)$ of~\cite[Prop.~31.1]{TomE} be given, with the end metric $h_0$. Suppose that $P=P(R)$ converges on compact sets to a fixed set with interior points for $R\to\infty$, that $\mathcal E_0\subset\mathcal E\subset\partial N_c$ are finite and do not depend on $R$, that $B(o_P,3r_1)$ is contained in the convex hull of $G^0_{\rho_1}$, the union of the path discs of radius $\rho_1$ around $\xi(x_k)$, $x_k\in\mathcal E_0$, and that $T,\mathsf m_c$ and in case $(a)$ the width of the layer are fixed. For $R\ge R_0$ there are $P_1\in\cC$ with interior points and $K_e\ge\frac{T_1}4$, an isometry $\mathsf X$ of $(\partial P,h_0)$ onto $\partial P_1$, and a qc homeomorphism $w_1$ of\/ $\Sph$ such that the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(P_1,\mathsf X\xi,w_1w)$ is a marked set over $(N_c,o)$, with constants that depend on $T_1,q,c_0$ and in case $(a)$ on the lower bound $a$ of the areas only. In particular $w_1$ is conformal on $\bi P$ and $w_1w$ on $L_c$.
\item There are numbers $\eps_R^*$, independent of $\mathcal E$, with $\eps_R^*\to0$ for $R\to\infty$ and
\[
\sup\{d(\mathsf X(y),y):y\in G_r\}\le C(r,\mathcal E)(\eps_R^*)^{1/4}\qquad\text{for }R\ge R_0(r,\mathcal E),
\]
where $G_r$ is the union of the path discs of radius $r$ around the points $\xi(x)$, $x\in\mathcal E$.
\item In case $(a)$ $\mathsf X$ maps the interior of $\mathcal S_0$ to a smooth surface in $\HH^3$.
\end{enumerate}
$(P_1,\mathsf X,w_1)$ does not depend on $\mathcal E\setminus\mathcal E_0$. The boundaries may be disconnected.
\end{proposition}
\begin{proof}
We go through the steps of the proof of~\cite[Prop.~31.1]{TomE}.

\emph{Steps 1 to 3 and 6} concern the compact convex sets $M=P\cap\overline{B(o_P,R')}$, their smooth approximations $X^j\colon S\to\partial M^j$, $S=\partial M$, the realizations $X^j_t\colon S\to\partial M_t^j$ of the path and the limit $j\to\infty$. The boundaries are spheres, and~\cite[Thm.~25.2]{TomE} is applied to spheres. These steps are unchanged.

\emph{Step 4.} The points are $z_i\in\partial P$, $p_i=\xi^{-1}(z_i)\in\partial N_c$ with $|d(o,p_i)-R|\le\Lambda_0$, where $\Lambda_0$ is fixed, and $y_i=X_t^j(z_i)$ near $W_tW(p_i)$. The area of the ideal boundary enters only in the bound of $\sum_i\sup_{B(y_i,4)}\varphi^2$. The points of the cap $\mathsf Z_i$ have distance at most $Cg_i\le1$ from $x_i\in\partial N$. So $d(p_i,\partial N)\le1$ for all $i$, and $\nd_L(p_i)\ge2\pi e^{-2}$ by~\eqref{u:eq:near}. Lemma~\ref{u:lem:weight} for a map that belongs to $w_tw$, whose dilatation is at most a constant $q_1$, bounds the sum by $C\eps_R^*$ with
\[
\eps_R^*=\area\mathsf B_R(2\pi e^{-2},\Lambda_0)^{1/q_1},
\]
which tends to $0$ by Lemma~\ref{u:lem:bad}(b). The rest of Step~4 is unchanged. For the second path in case~$(b)$ the points $p_i,z_i$ are the same.

\emph{Step 5.} We use Lemma~\ref{u:lem:disp} for the points $\xi(x_k)$. If $X^j_t$ is centred, then $d(W_t(o_P),o_P)\le C$ as in \cite{TomE}, and $d(W_tX^j,X_t^j)\le C$. Hence
\[
d(X_t^j(\xi(x_k)),o_P)\le C\,d(X^j(\xi(x_k)),o_P)+C\le C\,d(x_k,o)+C ,
\]
which is~(D4) with a bound that does not depend on $R,R',j,t$. For large $R$ the metric is not changed on $G_{r+1}$. The lower bound of the areas of small discs around the points of $G_r$ follows as in \cite{TomE} from the convergence of $P(R)$ on compact sets.

\emph{Step 7: $R'\to\infty$.} Let $\mathsf X^{R'}\colon(S,h_0)\to\partial M_0^{R'}$ be the isometries and $w^{R'}$ the homeomorphisms of Step~6, $d(W^{R'},\mathsf X^{R'})\le C$. For a subsequence $\overline M_0^{R'}\to\overline P_1$, and $P_1$ contains a ball around $o_P$. The points $\mathsf X^{R'}(\xi(x_0))$ are bounded, and the maps $\mathsf X^{R'}$ are Lipschitz for the path metric of $S$ with constants that do not depend on $R'$. We choose a countable dense set in $\partial P$ and a subsequence for which $\mathsf X^{R'}$ converges on it; bounded points have bounded images by Lemma~\ref{u:lem:limit}(b), in all components. So there is a map $\mathsf X$ with $\mathsf X^{R'}(q_{R'})\to\mathsf X(q)$ if $q_{R'}\to q\in\partial P$. The metric $h_0$ is equal to that of $\partial P$ outside a bounded set $Y_*$ that does not depend on $R'$. A curve in $S$ that begins in a bounded set and has bounded $h_0$-length does therefore not reach $\partial B(o_P,R'-1)$ for large $R'$. Hence the $h_0$-distance of $q,q'\in\partial P$ in $S$ is that in $\partial P$ for large $R'$ if they are in one component, and it tends to $\infty$ if they are not. By~\cite[Lemma~3.9]{TomE} $\mathsf X$ preserves the distances in $[0,\infty]$. By Lemma~\ref{u:lem:limit}, applied to $M_j=P\cap\overline{B(o_P,R')}$, $M=P$, $M'_j=M_0^{R'}$, $w^{R'}\to w_1$ for a subsequence, $\mathsf X$ is onto $\partial P_1$, $d(W_1,\mathsf X)\le C$ and $w_1(\bi P)=\bi P_1$. So $w_1w(L_c)=\bi P_1$. The curvature bound and the estimate follow as in Step~7 of \cite{TomE}, and~(iii) is Step~8 there.

\emph{Conformality.} Let $R$ be fixed and $\bi P\neq\emptyset$. We use Proposition~\ref{u:prop:conf} for the set $P$ and the base point $o_P$. In the steps above there are the smooth approximations $X^j\colon S\to\partial M^j$, which converge to the inclusion for $j\to\infty$, the maps $X_0^j\colon S\to\partial M_0^j$ at the end of the path (or of both paths) and homeomorphisms $w^j_0$ with $d(W_0^jX^j,X_0^j)\le C$. For subsequences $w_0^j\to w^{R'}$ for $j\to\infty$, and $w^{R'}\to w_1$. The constants do not depend on $j$ and $R'$. The metrics of the smooth surfaces are changed only on $Y_*$. Let $S'$ be the part of $S\cap\partial B(o_P,R')$ at path distance at least $1$ from $\partial P$. There the metric of $S$ is smooth, $K_e=\coth^2R'$, and by~\cite[Lemma~27.3]{TomE} the metrics of $M^j$ converge to it smoothly on a neighbourhood of $S'$. By~\cite[Lemma~26.3]{TomE} the shape operators of $\partial M^j$ are bounded there with all derivatives, and the maps $X^j$ converge smoothly on $S'$. For each $R'$ there is thus $j=j(R')$ such that $X^j$ is $\frac1{R'}$-close to the inclusion on $S'$, in $C^k$ for $k\le R'$, and $\sup\dist(w_0^j,w^{R'})\le\frac1{R'}$. For a sequence $R'=R_n\to\infty$ let $M_n=M^j$, $M_n'=M_0^j$, $X_n=X_0^j(X^j)^{-1}$, $w_n=w_0^j$, $\lambda_n=1$, $j=j(R_n)$. Then $w_n\to w_1$ uniformly. If $B(p,\rho+2)\subset P$ for the point $p$ at distance $R_n$ from $o_P$ on a ray to a point of $\bi P$, the part of $S$ in $B(p,\rho+1)$ is contained in $S'$, which gives~(S1), and does not meet $Y_*$ for large $n$, which gives~(S2). The set $\partial M_0^j$ is smooth by~\cite[(K1)]{TomE}. So $w_1$ is conformal on $\bi P$, and $w_1w$ is conformal on $L_c$, because $w$ is.
\end{proof}

\section{The symmetric cut and good points}\label{u:sec:cut}
\subsection{The sets that are compared}\label{u:sec:sharp}
Steps~1 and~2 of~\cite[Sec.~31.2]{TomE} are applied to the marked sets of Corollary~\ref{u:cor:start}, with Proposition~\ref{u:prop:rough} in the place of~\cite[Prop.~31.1]{TomE}. Step~1 (case~$(b)$) gives $N^1,N'^1$ with $K_e\ge T/4$ and an isometry $I^1\colon\partial N^1\to\partial N'^1$, defined on all components, because the maps of the marked sets are onto the whole boundaries. In Step~2 (case~$(a)$) we write $L_1$ for the number $L$ of \cite{TomE}; \cite[Prop.~30.1]{TomE} is applied to $\partial N^1$ and the compact set $\mathcal S_0=\xi_1(\mathcal S(L_1))$, where $\mathcal S(l)=\{x\in\partial N_c:|d(o,x)-R|\le l\}$. We get sets with $K_e\ge T/16$, an isometry $I^\sharp\colon\partial N^\sharp\to\partial N'^\sharp$ and marked sets
\begin{equation}\label{u:eq:sharp}
(N^\sharp,\xi,w),\qquad(N'^\sharp,\xi',w')\qquad\text{over }(N_c,o).
\end{equation}
By Proposition~\ref{u:prop:rough}, applied twice, $w$ and $w'$ are conformal on $L_c$. The constants $(q,c_0)$ of the first set depend on $T$ only. Outside the discs at the ends $I^\sharp\xi=\xi'$, and these discs have bounded diameter, so $d(I^\sharp\xi,\xi')\le C$. We write $P=N^\sharp$, $P'=N'^\sharp$, $I_P=I^\sharp$, $X_c=\bi P=w(L_c)$.

\emph{The comparison map.} Let $G_P=w'w^{-1}$. Then $G_P(\bi P)=w'(L_c)=\bi P'$, and $G_P$ is conformal on $\bi P$. For $x\in\partial N_c$ the points $W_{G_P}(\xi(x))$, $W_{G_P}W(x)$, $W'(x)$, $\xi'(x)$, $I_P(\xi(x))$ have bounded mutual distances by~\cite[Lemma~25.3]{TomE}(c), so $\sup_{\partial P}d(W_{G_P},I_P)<\infty$. This bound depends on $N,N'$, but only its finiteness is used. If $\bi P\ne\emptyset$, Proposition~\ref{u:prop:F0} for $P,P',I_P,G_P$ gives a $4q$-qc map $F_P$ with universal $q$ and
\begin{equation}\label{u:eq:FP}
F_P(\bi P)=\bi P',\quad F_P\text{ conformal on }\bi P,\quad d(W_{F_P},I_P)\le C\text{ on }\partial P,\quad C\text{ universal}.
\end{equation}
The functions $\eps,\eps'$ are chosen as in~\cite[Thm.~27.2]{TomE}, Step~1. If $\bi P=\emptyset$, $\partial P$ is a sphere of large diameter for large $R$, $F_P$ is the map of Theorem~\ref{u:thm:map}(c), and conformality is an empty condition.

\subsection{Barycentric extension}
For $x\in\HH^3$ let $\sigma_x$ be the area measure of $c_x$, divided by $4\pi$. For a qc homeomorphism $w$ of $\Sph$ let $W(x)$ be the conformal barycentre of $w_*\sigma_x$~\cite{DE86}; it is defined, since this measure has no atoms. For isometries $A,B$ the map $AWB$ belongs in this way to $AwB$, and $W(x)$ depends continuously on $(w,x)$, for uniform convergence of $w$. The $q$-qc maps that are $1$-normalized at $(o,o)$ form a compact set. By naturality $W$ has therefore distance at most $C(q)$ from every map that belongs to $w$ in the sense of Section~\ref{u:sec:conv}. In Sections~\ref{u:sec:cut} to~\ref{u:sec:layer} $W$ and $W_{F_P}$ are the barycentric extensions. This changes the constants $c_0$ by $C(q)$ only.

\begin{lemma}\label{u:lem:unifW}
If $q$-qc maps $w_j$ converge to $\id$ uniformly, then $W_j\to\id$ uniformly on $\HH^3\cup\Sph$ for a metric of the closed ball, where $W_j=w_j$ on $\Sph$.
\end{lemma}
\begin{proof}
On compact subsets of $\HH^3$ this is the continuity. Let $y_j\in\HH^3$, $y_j\to\zeta\in\Sph$, and let $\zeta_j$ be the end of the ray from $o$ through $y_j$. By~\cite[Lemma~25.3]{TomE}(c),(d) $W_j(y_j)$ has distance at most $C(q)$ from the ray $[W_j(o),w_j(\zeta_j))$, and $d(W_j(o),W_j(y_j))\to\infty$. As $W_j(o)\to o$ and $w_j(\zeta_j)\to\zeta$, $W_j(y_j)\to\zeta$.
\end{proof}

\subsection{The cut}
For a non-empty closed convex set $\cK$ and a level $l\in\{2,4\}$ let
\[
F^l_{\cK}(x)=\int k_l(d(x,y))\bigl(e^{d(y,\cK)}-e^l\bigr)dv(y)
\]
be the function of~\cite[Thm.~27.2]{TomE}, Step~2, with a fixed kernel for each level. By that step $\Hess F_\cK^l\ge cg$ and $|\nabla F^l_\cK|\ge\frac12$ on $\{\frac12\le d(\cdot,\cK)\le l+1\}$, all derivatives are bounded there, $\{d(\cdot,\cK)\le l-\frac12\}\subset\{F_\cK^l\le0\}\subset\{d(\cdot,\cK)\le l+\frac12\}$, $F^l_\cK\le-c<0$ on $\{d(\cdot,\cK)\le l-1\}$, and $\{F_\cK^l\le0\}$ is convex. Let
\begin{equation}\label{u:eq:cutsets}
\begin{gathered}
\cK=\overline{\mathrm{conv}}\,W(B(o,R)),\qquad\cB_2=\{F^2_\cK\le0\},\qquad\cB=\{F^4_{\cB_2}\le0\},\\
\cK'=\overline{\mathrm{conv}}\,W_{F_P}(\cB_2),\qquad\cB'=\{F^4_{\cK'}\le0\}.
\end{gathered}
\end{equation}
The same operation is applied to $\cB_2$ and to $\cK'$. In \cite{TomE} $\cB_2$ is used in the place of $\cB$, and $\cB'$ has a large level $R_1$; then the strain is of order one everywhere.

\begin{lemma}\label{u:lem:cutbounds}
The assertions \textup{(i)}, \textup{(ii)} on the depth and~\cite[(27.2)]{TomE} in~\cite[Thm.~27.2]{TomE}, Step~2, hold for $\cB$ and $\cB'$, with $B(y,l)\subset\cB_2$ in \textup{(ii)} and a constant $e_0=e_0(q,c_0)$. The sets $P_R$ and $P'_R$, defined by $P\cap\cB$ and $P'\cap\cB'$ and the smoothing of the edges in Step~3 there, have the properties stated there. $W_{F_P}(P_R)$ and $P_R'$ are $C$-close, and $d(\Phi_R,W_{F_P})\le C_J$ for the homeomorphism $\Phi_R\colon S_1(P_R)\to S_1(P_R')$ with $\cG^1_{P_R'}\Phi_R=F_P\cG^1_{P_R}$.
\end{lemma}
\begin{proof}
\emph{Depth and edges.} (i) is unchanged, and $\cK\subset\cB_2\subset\cB$. (ii) now says that $B(y,l)\subset\cB_2$ implies $B(W_{F_P}(y),l/C-C)\subset\cK'$, with the proof in \cite{TomE}. $\cB_2$, $\cB$ are in bounded neighbourhoods of $W(B(o,R))$, and $\cK',\cB'$ in bounded neighbourhoods of $W_{F_P}(\cB_2)$. The proof of~\cite[(27.2)]{TomE} uses only this, (i) and (ii).

\emph{Step 3 of \textup{\cite{TomE}}} uses the properties of the functions $F^l$ and that $\partial P$ is regular near the edges. With several components one point has to be added: other parts of $\partial P$ are not near. Let $p\in\partial P$ be in the layer. By~\cite[Lemma~26.3]{TomE} $P$ contains for every point $x$ of the path disc of radius $i_0/2$ around $p$ a ball of a fixed radius that touches $\partial P$ at $x$. These balls cover a one-sided collar of the disc in the interior of $P$. A point of $P$ just outside the disc, near $p$, would make points of the disc interior points of $P$. So $\partial P$ meets $B(p,c)$ only in this disc, and the signed distance from $\partial P$ is smooth with bounds near $p$. The boundary of $P_R$ is a sphere that may contain parts of several components of $\partial P$. For $P'$ the inner point is found as in \cite{TomE}.

\emph{The sets correspond.} This replaces the first part of Step~4 of \cite{TomE}. $W_{F_P}(P)$ and $P'$ are $C$-close by Lemma~\ref{u:lem:marked} for $(P',I_P,F_P)$ over $P$. Let $y\in P_R$. Then $y$ is $C$-close to $W(b)$ with $b\in B(o,R)$. For $t\ge1$ let $y_t$ be the point of $[o_P,y]\subset P$ at distance $t$ from $y$, or $y_t=o_P$ if $d(o_P,y)<t$. By~(i), $B(y_t,t/C-C)\subset\cK\subset\cB_2$ for large $R$, and by~(ii) $B(W_{F_P}(y_t),t/C-C)\subset\cK'$. There is $u\in P'$ with $d(u,W_{F_P}(y_t))\le C$. We fix $t$ such that $B(u,2)\subset\cK'$. There $F^4_{\cK'}\le-c$, so $u\in P_R'$, and $d(u,W_{F_P}(y))\le C$. Conversely let $y\in P'_R$. There are $a\in P$ and $b\in\cB_2$ with $W_{F_P}(a)$ and $W_{F_P}(b)$ $C$-close to $y$, so $d(a,b)\le C$. By~(i) the point $a_t$ of $[o_P,a]$ has $B(a_t,2)\subset\cK$ for a suitable constant $t$. Hence $a_t\in P_R$, and $W_{F_P}(a_t)$ is $C$-close to $y$. The proof of the last claim in Step~4 of \cite{TomE} uses only that the sets are $C$-close.
\end{proof}
Let $a_A$ be the constant of Lemma~\ref{u:lem:relative} below for $\mathsf{geo}_1$ and $C_J$, and let $D_1$, $P_0\subset\partial P_R\cap\partial P$ and $\sE=\overline{\partial P_R\setminus P_0}$ be as in~\cite[Thm.~27.2]{TomE}, Step~5. All feet of points of $\sE$ have distance between $R-C$ and $R+e_0$ from $o$. On the $a_A$-neighbourhood of $\sE$ and near its image the surfaces have bounded geometry $\mathsf{geo}_1$, and $\pi_{P_R}$, $\pi_{P_R'}$ are diffeomorphisms there. We put there
\[
\Phi^\flat=\pi_{P_R'}\Phi_R\pi_{P_R}^{-1}=\cG_{P_R'}^{-1}F_P\cG_{P_R},
\]
with the normal maps $\cG$ of the smooth parts of the surfaces. $\Phi^\flat$ is uniformly qc, and $\Phi^\flat$ and its inverse have uniform moduli of continuity, because $F_P$ is $d$-normalized at $(x,\Phi_R(x))$ with a constant $d$.

\subsection{Good points}
Let $\nd(p)=\nd_{X_c}(p)$ for $p\in\partial P_R$.
\begin{definition}\label{u:def:Psi}
Let $\varsigma\in(0,1)$ be a small constant that depends on $\mathsf{geo}_1$ and the moduli of $\Phi^\flat$, and let $k\ge0$ be a fixed smooth function on $[0,\infty)$, constant near $0$, with support in $[0,\varsigma]$ and $\int_{\R^2}k(|v|)dv=1$. For $x\in\sE$ at distance at least $1$ from $\partial\sE$ let $\Psi_{\sG}(x)$ be the centre of mass in $\partial P_R'$ of the image of the measure $k(|v|)\,dv$ on $T_x\partial P_R$ under $v\mapsto\Phi^\flat(\exp_xv)$, that is, the critical point of $u\mapsto\frac12\int k(|v|)\,d_{\partial P_R'}(\Phi^\flat(\exp_xv),u)^2dv$ in a small disc.
\end{definition}
If $\Phi^\flat$ is an isometry near $x$, then $\Psi_{\sG}(x)=\Phi^\flat(x)$. In the variable $y=\exp_xv$ the kernel is a smooth function of $(x,y)$, and $\Phi^\flat$ is not differentiated. By the implicit function theorem $\Psi_\sG$ is smooth, its derivatives of all orders are bounded by constants that depend on $\mathsf{geo}_1$ and the moduli, and it depends continuously, in $C^k$ for all $k$, on $\Phi^\flat$ in $C^0$ and on the metrics in $C^\infty$.

\begin{lemma}[good points]\label{u:lem:good}
Let $\mathsf m_c$, $L_1$ and the constants of the first set in~\eqref{u:eq:sharp} be fixed. For every $\eta>0$ there are $\eps>0$ and $R_0$ such that for $R\ge R_0$ and $p\in\sE$ with $\nd(p)\le\eps$ the following holds on the path disc of radius $6$ around $p$ in $\partial P_R$. The distance of the disc from $\partial P$ is at least $1/\eta$, $\Psi_\sG$ is defined on it and is an immersion,
\[
d(\Psi_\sG,\Phi^\flat)\le\eta,\qquad|\Psi_\sG^*g_{\partial P_R'}-g_{\partial P_R}|_{C^4}\le\eta .
\]
\end{lemma}
\begin{proof}
The first claim is~\eqref{u:eq:near}. If the rest is false, there are $\eta>0$, $R_j\to\infty$ and $p_j\in\sE_j$ with $\nd(p_j)\to0$ for which it fails. Let $x_j\in N_c(R_j)$ be a foot of $p_j$. By~\eqref{u:eq:trans} for $w_j^{-1}$ $\nd_{L_c}(x_j)\le C\nd(p_j)^{1/q}\to0$. By Lemma~\ref{u:lem:unif} for $w_j$ at $x_j$ and for $F_j=F_P$ at $p_j$ there are isometries $a_j,b_j,b_j'$ with $a_j(x_j)=o$ and
\[
b_jw_ja_j^{-1}\to\id,\qquad b_j'F_jb_j^{-1}\to\id\qquad\text{uniformly on }\Sph .
\]
For the second statement we use that $b_j(p_j)$ is bounded. By naturality and Lemma~\ref{u:lem:unifW} the extensions $b_jW_ja_j^{-1}$ and $b_j'W_{F_j}b_j^{-1}$ converge to $\id$ uniformly on the closed ball.

\emph{The sets.} Since $|d(o,x_j)-R_j|\le C$, for a subsequence the closures of the balls $a_jB(o,R_j)$ converge in the closed ball to the closure of a horoball $\cH$, and so do those of $b_jW_j(B(o,R_j))$. In the projective model the closed convex hull is that of $\R^3$ and depends continuously on the set. Hence the closures of $b_j\cK_j$ converge to the closure of $\cH$, and $d(\cdot,b_j\cK_j)\to d(\cdot,\cH)$ locally uniformly. In the integral for $F^2$ all derivatives fall on the kernel. So $F^2_{b_j\cK_j}\to F^2_\cH$ on compact sets with all derivatives, and since the gradients do not vanish on the zero sets, $b_j\cB_{2,j}\to\cH_2:=\{F^2_\cH\le0\}$ on compact sets. The closures converge in the closed ball as well, because points of $b_j\cB_{2,j}$ have distance at most $3$ from $b_j\cK_j$. We repeat the argument with $b_j'W_{F_j}b_j^{-1}$, $b_j\cB_{2,j}$ and $\cH_2$: the closures of $b_j'\cK_j'$ converge to that of $\cH_2$. Therefore
\[
F^4_{b_j\cB_{2,j}}\to F^4_{\cH_2},\qquad F^4_{b_j'\cK_j'}\to F^4_{\cH_2}
\]
on compact sets with all derivatives, and $b_j\partial\cB_j$ and $b_j'\partial\cB'_j$ converge smoothly on compact sets to the \emph{same} surface $\Sigma=\{F^4_{\cH_2}=0\}$, a horosphere.

\emph{The other parts of the boundaries.} By~\eqref{u:eq:near} $d(p_j,\partial P_j)\to\infty$. So $P_j$ contains balls around $p_j$ with radii tending to $\infty$, and $b_j\partial P_{R_j}=b_j\partial\cB_j$ on compact sets. If there were points $I_P(y_j)\in\partial P_j'$ at bounded distance from $W_{F_j}(p_j)$, then $W_{F_j}(y_j)$ and $W_{F_j}(p_j)$, and hence $y_j\in\partial P_j$ and $p_j$, would have bounded distance, a contradiction. As $W_{F_j}(p_j)$ has bounded distance from $P_j'$, also $b_j'\partial P'_{R_j}=b_j'\partial\cB_j'$ on compact sets. Both surfaces converge smoothly to $\Sigma$ on compact sets.

\emph{The maps.} Let $v_j\in b_j\partial P_{R_j}$, $v_j\to v\in\Sigma$. The end $\zeta_j$ of the normal at $v_j$ converges to $\zeta=\cG_\Sigma(v)$, and $b_j'F_jb_j^{-1}(\zeta_j)\to\zeta$. As $b_j'\partial P_{R_j}'\to\Sigma$ smoothly near $v$ and $\cG_\Sigma$ is a local homeomorphism, there are points $v_j'\in b_j'\partial P'_{R_j}$ with $v_j'\to v$ and the normal end $b'_jF_jb_j^{-1}(\zeta_j)$. The normal map of a convex set is injective, so $v_j'=b_j'\Phi^\flat_jb_j^{-1}(v_j)$. Thus $b_j'\Phi_j^\flat b_j^{-1}\to\id_\Sigma$ uniformly on compact sets, and by the continuity stated after Definition~\ref{u:def:Psi} $b_j'\Psi_{\sG}b_j^{-1}\to\id_\Sigma$ with all derivatives. The claims hold for large $j$, a contradiction.
\end{proof}

\subsection{The good region}\label{u:sec:regions}
We triangulate the $a_A$-neighbourhood of $\sE$ in $\partial P_R$ by cells of diameter at most $1$ with bounded geometry. For $\eps\in(0,\eps_0)$ let $\sG=\sG_\eps$ be the union of all closed cells that contain a point of $\sE$ with $\nd\le\eps$, with rounded corners, and $\sE''=\overline{\sE\setminus\sG}$. The corners are rounded such that $\partial\sG$ consists of smooth curves with bounded geometry and collars of width $\varsigma_1=\varsigma_1(\mathsf{geo}_1)\le1$ on both sides. By~\eqref{u:eq:move}
\begin{equation}\label{u:eq:regions}
\nd\le e^{4}\eps\ \text{ on }\sG,\qquad\nd\ge e^{-4}\eps\ \text{ on }\sE''.
\end{equation}
For small $\eps_0$ the distance of $\sG$ from $\partial P$ is at least $2a_A+10$. Let $\eta\in(0,\eta_0]$ with a small constant $\eta_0$. By Lemma~\ref{u:lem:good} there is $\eps=\eps(\eta)$ such that for $R\ge R_0(\eta)$
\begin{equation}\label{u:eq:Ggood}
d(\Psi_\sG,\Phi^\flat)\le\eta,\qquad|\Psi_\sG^*g-g|_{C^4}\le\eta\qquad\text{on the $3$-neighbourhood of }\sG .
\end{equation}
For small $\eta_0$ $\Psi_\sG$ is a diffeomorphism of this neighbourhood onto its image: it is an embedding on discs of a fixed radius, and if $\Psi_\sG(x)=\Psi_\sG(y)$, then $d(\Phi^\flat(x),\Phi^\flat(y))\le2\eta$, so $x$ and $y$ are in one such disc by the modulus of continuity of $(\Phi^\flat)^{-1}$, and $x=y$.

\begin{lemma}[relative form]\label{u:lem:relative}
There are positive numbers $a_A,\eta_0,q_J,C$ that depend on $\mathsf{geo}_1$ and $C_J$ only, with the following property. Let $a\ge a_A$ and let the conditions \textup{(R1)--(R3)} of~\cite[Lemma~25.12]{TomE} hold for $P,P',P_R,P_R',P_0,\sE,I_P$ in the place of $N,N',N_R,N_R',P_0,\mathsf E,I$, with the bounds $\mathsf{geo}_1$. By~\textup{(R1)} the points of $\sE$ at distance less than $a$ from $P_0$ lie on $\partial P$, so $\sG$ does not contain them. For $\eta\le\eta_0$, $\sG=\sG_\eps$ with $\eps=\eps(\eta)$ and $R\ge R_0(\eta)$ as in~\eqref{u:eq:Ggood} there is a homeomorphism $J\colon\partial P_R\to\partial P_R'$ with
\[
J=I_P\text{ on }P_0,\qquad J=\Psi_\sG\text{ on }\sG,
\]
that is $q_J$-qc on a neighbourhood of $\sE$ and satisfies $d(J,W_{F_P})\le C$ on $\sE$.
\end{lemma}
\begin{proof}
\emph{Several components.} The surfaces $\partial P_R,\partial P_R'$ are spheres. The proof of~\cite[Lemma~25.12]{TomE} uses of $P,P'$ only: $\cG^1_{P'}\Phi=F_P\cG^1_P$ on $S_1(P)$, so that $\Phi_R=\Phi$ where the sets coincide; Theorem~\ref{u:thm:map}(b) near points at path distance at most $\frac a2$ from $\partial\sE$, a statement on the component that contains the point; and~\cite[Lemma~25.8]{TomE}, see the proof of Theorem~\ref{u:thm:map}. A point of $\sE$ at distance less than $a$ from $\partial\sE$ is joined to $\partial\sE$ by a curve along which $P_R$ coincides with $P$; so it lies in a component of $\partial P$ that meets $P_0$. On parts of other components in $\sE$ the function $s$ of \cite{TomE} is $1$ and $k=\Phi_R$, and nothing about $I_P$ is used. The map $k$ is a homotopy equivalence and induces a bijection of the components, for which one argues separately. Every component of $\sE$ has boundary points, since $\partial P_R$ is connected and $P_0\neq\emptyset$. This proves the lemma for $\sG=\emptyset$, by the five steps in \cite{TomE}.

\emph{The good region.} We describe what is added at $\partial\sG$ in these steps. $\Phi_R$ is regarded as the map $\Phi^\flat$. Let $\Omega''=\Psi_\sG(\sG)$ and $\sE'''=\overline{\partial P_R'\setminus(I_P(P_0)\cup\Omega'')}$. $\Omega''$ is disjoint from $I_P(P_0)$ by the claim ``Boundary distances'' in Step~(1) of \cite{TomE}.

(1) \emph{Marks.} In $\{d(\cdot,\partial P_0)<\frac34a\}$ the marks are the set $Z_1$ of \cite{TomE}. We add a maximal set of points of $\sE''$ at distance at least $\frac34a$ from $\partial P_0$ and at least $\varsigma_1$ from $\partial\sG$, with distance at least $\varsigma_1$ from each other and from $Z_1$. Let $Z''$ be the resulting set and $Z'''=\Phi^\flat(Z'')$. Every point of $\sE''$ has bounded distance from $Z''\cup\partial\sE''$. For small $\eta_0$ $\Phi^\flat(x)\in\sE'''$ for $x\in\sE''$ with $d(x,\sG)\ge\varsigma_1/4$ and $d(x,\partial P_0)\ge\frac a2$: otherwise $\Phi^\flat(x)=\Psi_\sG(y)$ with $y\in\sG$, $d(\Phi^\flat(x),\Phi^\flat(y))\le\eta$, and $d(x,y)<\varsigma_1/4$ by the modulus of continuity.

(2) \emph{Interpolation.} Near $\partial P_0$ the map $k$ is that of \cite{TomE}; it is $\Phi^\flat$ at distance at least $\frac a2$ from $\partial P_0$. Let $s$ be a Lipschitz function that is $0$ for $d(\cdot,\partial\sG)\le\varsigma_1/4$ and $1$ for $d(\cdot,\partial\sG)\ge\varsigma_1/2$. In the collar of $\partial\sG$ in $\sE''$ let $k(x)$ be the point with the parameter $s(x)$ on the shortest geodesic from $\Psi_\sG(x)$ to $\Phi^\flat(x)$, whose length is at most $\eta$. Where $0<s<1$ this geodesic is contained in $\sE'''$ and has distance at least $c$ from $Z'''$ for small $\eta_0$. In fact $\Psi_\sG(x)$ has distance at least $c\varsigma_1$ from $\Omega''$, since $\Psi_\sG$ is injective and locally $2$-bi-Lipschitz near $\sG$; and the points of $Z''$ have distance at least $\varsigma_1/2$ from $x$, so the modulus of continuity bounds the distance of $\Phi^\flat(x)$ from $Z'''$. Thus $k\colon\sE''\setminus Z''\to\sE'''\setminus Z'''$ is continuous, and $k=\Psi_\sG$ near $\partial\sG$. With the inverse maps we define $k^-$ in the same way, and $kk^-$, $k^-k$ are homotopic to the identity by homotopies with tracks of bounded hyperbolic length that are constant near the boundary curves.

(3) \emph{Metrics.} The hyperbolic metric of the interior of $\sE''\setminus Z''$ is comparable with $g/\min(\delta,1)$, $\delta=d(\cdot,\partial\sE'')$, at a fixed distance from $Z''$, and everywhere at least $cg$. The argument in \cite{TomE} uses only the bounded geometry of the boundary curves and the density of the marks. The same holds for $\sE'''\setminus Z'''$.

(4) \emph{Quasi-isometry.} Near $\partial\sG$ $k=\Psi_\sG$ is $2$-bi-Lipschitz for $g$ and changes the distance from the boundary curves at most by the factor $2$, so it is bi-Lipschitz for the hyperbolic metrics. At the other points the argument is that of \cite{TomE}.

(5) \emph{Conclusion.} As in \cite{TomE} the extension~\cite[(Q5)]{TomE} of the boundary values of the lift of $k$ gives a $q_J$-qc homeomorphism of the interiors of $\sE''$ and $\sE'''$ at bounded hyperbolic distance from $k$. Near $\partial\sG$ this distance is at most $C\delta$ for $g$. So the map extends by $\Psi_\sG$ to $\partial\sG$ and by $I_P$ to $\partial P_0$. With $J=\Psi_\sG$ on $\sG$ and $J=I_P$ on $P_0$ we get a homeomorphism that is qc near the smooth curves $\partial\sG,\partial P_0$ by~\cite[(Q6)]{TomE}. The last claim follows from $d(\Phi_R,W_{F_P})\le C_J$.
\end{proof}

\section{Smoothing, the path of metrics, the energy}\label{u:sec:path}
\begin{lemma}\label{u:lem:smooth}
There is a homeomorphism $\Psi\colon\partial P_R\to\partial P'_R$ that is a diffeomorphism near $\{d(\cdot,\sE)\le3\}$, with bounds for all derivatives of $\Psi$ and $\Psi^{-1}$ there that do not depend on $\eta,\eps,R,L_1$, such that $\Psi=J$ at distance at least $1$ from $\sE''$. In particular $\Psi=I_P$ on $P_0\setminus\{d(\cdot,\sE'')<1\}$, and
\begin{equation}\label{u:eq:h3good}
|\Psi^*g_{\partial P_R'}-g_{\partial P_R}|_{C^4}\le\eta\qquad\text{on }\sG\setminus\{d(\cdot,\sE'')<1\}.
\end{equation}
\end{lemma}
\begin{proof}
$J$ and $J^{-1}$ have uniform moduli of continuity near $\sE$ and its image by the argument in~\cite[Thm.~27.2]{TomE}, Step~5. We apply~\cite[Lemma~5.2]{TomB} to $J$ with $Y_0=\sE''$ and a small constant $\theta$, in the local form explained there. In~\cite[Lemma~5.2]{TomB} $J$ is supposed to be a smooth isometry off $Y_0$. This is used only in Step~1 of its proof, for $k=0$, to see that $J$ is smooth on a set contained in $\{d(\cdot,Y_0)>\frac14\}$ with bounds for the derivatives of $J$ and $J^{-1}$. Here $J$ is near $\sE$ and off $\sE''$ equal to $I_P$, an isometry of smooth surfaces with bounded geometry, or to $\Psi_\sG$, whose derivatives are bounded by the remark after Definition~\ref{u:def:Psi} and whose inverse has bounded derivatives by~\eqref{u:eq:Ggood}. The rest of the proof is unchanged, and~\eqref{u:eq:h3good} is~\eqref{u:eq:Ggood}.
\end{proof}
Let $S=\partial P_R$, $h_0=g_{\partial P_R}$, $h_3=\Psi^*g_{\partial P_R'}$ and $\mathsf Z^b=\{d(\cdot,\sE'')\le1\}$. Then $h_3=h_0$ outside $\mathsf Z^b\cup\sG$.
\begin{lemma}\label{u:lem:path}
There are constants $c,C,c_Y,\eta_0>0$ that do not depend on $\eta,\eps,R,L_1$ such that for $\eta\le\eta_0$ there is a path $h_t$, $t\in[0,3]$, from $h_0$ to $h_3$ that is constant off $Y=\{d(\cdot,\sE)\le c_Y\}$ and smooth in $(t,x)$ near $Y$, with bounds for all derivatives, $K_e(h_t)\ge c$ near $Y$, $c\,h_0\le h_t\le C\,h_0$, and whose strain $\sigma_t$ satisfies
\[
|\sigma_t|+|\nabla\sigma_t|\le C\ \text{ on }Y,\qquad|\sigma_t|+|\nabla\sigma_t|\le C\eta\ \text{ off }Y^b=\{d(\cdot,\sE'')\le c_Y\}.
\]
\end{lemma}
\begin{proof}
This is the path of~\cite[Prop.~13.9]{TomB}. Let $K_e\ge\varkappa_1$ for $h_0,h_3$ near $Y$, $\varkappa_1\in(0,1)$, $g^\lambda=(1-\lambda)h_0+\lambda h_3$, $|K_{g^\lambda}|\le C_4$, $C_4\ge1$, $S_0=\frac12\log(2C_4)$, let $\vartheta$ be the function in the proof of~\cite[Prop.~5.3]{TomB}, and let $\chi\in[0,1]$ be smooth, $1$ on $\mathsf Z^b$ and $0$ at distance at least $\rho_*+1$ from $\mathsf Z^b$, with derivatives at most $C/\rho_*$. Let
\[
h_t=e^{2\tau\chi}g^\lambda,\quad\tau=S_0(\vartheta(t)-\vartheta(t-2)),\ \lambda=\vartheta(t-1),\qquad K_{h_t}=e^{-2\tau\chi}(K_{g^\lambda}-\tau\Delta_{g^\lambda}\chi).
\]
We choose $\rho_*$ with $|\tau\Delta_{g^\lambda}\chi|\le\varkappa_1/2$. If $\lambda\in\{0,1\}$ or $g^\lambda=h_0$ near the point, the bracket is at least $-1+\varkappa_1/2$, and so is $K_{h_t}$. Otherwise $\tau=S_0$. On $\mathsf Z^b$ $\chi$ has its maximum, so $\Delta\chi\le0$ and $K_{h_t}\ge-e^{-2S_0}C_4=-\frac12$. The remaining points are in $\sG\setminus\mathsf Z^b$, where $K_{g^\lambda}\ge-1+\varkappa_1-C\eta$ by~\eqref{u:eq:h3good}, and $K_{h_t}\ge-1+\varkappa_1/4$ for $\eta\le\eta_0$. The strain is $\sigma_t=2\partial_t\tau\,\chi\id+\vartheta'(t-1)e^{2\tau\chi}h_t^{-1}(h_3-h_0)$. With $c_Y=\rho_*+3$ the first term vanishes off $Y^b$, and there the second one is $O(\eta)$ in $C^1$ on $\sG$ by~\eqref{u:eq:h3good}, and $0$ elsewhere.
\end{proof}

\begin{lemma}\label{u:lem:energy}
In~\cite[Prop.~7.3]{TomE}\textup{(b)} let there be one set $Y$ and $\varrho=1$. Then the left side there is at most $C(C_0)\int_Y\varphi^2(|\sigma|^2+|\nabla\sigma|^2)\,da$.
\end{lemma}
\begin{proof}
In the proof of~\cite[Prop.~7.3]{TomE} the sources are $4|\beta|^2/k_1$, $|\tr\sigma|^2/k_1$ and $|\beta|^2/(4(1-\alpha)k_1)$, times $\varphi^2$, with $|\beta|\le C|\nabla\sigma|$, $k_1\ge1/C_0$, $\alpha\le\frac12$, and the term $\int\varphi^2\tr(\sigma\Xi_\nn)=\int_N(\langle d^D(\varphi^2\widehat\sigma),\Xi\rangle+\varphi^2\langle\widehat\sigma,g'\rangle)dv$. Here $\widehat\sigma$ is the parallel extension of $\sigma$ to a collar of constant width times a cut-off function, so $|\widehat\sigma|+|D\widehat\sigma|\le C(|\sigma|+|\nabla\sigma|)$ at corresponding points. After the absorption in \cite{TomE} there remains $C\int\varphi^2(|\widehat\sigma|^2+|D\widehat\sigma|^2)dv$, and $\varphi$ changes on the collar at most by a constant factor.
\end{proof}

\section{Uniqueness if one layer is smooth}\label{u:sec:layer}
\begin{theorem}\label{u:thm:layer}
Let $P,P',I_P$ be the sets~\eqref{u:eq:sharp}, with the constants $(q,c_0)$ of $(P,\xi,w)$, and let $G^0_r,G_r$ be formed with the points $\xi(x)$, $x\in\mathcal E_0$ resp.\ $x\in\mathcal E$. Suppose the following for large $R$: $K_e\ge\varkappa>0$ on $\partial P$; every path disc of radius $i_0$ around a point of $\xi(\mathcal S(L_0))$ is a smooth surface in $\HH^3$, an embedded exponential disc with $|\nabla^kK|\le\kappa_k$, and its image under $I_P$ is a smooth surface in $\HH^3$; $x_k\in B(o,\rho_1)$ for the $m+1$ points of $\mathcal E_0$; $B(o_P,2r_1)$ is contained in the convex hull of $G^0_{\rho_1}$; $P'$ contains a ball of radius $r_1$ at distance at most $\rho_1$ from $I_P(\xi(x_0))$; discs of radius $b\le1$ around points of $G_r$ have area at least $c(r,\mathcal E)b^2$. If $L_0$ is larger than a constant that depends on $(q,c_0,\varkappa,i_0,(\kappa_k),r_1,\rho_1,m)$ only, there is $\eta_1>0$ such that for $\eta\in(0,\eta_1]$ and $R\ge R_0(\eta)$ there are isometries $A_{R,\eta}$ of\/ $\HH^3$ with the following property. For every finite $\mathcal E\supset\mathcal E_0$ and $r\ge1$ there are $\eta(r,\mathcal E)\in(0,\eta_1]$ and $C(r,\mathcal E)$, independent of $R$, with
\[
\sup\{d(A_{R,\eta}I_P(y),y):y\in G_r\}\le C(r,\mathcal E)\,\eta^{1/2}\qquad\text{for }0<\eta\le\eta(r,\mathcal E),\ R\ge R_0(r,\mathcal E,\eta).
\]
$A_{R,\eta}$ does not depend on $\mathcal E$ and $r$.
\end{theorem}
\begin{proof}
Steps~1 to~5 of~\cite[Thm.~27.2]{TomE} are replaced by Section~\ref{u:sec:cut} and Lemmas~\ref{u:lem:smooth}, \ref{u:lem:path}.

\emph{Order of the constants.} $\mathsf{geo}_0$, $e_0$, $\mathsf{geo}_1$, $C_J$, $a_A$, $D_1$, the moduli of $\Phi^\flat$, $\varsigma,\varsigma_1$, $\eta_0$, $q_J$, the moduli of $J$, $\theta$, the bounds of $\Psi$, $\varkappa_1,S_0,\rho_*,c_Y$; then $L_0$, by the inequality at the end of Step~5 in \cite{TomE}; then $\eta$, then $\eps=\eps(\eta)$, then $R$. No constant depends on a later one.

\emph{Step 6} of \cite{TomE}, the approximation of $h_t$ by smooth metrics $h_t^j$ with $h_t^j=h_t$ near $Y$ and their realization $X_t^j\colon S\to\partial N_t^j$, is unchanged.

\emph{Step 7.} As in \cite{TomE} there are $q_*$-qc maps $w_t$ with $d(W_tX_0^j,X_t^j)\le C$, and points $z_i\in Y$, $y_i=X_t^j(z_i)$, with feet $p_i\in N_c$, $|d(o,p_i)-R|\le L_0$, such that every point of $Y$ has distance less than $1$ from some $z_i$ with $X_t^j$-image in $B(y_i,1)$, and a unit ball contains at most $C$ of the $y_i$. Here $q_*$ does not depend on $L_0,\eta$. Suppose that $X_t^j$ is centred. Lemma~\ref{u:lem:weight} for $w_tw$, with $q_1=q_*q$, gives a weight $\varphi$, and Lemma~\ref{u:lem:energy} applies as~\cite[Prop.~7.3]{TomE} does in \cite{TomE}.

Let $\mathsf J$ be the set of all $i$ with $d(z_i,Y^b)\le1$. For $i\in\mathsf J$ $z_i$ has distance at most $c_Y+1$ from a point of $\sE''$, and by~\eqref{u:eq:regions} and~\eqref{u:eq:move} $\nd(z_i)\ge\eps':=e^{-2c_Y-6}\eps$. By~\eqref{u:eq:trans} for $w$ and $d(W(p_i),z_i)\le C$, $\nd_{L_c}(p_i)\ge\eps_2:=(\eps'/C)^q$. So
\[
\bigcup_{i\in\mathsf J}D_{p_i}\subset\mathsf B_R^c(\eps_2,L_0),\qquad b_R:=\area\mathsf B^c_R(\eps_2,L_0)\to0\quad(R\to\infty,\ \eta\text{ fixed})
\]
by Lemma~\ref{u:lem:bad}(c) and~\eqref{u:eq:cutideal}. The set $X_t^j(Y^b)$ is covered by the balls $B(y_i,1)$, $i\in\mathsf J$. By Lemmas~\ref{u:lem:energy}, \ref{u:lem:path}, \ref{u:lem:weight}, and since $\partial N_t^j$ has bounded area in unit balls,
\begin{align*}
\int_{N_t^j}(1-\alpha)\varphi^2(|\Xi|^2+|g'|^2)dv&+\int_{\partial N_t^j}(1-\alpha)\varphi^2Hf^2da\\
&\le C\sum_{i\in\mathsf J}\sup_{B(y_i,1)}\varphi^2+C\eta^2\sum_i\sup_{B(y_i,1)}\varphi^2\le C\bigl(b_R^{1/q_1}+\eta^2\bigr),
\end{align*}
because the area of a union of discs is at most $4\pi$. For $R\ge R_0(\eta)$ the right side is at most $C\eta^2$, where $C$ depends on $L_0$. We apply Lemma~\ref{u:lem:disp} with $o_P$, $t'=0$ and $E(t)=C\eta^2$. For large $R$ the set $Y$ does not meet $G_{r+2}$. (D4) holds: if $X_t^j$ is centred, $d(W_t(o_P),o_P)\le C$, and $d(X_t^j(\xi(x)),o_P)\le C\,d(X_0^j(\xi(x)),o_P)+C\le C\,d(x,o)+C$ for $x\in\mathcal E$, independently of $R$. The condition $\eps\le\eps_1$ of the lemma is satisfied for $\eta\le\eta(r,\mathcal E)$. For $r=\rho_1$ and $\mathcal E=\mathcal E_0$ it defines $\eta_1$. For $\eta\le\eta_1$ all normalized $X_t^j$ are centred, the normalization depends on $\mathcal E_0$ only, and $\sup_{G_r}d(X_t^j,X_0^j)\le C(r,\mathcal E)\eta^{1/2}$.

\emph{Step 8} is that of \cite{TomE}: $X_3^j\to X_3=A\Psi$ with an isometry $A=A_{R,\eta}$ by~\cite[(K2)]{TomE}, and $\Psi=I_P$ on $G_r$ for large $R$. The subsequence of $j$ is chosen independently of $\mathcal E$ and $r$.
\end{proof}

\section{Uniqueness for \texorpdfstring{$K_e\ge T$}{Ke >= T}}\label{u:sec:UT}
\begin{theorem}\label{u:thm:UT}
Let $N,N',L,F,I$ be as in Theorem~\textup{\ref{u:thm:main}} and $K_e\ge T>0$ on $\partial N$. Then there is an isometry $A$ of\/ $\HH^3$ with $A=I$ on $\partial N$.
\end{theorem}
\begin{proof}
If $L=\emptyset$, both sets are compact and~\cite[(K2)]{TomE} applies. Let $L\neq\emptyset$ and $T\le\frac12$. We use the sets of Sections~\ref{u:sec:tubes} and~\ref{u:sec:cut}.

\emph{Constants.} As in~\cite[Sec.~31.2]{TomE}, Steps~2 and~3, there are $i_0,\kappa_k$, depending on $T$ only, for which the hypotheses on the discs in Theorem~\ref{u:thm:layer} hold with $\varkappa=T/16$ if $L_1\ge L_0+C(T)$. The number $L_0$ depends on $T,r_1,\rho_1,m$. We take $L_1=L_0+C(T)$ and $\mathsf m_c=L_1+C(T)$ as there. Then $R\to\infty$, and the numbers $\eps_R^*$ of Proposition~\ref{u:prop:rough} tend to $0$.

\emph{Convergence.} We write $\xi_R,\xi_R'$ for $\xi,\xi'$. By~\cite[Lemma~29.1]{TomE}(a) $N_c\to N$, and $N'_c\to N'$. By Proposition~\ref{u:prop:rough} for $N_c$ and $N'_c$ the maps $\partial N_c\to\partial N^1$ and $\partial N_c\to\partial N'^1$ of the marked sets converge to $\id$ and $I$ on $\partial N$, uniformly on compact sets, since $\mathcal E$ is arbitrary. We show $N^1\to N$. Let $\overline{N^1(R_j)}\to\overline{N_\infty}$ for a sequence $R_j\to\infty$. $N_\infty$ contains $\partial N$, hence $N$ by Lemma~\ref{u:lem:hullbd}(b). If there were $u\in N_\infty\setminus N$, a segment from an interior point of $N$ to $u$ would contain a point $b\in\partial N$ different from $u$, an interior point of $N_\infty$. But $b$ is a limit of boundary points of $N^1(R_j)$ and hence not an interior point, a contradiction. In the same way $N'^1\to N'$. So the hypotheses of Proposition~\ref{u:prop:rough} hold for $N^1,N'^1$, with $3r_1$, $2\rho_1$ in the place of $4r_1$, $\rho_1$ in~\eqref{u:eq:base}. We obtain $\xi_R(x)\to x$ and $\xi_R'(x)\to I(x)$ for $x\in\partial N$, uniformly on compact sets, $N^\sharp\to N$, $N'^\sharp\to N'$, and the hypotheses of Theorem~\ref{u:thm:layer} for large $R$, where $r_1,\rho_1$ are changed by constant factors before $L_0$ is chosen.

\emph{The limit.} Let $\mathcal E_0\subset\mathcal E_1\subset\mathcal E_2\subset\dots$ be finite subsets of $\partial N$ whose union is dense in $\partial N$, and $\eta_k=\eta_1/k$. Let $R_k$ be increasing with $R_k\to\infty$ and $R_k\ge R_0(1,\mathcal E_i,\eta_k)$ for all $i\le k$ with $\eta_k\le\eta(1,\mathcal E_i)$; for given $i$ this condition on $k$ holds for all large $k$. For $R\in[R_k,R_{k+1})$ let $A_R=A_{R,\eta_k}$. By Theorem~\ref{u:thm:layer} for each $x\in\bigcup\mathcal E_i$
\[
d(A_RI^\sharp\xi_R(x),\xi_R(x))\le C(x)\eta_k^{1/2}\to0,
\]
and $I^\sharp\xi_R(x)=\xi_R'(x)$ for large $R$. So $d(A_RI(x),x)\to0$. A subsequence of $A_R$ converges to an isometry $A_\infty$, and $A_\infty I=\id$ on a dense set, hence on $\partial N$. Let $A=A_\infty^{-1}$.
\end{proof}

\section{End of the proof, and flat sets}\label{u:sec:end}
\begin{proof}[Proof of Theorem~\textup{\ref{u:thm:main}}]
If $L=\emptyset$, both sets are compact, \cite[(K2)]{TomE} gives $A=I$ on $\partial N$, and $A(N)=N'$. Let $L\ne\emptyset$. $L'=\bi N'=F(L)$ has no interior points. Let $(N_T,X_T,w_T)$ and $(N_T',X_T',w_T')$ be as in Proposition~\ref{u:prop:first} for $N$ and $N'$. Then
\[
F_T=w_T'Fw_T^{-1}\quad\text{is conformal on }\bi N_T=w_T(L),\qquad F_T(\bi N_T)=\bi N_T' ,
\]
$\bi N_T$ has no interior points, and $I_T=X_T'IX_T^{-1}\colon\partial N_T\to\partial N_T'$ is an orientation-preserving isometry. For $y=X_T(x)$ the points $W_{F_T}(y)$, $W_{w'_T}W_F(x)$, $W_{w_T'}(I(x))$, $X'_T(I(x))=I_T(y)$ have bounded mutual distances by~\cite[Lemma~25.3]{TomE}(c), so~\eqref{u:eq:H} holds for $I_T,F_T$. By Theorem~\ref{u:thm:UT} there is an isometry $E_T$ of $\HH^3$ with $X_T'I=E_TX_T$ on $\partial N$. For $x\in\partial N$
\[
d(E_T(x),I(x))\le d(x,X_T(x))+d(X'_T(I(x)),I(x)).
\]
As $I$ preserves the area, each $p\in\partial N$ has by Proposition~\ref{u:prop:first} a neighbourhood $\mathcal U$ with $\int_{\mathcal U}d(E_T,I)\,da\le CT^{1/4}$, where $C$ does not depend on $T$. For one $p$ this shows that $E_T$ stays in a compact set for $T\to0$. For a sequence $T\to0$ $E_T\to A$, and $A=I$ almost everywhere on $\partial N$, hence on $\partial N$. By Lemma~\ref{u:lem:hullbd}(b) $N$ and $N'$ are the closed convex hulls of $\partial N$ and $\partial N'=A(\partial N)$. So $A(N)=N'$.
\end{proof}
The bound in~\eqref{u:eq:H} for $F_T$ is not uniform in $T$. This is not needed, since $T$ is fixed in Theorem~\ref{u:thm:UT}.

\begin{theorem}\label{u:thm:null}
Let $K,K'\in\cC$, where $K$ or $K'$ is flat, and let $I\colon\partial K\to\partial K'$ be an orientation-preserving isometry. Suppose that $\bi K$ and $\bi K'$ contain no disc, and that there is a qc homeomorphism $F$ of\/ $\Sph$ with $F(\bi K)=\bi K'$ and $\sup_{\partial K}d(W_F,I)<\infty$. Then $I$ is induced by an isometry $A$ of\/ $\HH^3$ with $A(K)=K'$.
\end{theorem}
\begin{proof}
If $\bi K=\emptyset$, \cite[Thm.~1.2]{TomE} applies. Otherwise one of the sets $\bi K$, $\bi K'$ is contained in a circle; by~\cite[(Q8)]{TomE} both have zero area, so $F$ is conformal on $\bi K$. Proposition~\ref{u:prop:first} holds for $K$ and $K'$, and the sets $K_T,K_T'$ given by it have interior points. As in the proof of Theorem~\ref{u:thm:main} we get isometries $E_T$ with $X_T'I=E_TX_T$ from Theorem~\ref{u:thm:UT}. The rest is the proof of~\cite[Thm.~1.2]{TomE}, from the display for $d(E_T(q),I(q))$ on. It uses the estimate at regular points, that $\bi K$ and $\bi K'$ contain no disc, and that $\partial K'$ is connected if $K$ and $K'$ have interior points, a case that does not occur here: by the last part of that proof both sets are flat.
\end{proof}

\section{Parts of Paper~E that are used without change}\label{u:sec:unchanged}
In addition to the steps named in the proofs the following parts are used as they stand.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \cite[Lemma~23.1]{TomE}, \cite[Lemma~23.2]{TomE}, \cite[Lemma~23.3]{TomE}: they hold for closed convex sets with interior points, without a condition on the ideal boundary or on connectedness. \cite[Lemma~26.3]{TomE}: the hypotheses concern one path disc.
\item \cite[Lemma~27.3]{TomE}, \cite[Lemma~27.4]{TomE}, \cite[Prop.~28.1]{TomE}, \cite[Lemma~28.2]{TomE}, \cite[Lemma~28.3]{TomE}: compact sets, or statements on one disc or ball of a surface.
\item \cite[Lemma~29.2]{TomE}, \cite[Lemma~29.3]{TomE}, \cite[Lemma~29.4]{TomE}, \cite[Lemma~29.5]{TomE}: they concern a compact convex set $M$ close to $N_c\cap\overline{B(o,r)}$ and its ends; $\partial M$ is a sphere. The hypothesis on the ends is~\cite[Lemma~29.1]{TomE}(c).
\item \cite[Prop.~30.1]{TomE}: the set $\mathcal S_0$ is compact and meets finitely many components of $\partial P$. Each disc $D_i$ of the proof lies in one component. The complement of its image in $\Sph$ contains a round disc by Step~3 there, which uses only the convexity of $P$. At most $C$ of the discs contain a given point by~\cite[Lemma~3.5]{TomE}(b), which bounds the area of all of $\partial P$ in a ball.
\item \cite[(K1)]{TomE}, \cite[(K2)]{TomE}, \cite[Prop.~7.3]{TomE}, \cite[Lemma~8.1]{TomE} and~\cite[Sec.~3.3]{TomE}. Theorem~\cite[(K2)]{TomE} contains no marking, so homeomorphisms between cut spheres need not be compared up to isotopy.
\end{enumerate}

\part{Sets of circle type}\label{part:circle}
\section{Circle type sets: topology and reflections}\label{r:sec:top}

\subsection{Complements and ends}
\begin{lemma}\label{r:lem:conn}
Let $\Sigma$ be a topological sphere and $Y\subsetneq\Sigma$ a closed set such that every component of $Y$ is a point or a closed topological disc. Then $\Sigma\setminus Y$ is connected. If $\Sigma=\Sph$ and $X\subset\Sph$ is of circle type, then $\inte X=\bigcup_{D\in\cD(X)}\inte D$, and $\partial U_X=\fr X=X\setminus\inte X$ has as components the circles $\partial D$, $D\in\cD(X)$, and the point components of $X$. In particular $U_X$ is a circle domain. Conversely, the complement of a circle domain is of circle type.
\end{lemma}
\begin{proof}
Let $Y\ne\emptyset$. By Alexander duality the reduced group $\widetilde H_0(\Sigma\setminus Y;\Z)$ is isomorphic to the \v Cech group $\check H^1(Y;\Z)$, the group of homotopy classes of continuous maps $f\colon Y\to\mathbb S^1$. Let $C$ be a component of $Y$. Since $C$ is contractible, $f|_C=e^{ia}$ with a continuous function $a$, which we extend to a continuous function $\hat a$ on $Y$. On a neighbourhood of $C$ the function $fe^{-i\hat a}$ is close to $1$. In a compact space $C$ is the intersection of the open and closed sets that contain it. So $f$ has a continuous logarithm on an open and closed neighbourhood of $C$. By compactness $Y$ is a finite disjoint union of open and closed sets with this property, and $f$ is homotopic to a constant. This proves the first claim.

If $x$ is an interior point of $X$, a connected neighbourhood of $x$ lies in the component of $x$. This component is a disc $D$, and $x\in\inte D$. Hence $\inte X=\bigcup\inte D$. The boundary of the open set $U_X$ is $\overline{U_X}\cap X=X\setminus\inte X$. A component of this set lies in a component of $X$, so it is a point component of $X$ or a subset of a circle $\partial D$, and $\partial D$ is connected.

Now let $V\ne\Sph$ be a circle domain and $Q$ a component of $\Sph\setminus V$. Every component of $\Sph\setminus Q$ has limit points in $Q$. If one of them did not meet $V$, its union with $Q$ would be a connected subset of $\Sph\setminus V$ larger than $Q$. So $\Sph\setminus Q$ is connected, and the frontier of $Q$ is connected, since $Q$ and the closure of $\Sph\setminus Q$ are connected closed sets with the union $\Sph$. The frontier of $Q$ is contained in $\partial V$, hence in one component $c$ of $\partial V$. If $c$ is a point, $\Sph\setminus c$ is connected and contains $V$, so $Q=c$. If $c$ is a circle, $c\subset Q$, because $c$ is a connected subset of $\Sph\setminus V$ that meets $Q$. The connected set $V$ lies on one side of $c$. The other side belongs to $Q$, and the side of $V$ does not meet $Q$, since it is connected, is not contained in $Q$ and contains no frontier point of $Q$. Hence $Q$ is a closed round disc.
\end{proof}

\begin{lemma}\label{r:lem:ends}
Let $\Sigma$ be a topological sphere, $Y\subsetneq\Sigma$ closed, and let $V=\Sigma\setminus Y$ be connected. The components of $Y$ correspond bijectively to the ends of $V$.
\end{lemma}
\begin{proof}
\emph{Jordan domains around a component.} Let $C$ be a component of $Y$ and $O'$ an open neighbourhood of $C$. We claim that there is a Jordan domain $B$ with $C\subset B\subset O'$ and $\partial B\subset V$. A component of $\Sigma\setminus C$ that does not meet $V$ would be contained in $Y$, and its union with $C$ would be connected, which is impossible. As $V$ is connected, $\Sigma\setminus C$ is connected. Its complement $C$ is connected, so $\Sigma\setminus C$ is homeomorphic to an open disc. The complements of large concentric closed discs in it give an open set $O$ with $C\subset O\subset O'$ for which $\Sigma\setminus O$ is connected and not empty. There is an open and closed subset $Y_1$ of $Y$ with $C\subset Y_1\subset O$, and a compact surface $P\subset O\setminus(Y\setminus Y_1)$ with smooth boundary, for a smooth structure of $\Sigma$, whose interior contains $Y_1$. Let $P_1$ be the component of $P$ that contains $C$, let $k$ be the component of $\partial P_1$ that separates $P_1$ from the connected set $\Sigma\setminus O$, and let $B$ be the component of $\Sigma\setminus k$ that contains $C$. Then $\Sigma\setminus O\subset\Sigma\setminus B$ and $k\subset V$.

For such $B$ the set $B\cap V$ is connected. Otherwise $B\cap V=\mathsf A\sqcup\mathsf B$ with open non-empty sets, where $\mathsf A$ contains a one-sided connected collar of $\partial B$. Then $V=(\mathsf A\cup(V\setminus B))\sqcup\mathsf B$ would be a decomposition of $V$ into two non-empty open sets.

\emph{The bijection.} Choose such domains $B_n\supset\overline{B_{n+1}}$ with $\bigcap\overline{B_n}=C$. For a compact set $Q\subset V$ let $e_C(Q)$ be the component of $V\setminus Q$ that contains $B_n\cap V$ for all large $n$. This is an end $e_C$. If $C\ne C_1$, we take disjoint domains $B_n\supset C$ and $B_n^1\supset C_1$ and $Q=\partial B_n\cup\partial B_n^1$; this shows $e_C\ne e_{C_1}$. Let $e$ be an end. Then $\bigcap_Q\overline{e(Q)}$ is a decreasing intersection of continua, so it is a non-empty connected subset of $Y$, contained in a component $C$. If $e\ne e_C$, there is $Q$ with $e(Q)\cap e_C(Q)=\emptyset$. Then $e(Q)\cap B_n=\emptyset$ for large $n$, and the intersection does not meet $C$, a contradiction.
\end{proof}

\begin{corollary}\label{r:cor:ends}
Let $K\in\cC$. If $\bi K$ is of circle type, $\partial K$ and $U_K$ are connected. If $\partial K$ is connected, the ends of $\partial K$ correspond bijectively to the components of $\bi K$. In particular $\partial K$ is compact if and only if $\bi K=\emptyset$.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{r:lem:conn} to $\bi K$ in the sphere $\bd K$ and in $\Sph$, and Lemma~\ref{r:lem:ends} to $\Sigma=\bd K$, $Y=\bi K$.
\end{proof}
If $K$ is flat and $X=\bi K$ is of circle type, then $X$ is contained in a circle. It contains no disc and is not the circle, so
\begin{equation}\label{r:eq:flat}
X\text{ is totally disconnected, }\area(X)=0,\text{ and $U_X$ is rigid,}
\end{equation}
the latter by the theorem of He and Schramm~\cite{HS94}, since $\fr X=X$ has finite length.

\subsection{The reflected set}
\begin{lemma}\label{r:lem:pingpong}
Let $X$ be of circle type. If $g=r_{D_1}\cdots r_{D_k}$ with $k\ge1$ and $D_i\ne D_{i+1}$, then $gU_X\subset\inte D_1$. The sets $gU_X$, $g\in G_X$, are pairwise disjoint, and $L_X$ is closed and invariant under $G_X$. Moreover $\fr X\subset L_X$.
\end{lemma}
\begin{proof}
As $U_X\cap D_k=\emptyset$, $r_{D_k}U_X\subset\inte D_k$. As $D_k\cap D_{k-1}=\emptyset$, $r_{D_{k-1}}(\inte D_k)\subset\inte D_{k-1}$, and so on. So $gU_X\subset\inte D_1$, which is disjoint from $U_X$. The set $\fr X$ does not meet $U_X$ or $\inte D_1$ for any $D_1\in\cD(X)$. The other claims are clear.
\end{proof}

Let $K\in\cC$ be of circle type with interior points, not a closed half-space, $X=\bi K$, $G=G_X$. For $D\in\cD(X)$ let $H_D$ be the open half-space over $\inte D$ and $\mathsf P_D=\partial H_D$. Then $\overline{H_D}\subset K$, where the closure is taken in $\HH^3$. We put
\begin{equation}\label{r:eq:tilde}
N_0=K\setminus\bigcup_{D\in\cD(X)}H_D,\qquad\widetilde N=\widetilde N(K)=\bigcup_{g\in G}gN_0 .
\end{equation}
\begin{proposition}\label{r:prop:tilde}
$\widetilde N$ is closed and convex and has interior points, and $\widetilde N\subset K$. Its boundary is the disjoint union of the sets $g\,\partial K$, $g\in G$, which are open and closed in it. Further $\bi\widetilde N=L_X$, and $r_{\widetilde N}=r_K$ on $U_X$.
\end{proposition}
\begin{proof}
\emph{Position of the planes.} If $x\in\mathsf P_D\cap\partial K$, a supporting plane of $K$ at $x$ has $H_D$ on one side, so it is $\mathsf P_D$ and $K=\overline{H_D}$, which is excluded. Hence $\overline{H_D}$ is contained in the interior of $K$ for all $D$. The planes $\mathsf P_D$ are disjoint. They are locally finite, since only finitely many $D$ have a diameter larger than a given number.

\emph{The tiling.} Let $E=\HH^3\setminus\bigcup H_D$ and $o\in E$. A segment of length $R$ that begins at $o$ is folded into $E$ by successive reflections. The folded path stays in $B(o,R)$, which meets only finitely many planes $\mathsf P_D$, and these have positive mutual distances in this ball. Two successive reflections belong to different planes. So the number of reflections is at most a constant $n(R)$, and $B(o,R)$ is covered by finitely many sets $gE$. Let $g=r_{D_1}\cdots r_{D_k}$ be a reduced word, $k\ge1$. As in Lemma~\ref{r:lem:pingpong} $gE\subset\overline{H_{D_1}}$ and $g\,\inte E\subset H_{D_1}$. Hence the sets $gE$ form a locally finite covering, and $g\,\inte E\cap E=\emptyset$ for $g\ne1$. If a point $x\in E$ belongs to $gE$ for the reduced word $g$, then $x\in E\cap\overline{H_{D_1}}=\mathsf P_{D_1}$ and $x=r_{D_1}x\in r_{D_1}gE$. If $k\ge2$, it follows that $x\in\overline{H_{D_2}}\cap\mathsf P_{D_1}=\emptyset$. Therefore $g=r_{D_1}$.

\emph{Convexity.} $N_0=K\cap E$ is closed. It is connected and has interior points, because it is the intersection of $K$ with closed half-spaces whose boundary planes are disjoint and lie in the interior of $K$. By local finiteness $\widetilde N$ is closed. It is connected, since $N_0\cap r_DN_0\supset\mathsf P_D$. Near a point of $N_0$ on $\mathsf P_D$ the set $N_0$ is equal to $E$, and $\widetilde N\supset N_0\cup r_DN_0$ contains a full neighbourhood. Near the other points of $N_0$ the set $\widetilde N$ is equal to $K$. So $\widetilde N$ is a closed connected locally convex set, and it is convex by the theorem of Tietze and Nakajima~\cite{BK10}. For $g\ne1$ as above $gN_0\subset\overline{H_{D_1}}\subset K$, so $\widetilde N\subset K$.

\emph{Boundary.} By the local description the points of $\partial\widetilde N$ in $N_0$ are the points of $\partial K$, and $\widetilde N=K$ near $\partial K$. So $\partial\widetilde N=\bigcup g\,\partial K$. The union is disjoint, since $\partial K\subset\inte E$, and each set is open in it.

\emph{Ideal boundary.} For $\zeta\in U_X$ the point $r_K(\zeta)$ is the point of $K$ in which the smallest closed horoball with centre $\zeta$ that meets $K$ touches $K$. It belongs to $\partial K\subset\widetilde N\subset K$, so it is also $r_{\widetilde N}(\zeta)$. From $\widetilde N\subset K$ we get $\bi\widetilde N\cap U_X=\emptyset$, and by invariance $\bi\widetilde N\subset L_X$. Conversely let $\zeta\in\Sph\setminus\bi\widetilde N$. After an application of an element of $G$ we have $x=r_{\widetilde N}(\zeta)\in\partial K$. The open half-space beyond the plane through $x$ orthogonal to the ray $[x,\zeta)$ does not meet $\widetilde N$. Since $K=\widetilde N$ near $x$ and $K$ is convex, it does not meet $K$. It is a neighbourhood of $\zeta$, so $\zeta\in U_X$. Hence $\Sph\setminus\bi\widetilde N\subset\bigcup gU_X$.
\end{proof}
The proposition applies also if $X$ has isolated points or infinitely many discs, whose mutual distances may tend to zero.

\begin{lemma}\label{r:lem:noint}
Let $X$ be of circle type. Then $L_X$ has no interior points.
\end{lemma}
\begin{proof}
If $\cD(X)=\emptyset$, $L_X=X$ has no interior points by Lemma~\ref{r:lem:conn}. If $X$ is a single disc, $L_X$ is a circle. In the remaining cases $\hull(X)$ is a set as in Proposition~\ref{r:prop:tilde}: it contains a half-space, and it is not a half-space because $X$ is not a disc. So the planes $g\mathsf P_D$, $g\in G_X$, $D\in\cD(X)$, form a locally finite family.

Let $O\subset L_X$ be open and not empty, and let $z\in O$. If $z\in g(\Sph\setminus\bigcup\inte D)$ for some $g\in G_X$, then $g^{-1}z\in X\setminus\bigcup\inte D=\partial U_X$, so $O$ meets $gU_X$, a contradiction. Otherwise $z\in\inte D_1$ for some $D_1\in\cD(X)$; the point $r_{D_1}z$ is not in $\inte D_1$, so it lies in $\inte D_2$ for some $D_2\ne D_1$, and so on. We get discs $D_k$ with $D_k\ne D_{k+1}$ and $z\in\inte\Delta_k$, where $\Delta_k=g_{k-1}D_k$ and $g_k=r_{D_1}\cdots r_{D_k}$. As $r_{D_k}D_{k+1}\subset\inte D_k$, we have $\Delta_{k+1}\subset\inte\Delta_k$. The planes over $\partial\Delta_k$ are different members of a locally finite family, so their distance from a point $o\in\HH^3$ tends to $\infty$. Since $\Delta_k\subset D_1$, the diameter of $\Delta_k$ tends to $0$, and $\Delta_k\subset O$ for large $k$. But $g_kU_X=g_{k-1}r_{D_k}U_X\subset\Delta_k$, a contradiction.
\end{proof}

\subsection{Equivariant solution of the Beltrami equation}
\begin{definition}\label{r:def:equiv}
Let $X$ be of circle type. A quasiconformal homeomorphism $v$ of $\Sph$ is \emph{$X$-equivariant} if for every $D\in\cD(X)$ the set $v(D)$ is a closed round disc and $v\,r_D\,v^{-1}=r_{v(D)}$. We say that $v$ is \emph{$X$-admissible} if it is $X$-equivariant and conformal on $L_X$.
\end{definition}
So~\ref{r:A1} says that $w$ is $X'$-admissible. If $v$ is $X$-equivariant, $v(X)$ is of circle type with $\cD(v(X))=\{v(D)\}$, and $g\mapsto vgv^{-1}$ is an isomorphism $G_X\to G_{v(X)}$. Hence $v(gU_X)=(vgv^{-1})U_{v(X)}$ and
\begin{equation}\label{r:eq:vL}
v(L_X)=L_{v(X)} .
\end{equation}
Quasiconformal maps preserve null sets and are almost everywhere differentiable with an invertible differential. With~\eqref{r:eq:vL} it follows that
\begin{equation}\label{r:eq:comp}
\begin{minipage}{0.86\textwidth}
if $v$ is $X$-admissible, $v^{-1}$ is $v(X)$-admissible, and if moreover $v_1$ is $v(X)$-admissible, then $v_1v$ is $X$-admissible.
\end{minipage}
\end{equation}

\begin{lemma}\label{r:lem:fix}
Let $v$ be a homeomorphism of $\Sph$ and $D$ a closed round disc such that $\rho=v\,r_D\,v^{-1}$ is an anti-M\"obius map. Then $v(D)$ is a closed round disc and $\rho=r_{v(D)}$.
\end{lemma}
\begin{proof}
The fixed point set of $\rho$ is the Jordan curve $v(\partial D)$. Let $\sigma$ be the reflection in the circle through three points of this curve. Then $\sigma\rho$ is a M\"obius map with three fixed points, so $\rho=\sigma$, and $v(\partial D)$ is the circle fixed by $\sigma$. The closed set $v(D)$ is bounded by it.
\end{proof}

\begin{lemma}\label{r:lem:solve}
Let $Y$ be of circle type, and let $\nu$ be a measurable function on $U_Y$ with $\norm\nu_\infty\le k<1$. There is a $Y$-admissible quasiconformal homeomorphism $v$ of $\Sph$ with the Beltrami coefficient $\nu$ almost everywhere on $U_Y$ and $|\mu_v|\le k$ almost everywhere on $\Sph$. In particular $v(U_Y)$ is a circle domain.
\end{lemma}
\begin{proof}
Let $G=G_Y$. We fix a reflection $c$ of $\Sph$ and put $c_g=\id$ if $g\in G$ preserves the orientation, $c_g=c$ otherwise. Let $u$ be a quasiconformal homeomorphism with the coefficient $\nu$ on $U_Y$ and $0$ elsewhere. Let $\mu$ be on $gU_Y$ the coefficient of the orientation-preserving map $c_g\,u\,g^{-1}$, and $\mu=0$ on $L_Y$. This is well defined by Lemma~\ref{r:lem:pingpong}. The group $G$ is countable, so $\mu$ is measurable, and $|\mu(gz)|=|\nu(z)|$ for almost all $z\in U_Y$, because $g$ is conformal or anticonformal. By the measurable Riemann mapping theorem there is a quasiconformal homeomorphism $v$ with $\mu_v=\mu$.

Let $r=r_D$, $D\in\cD(Y)$, and $v_1=c\,v\,r$, which is quasiconformal. We claim $\mu_{v_1}=\mu$ almost everywhere. Let $g\in G$ and $h=rg$. On $hU_Y$ the maps $v$ and $c_huh^{-1}$ have the same coefficient, so $v=\kappa\,u\,h^{-1}$ there, where $\kappa$ is a conformal or anticonformal homeomorphism of $u(U_Y)$ onto $v(hU_Y)$. On $gU_Y$ we get $v_1=c\,\kappa\,u\,h^{-1}r=c\,\kappa\,u\,g^{-1}$. Since $v_1$ and $c_gug^{-1}$ preserve the orientation and differ by a conformal map from the left, $\mu_{v_1}=\mu$ on $gU_Y$. Further $rL_Y=L_Y$, $r$ preserves null sets, and $\mu_v=0$ almost everywhere on $L_Y$. So $\mu_{v_1}=0$ almost everywhere on $L_Y$, whatever the area of $L_Y$ is.

By the uniqueness in the measurable Riemann mapping theorem $v_1=Mv$ with a M\"obius map $M$, and $v\,r\,v^{-1}=c^{-1}M$ is anti-M\"obius. Lemma~\ref{r:lem:fix} applies.
\end{proof}

\begin{lemma}\label{r:lem:ext}
Let $X,X'$ be of circle type, let $U_X$ be rigid, and let $\phi\colon U_X\to U_{X'}$ be a $q$-quasiconformal homeomorphism. Then $\phi$ is the restriction of a $q$-quasiconformal homeomorphism $F$ of $\Sph$ that is $X$-admissible, and $F(X)=X'$.
\end{lemma}
\begin{proof}
Let $v$ be the map of Lemma~\ref{r:lem:solve} for $Y=X'$ and the coefficient of $\phi^{-1}$ on $U_{X'}$. Then $f=v\phi\colon U_X\to v(U_{X'})$ is conformal onto a circle domain. As $U_X$ is rigid, $f$ is the restriction of a M\"obius map $B$. Let $F=v^{-1}B$. This is a quasiconformal homeomorphism with $F=\phi$ on $U_X$, so $F(X)=X'$. The map $B$ is $X$-admissible with $B(X)=v(X')$, and $v^{-1}$ is $v(X')$-admissible by~\eqref{r:eq:comp}. So $F$ is $X$-admissible. The coefficient of $F$ is $0$ almost everywhere on $L_X$, and on $gU_X$ we have $F=(FgF^{-1})\,\phi\,g^{-1}$, where $g$ and $FgF^{-1}$ both preserve or both reverse the orientation. Hence $|\mu_F|\le\frac{q-1}{q+1}$ almost everywhere, and $F$ is $q$-quasiconformal.
\end{proof}

\begin{corollary}[rigidity is a quasiconformal invariant]\label{r:cor:riginv}
Let $U_X$ be rigid, and let $U_{X'}$ be a circle domain for which there is a quasiconformal homeomorphism $\phi\colon U_X\to U_{X'}$. Then $U_{X'}$ is rigid.
\end{corollary}
\begin{proof}
Let $g\colon U_{X'}\to U_{X''}$ be conformal onto a circle domain. By Lemma~\ref{r:lem:ext} $\phi$ and $g\phi$ are restrictions of $X$-admissible maps $F_0$ and $F$. By~\eqref{r:eq:comp} $k=FF_0^{-1}$ is $X'$-admissible, and $k=g$ on $U_{X'}$. So $k$ is conformal on the images of $U_{X'}$ under $G_{X'}$, by equivariance, and on $L_{X'}$. Hence $k$ is conformal almost everywhere, and it is a M\"obius map.
\end{proof}

\section{Isometries, limits and the comparison map}\label{r:sec:compare}

\subsection{Paths in \texorpdfstring{$S_1(N)$}{S1(N)}}
All closeness conditions below are stated in the path metric of $\partial N$. The following lemma transfers them to $S_1(N)$ and to $\Sph$. Let $t_U$ be the Kulkarni--Pinkall metric of an open set $U\subset\Sph$ whose complement has at least two points. It is the infimum of the hyperbolic metrics of the round open discs in $U$ that contain the given point. Round discs are connected, so $t_U=t_V$ on a component $V$ of $U$.

\begin{lemma}\label{r:lem:paths}
Let $N\in\cC$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\bi N$ have at least two points, let $z,z'\in U_N$ and $d_{\partial N}(r_N(z),r_N(z'))\le l<\infty$. Then $z$ and $z'$ are joined by a curve in $U_N$ whose length for $t_{U_N}$ is at most $C(l)$, a constant that depends only on $l$.
\item Let $z,z'\in U_N$, $d_{\partial N}(r_N(z),r_N(z'))\ge1$, where the value $\infty$ is allowed, and let $o\in\HH^3$ with $d(o,x_N(z))\le M$. Then the $c_o$-distance of $z$ and $z'$ is at least $c(M):=e^{-M}(1-e^{-1})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Divide a shortest curve from $r_N(z)$ to $r_N(z')$ into at most $l+1$ arcs of length at most one, and choose a point of $S_1(N)$ over each division point, with $x_N(z)$ and $x_N(z')$ over the ends. By \cite[Lemma~3.5]{TomE}(d) successive points are joined in $S_1(N)$ by curves of universal length. The map $\cG^1_N$ is locally Lipschitz, and by \cite[Lemma~3.5]{TomE}(a) its Lipschitz constant near $x$ is at most $2+\coth1$ for the metric $c_x$ on $\Sph$. By \cite[Lemma~3.2]{TomE} $\Delta(x,\cG_N^1(x))\subset U_N$, so $t_{U_N}\le c_x$ at $\cG^1_N(x)$ by \cite[(T1)]{TomE}. The image of the curve under $\cG^1_N$ has the required property.

(b) Let $x=x_N(z)$, and let $\sigma$ be the shortest $c_x$-arc from $z$ to $z'$, $\ell$ its length. Suppose $\ell<1-e^{-1}$. Then $\sigma\subset\Delta(x,z)\subset U_N$. Let $s(\tau)$ be the length of the curve $x_N\sigma$ from $x$ up to the parameter $\tau$. The point $x(\tau)$ satisfies $d(x,x(\tau))\le s(\tau)$, so $c_{x(\tau)}\le e^{s(\tau)}c_x$. By \cite[Lemma~3.5]{TomE}(a) $x_N$ does not increase lengths for $c_{x(\tau)}$ near $\sigma(\tau)$. Hence $ds\le e^sd\tau$ for the arc length $\tau$ of $c_x$, and $1-e^{-s}\le\ell<1-e^{-1}$. So $s<1$ on the whole arc, and $x$ and $x_N(z')$ have path distance less than one in $S_1(N)$. This contradicts the hypothesis, since $\pi_N$ does not increase lengths. Thus $\ell\ge1-e^{-1}$, and $c_o\ge e^{-M}c_x$.
\end{proof}

\subsection{Limits of isometries}
For sequences with $\overline N_j\to\overline N$, where $N_j,N\in\cC$, we use the convergence $p_j\to p$ of points $p_j\in\partial N_j$ to $p\in\partial N$ of \cite[Sec.~3.3]{TomE}. It takes the sheets into account if $N$ is flat. By \cite[Lemma~3.9]{TomE} and the text after it, path distances converge if the points converge, every sequence $p_j\in\partial N_j$ that is bounded in $\HH^3$ has a convergent subsequence, every point of $\partial N$ is a limit, and $z_j\to z\in U_N$ implies $r_{N_j}(z_j)\to r_N(z)$.

\begin{lemma}\label{r:lem:limit}
Let $N_j,N,N'_j,N'\in\cC$, $\overline N_j\to\overline N$, $\overline{N'_j}\to\overline{N'}$, and let $\partial N$ be connected. Let $J_j\colon\partial N_j\to\partial N_j'$ be homeomorphisms that multiply the path metrics by $\lambda_j$, $\lambda_j\to\lambda>0$, and suppose that $J_j(p_j)$ is bounded in $\HH^3$ for one sequence $p_j\in\partial N_j$ that converges to a point of $\partial N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a subsequence there is a map $J\colon\partial N\to\partial N'$ that multiplies the path metric by $\lambda$, such that $q_j\to q\in\partial N$ implies $J_j(q_j)\to J(q)$. If $\partial N'$ is connected, $J$ is onto, and $q_j'\to q'\in\partial N'$ implies $J_j^{-1}(q_j')\to J^{-1}(q')$.
\item If all $J_j$ preserve the orientation, so does $J$ as a map onto an open subset of $\partial N'$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $\{q^k\}$ be a countable dense subset of $\partial N$ and $q^k_j\to q^k$. Since $\partial N$ is connected, $d_{\partial N_j}(q^k_j,p_j)$ is bounded, so $J_j(q_j^k)$ is bounded in $\HH^3$. By a diagonal process these sequences converge for a subsequence to points $J(q^k)$. By \cite[Lemma~3.9]{TomE} $J$ multiplies distances by $\lambda$, and it extends to $\partial N$, which is complete. Let $q_j\to q$ and let $q^k$ be close to $q$. Then $\limsup d_{\partial N_j'}(J_jq_j,J_jq^k_j)=\lambda d_{\partial N}(q,q^k)$, so every limit point of $J_jq_j$ has distance at most $2\lambda d_{\partial N}(q,q^k)$ from $J(q)$. This gives $J_jq_j\to J(q)$. If $\partial N'$ is connected, the same applies to $J_j^{-1}$ and the points $J_j(p_j)$, and the limit is the inverse of $J$.

(b) $J$ is injective and continuous, so it is open. The regular points of $\partial N$ and $\partial N'$ in the sense of \cite[Lemma~3.10]{TomE} are open and dense. Hence there is a regular point $p$ for which $p'=J(p)$ is regular. By \cite[Lemma~3.10]{TomE}(a) a neighbourhood of $p$ in $\partial N$ is the graph of a function $u$ over a plane disc $V$, open subsets of $\partial N_j$ are graphs of functions $u_j$ over $V$, $u_j\to u$ uniformly, and the corresponding points converge. In all cases the exterior side is $\{x_3>u\}$, respectively $\{x_3>u_j\}$, where for a flat set the exterior side of a sheet is meant. The orientation for which the retraction has degree one is that of the exterior normal: if the set has an interior point $y$, the retraction is homotopic to the radial projection from $y$, since the segments from $r(\zeta)$ to $\zeta$ do not meet the interior; if the set is flat, the retraction is over the relative interior of the upper sheet the inverse of a homeomorphism onto an open set of the upper hemisphere that is compatible with the projection up to an orientation-preserving map. So the projections $\kappa_j$, $\kappa$ of the graphs to $V$ either all preserve or all reverse the orientation. The same holds for the projections $\kappa_j',\kappa'$ near $p'$. Let $\Delta\subset V$ be a small closed disc around $\kappa(p)$. The maps $f_j=\kappa_j'J_j\kappa_j^{-1}$ are defined on $\Delta$ for large $j$, injective, and converge uniformly to the injective map $f=\kappa'J\kappa^{-1}$ by~(a). Hence $f_j$ and $f$ have the same degree over $f(\kappa(p))$ for large $j$, and $J$ preserves the orientation near $p$, hence on $\partial N$.
\end{proof}

\subsection{Filling}
\begin{lemma}\label{r:lem:fill}
Let $N\in\cC$ have interior points, let $\Sigma$ be a component of $\partial N$, and let $V$ be the component $r_N^{-1}(\Sigma)$ of $U_N$. There is exactly one closed convex set $P\supset N$ with $\partial P=\Sigma$. It satisfies $P=N$ near $\Sigma$, $U_P=V$, $r_P=r_N$ and $x_P=x_N$ on $V$, and the path metrics and orientations of $\partial P$ and $\Sigma$ agree.
\end{lemma}
\begin{proof}
$r_N^{-1}(\Sigma)$ is connected by \cite[Lemma~3.3]{TomE}, and it is open and closed in $U_N$. Let $O$ be the set of all $q\in\HH^3\setminus N$ with $\pi_N(q)\in\Sigma$, and $P=\HH^3\setminus O$. Since $\pi_N$ is continuous on $\HH^3\setminus N$ and is the identity on $\partial N$, and $\Sigma$ is open and closed in $\partial N$, the set $O$ is open, the points of $P\setminus N$ and of $\partial N\setminus\Sigma$ are interior points of $P$, and $P=N$ near $\Sigma$. So $\partial P=\Sigma$. For $q\in P\setminus N$ the segment $[q,\pi_N(q)]$ belongs to $P$, so $P$ is connected. It is locally convex, hence convex by the theorem of Tietze and Nakajima. For $q\in O$ the point of $P$ nearest to $q$ belongs to $\partial P=\Sigma\subset N$, so it is $\pi_N(q)$. Hence $S_1(P)$ is the part of $S_1(N)$ over $\Sigma$, with the same normals, and the remaining claims follow. Uniqueness holds because two closed convex sets with the same boundary and a common interior point are equal: if $x$ is a common interior point and $y$ belongs to the first set and not to the second one, $[x,y]$ contains a point $b\ne y$ of the boundary of the second set, and $b$ is an interior point of the first one.
\end{proof}

\subsection{The comparison map}\label{r:sec:map}
Let $K,K'\in\cC$ and let $I\colon\partial K\to\partial K'$ be a homeomorphism that multiplies the path metric by a constant. We say that a homeomorphism $\phi\colon U_K\to U_{K'}$ is \emph{$C$-close to $I$} if
\begin{equation}\label{r:eq:close}
d_{\partial K'}\bigl(r_{K'}(\phi(z)),\,I\,r_K(z)\bigr)\le C\qquad(z\in U_K) .
\end{equation}
In this language~\ref{r:A3} says that $wi$ is $C$-close to $JI_0^{-1}$.

The following is part of Theorem~\ref{u:thm:map}. \emph{Let $K,K'\in\cC$ have interior points, let $\partial K$ be connected and $\diam K=\infty$, and let $I\colon\partial K\to\partial K'$ be an orientation-preserving homeomorphism that multiplies the path metric by a number in $[1/\sqrt2,\sqrt2]$. Then there is a $q_1$-quasiconformal homeomorphism $\Phi\colon S_1(K)\to S_1(K')$ with $d_{\partial K'}(\pi_{K'}\Phi(x),I\pi_K(x))\le C_1$ for $x\in S_1(K)$, where $q_1$ and $C_1$ are universal.} The theorem bounds the path distance of $\Phi$ from a homeomorphism $\Phi_0$ of $S_1(K)$ onto $S_1(K')$ over $I$, up to a small error in the path metric of $\partial K'$, and $\pi_{K'}$ does not increase lengths; this gives the inequality in the path metric. The map $\cG_K^1$ is $2$-quasiconformal by \cite[Lemma~3.5]{TomE}(a). So
\begin{equation}\label{r:eq:phi}
\phi=\cG_{K'}^1\,\Phi\,x_K\colon U_K\to U_{K'}
\end{equation}
is a $4q_1$-quasiconformal homeomorphism that is $C_1$-close to $I$. We put $q_0=4q_1$ and $C_0=C_1$.

\begin{remark}[sets far from the hull]\label{r:rem:far}
This statement is used below for sets that are not contained in a bounded neighbourhood of $\hull(\bi K)$: in Proposition~\ref{r:prop:model}, where $K$ and $K'$ are arbitrary sets with isometric boundaries, and in Step~4 of the proof of Theorem~\ref{r:thm:R}, where the distance of $N_j$ from the hull tends to infinity with $j$ and nothing is known on that of $P_j$. For isometries it is \cite[Thm.~25.2]{TomE}(a) and the first claim of~(c), and we verify the hypotheses. The sets have interior points and connected boundaries, and $I$ is an orientation-preserving isometry. So conditions (I1) and (I2) of \cite[Sec.~25]{TomE} hold with $\varpi_0(s)=s$ and $Q=\emptyset$, and (I3), (I4) are empty. The diameters are infinite. No hypothesis on $\bi K$, on the curvature or on the distance from the hull occurs in \cite[Thm.~25.2]{TomE}. Its proof works with limits of convex sets with a base point on the boundary, which are different from $\HH^3$ because the supporting planes converge, and with marked points on $S_1$; the constants are universal by compactness over all these sets. The condition of being close to the hull belongs to \cite[Thm.~34.1]{TomE}, which is used only in Remark~\ref{r:rem:hyp}. The extension of $\phi$ to $\Sph$ is a hypothesis in the second claim of \cite[Thm.~25.2]{TomE}(c), and this claim is not used here.
\end{remark}

For flat sets we need an approximation by sets with interior points.
\begin{lemma}\label{r:lem:flatapprox}
Let $K\in\cC$ be flat and $\partial K$ connected and not compact. There are $T_k\to0$, sets $P_k\in\cC$ with interior points and connected boundaries, and orientation-preserving homeomorphisms $X_k\colon\partial K\to\partial P_k$ that multiply the path metric by $(1-T_k)^{-1/2}$, such that $\overline P_k\to\overline K$, $X_k(q)\to q$ for all $q\in\partial K$, and $q_k\to q$, $q_k\in\partial P_k$, implies $X_k^{-1}(q_k)\to q$ in $\partial K$.
\end{lemma}
\begin{proof}
\emph{The sets.} Let $T\in(0,\frac12]$. Steps~1 to~5 of the proof of \cite[Prop.~32.1]{TomE} up to the sentence that the image of $X_T$ is a component of $\partial N_T$, and the last paragraph of this proof, hold for every set in $\cC$. The property that $\bi K$ is NED is used only in between, to show that $\partial N_T$ is connected. They give a set $N_T\in\cC$ with interior points and a homeomorphism $X_T$ from $\partial K$ onto a component $\Sigma_T$ of $\partial N_T$ that multiplies the path metric by $(1-T)^{-1/2}$, and every regular point $p\in\partial K$ has a neighbourhood $\mathcal E_p$ with
\begin{equation}\label{r:eq:displ}
\int_{\mathcal E_p}d(X_T(q),q)\,da(q)\le C_pT^{1/4},
\end{equation}
where $\mathcal E_p$ and $C_p$ do not depend on $T$. The map $X_T$ is the limit, in the sense of Lemma~\ref{r:lem:limit}(a), of maps $X_{n,T}\colon\partial N_n\to\partial N_{n,T}$ with $\overline N_n\to\overline K$, $\overline N_{n,T}\to\overline N_T$ that belong to smooth paths beginning with the identity. So they preserve the orientation, and so does $X_T$ by Lemma~\ref{r:lem:limit}(b). Let $P_T$ be the set of Lemma~\ref{r:lem:fill} for $N_T$ and $\Sigma_T$.

\emph{The limit of $X_T$ in $\HH^3$.} Countably many sets $\mathcal E_p$ cover the regular points. By~\eqref{r:eq:displ} and a diagonal process there are $T_k\to0$ with $X_{T_k}(q)\to q$ in $\HH^3$ for almost all $q\in\partial K$, and for all $q$ since the maps are $\sqrt2$-Lipschitz. We write $X_k$, $P_k$. The sets $P_k$ have boundary points $X_k(q)$ that converge in $\HH^3$, so for a subsequence $\overline P_k\to\overline P$ with a closed convex set $P\ne\HH^3$. It contains $K$, so $P\in\cC$. By the proof of Lemma~\ref{r:lem:limit}(a), applied to $X_k\colon\partial K\to\partial P_k$, for a further subsequence $X_k(q)\to X(q)\in\partial P$ in the sense of points of the boundaries, where $X\colon\partial K\to\partial P$ preserves path distances, and the point of $\HH^3$ under $X(q)$ is that under $q$.

\emph{$P=K$.} If $P$ had interior points, the map $\partial P\to\HH^3$ would be injective. But the two points of $\partial K$ over a relatively interior point of $K$ have a positive distance and the same image in $\HH^3$, a contradiction. So $P$ is flat, in the plane of $K$. As $\partial K$ is connected, $K$ has a relative boundary. Let $b$ be a point of it, and let $q_n^\pm$ be the two points of $\partial K$ over relatively interior points $q_n\to b$. Then $d_{\partial K}(q_n^+,q_n^-)\to0$, and $X(q_n^+)\ne X(q_n^-)$ are the points of the two sheets of $P$ over $q_n$. Their distance in $\partial P$ is twice the distance of $q_n$ from the relative boundary of $P$, or infinite if $P$ is a plane. Hence $b$ belongs to the relative boundary of $P$. If there were $y\in P\setminus K$, the segment from a relatively interior point $x$ of $K$ to $y$ would leave $K$ at a point $b\ne y$ of the relative boundary of $K$, and $b$ would be a relatively interior point of $P$, a contradiction. Hence $P=K$.

\emph{$X=\id$.} $X$ covers the identity of $K$. On the relative interior of a sheet it is by continuity the identity or the exchange of the sheets, and by injectivity it is the same alternative for both sheets. By Lemma~\ref{r:lem:limit}(b) $X$ preserves the orientation, so $X=\id$. If $q_k\to q$, then $d_{\partial P_k}(q_k,X_k(q))\to0$ by \cite[Lemma~3.9]{TomE}, and $d_{\partial K}(X_k^{-1}(q_k),q)\to0$. Every subsequence has a further subsequence with these properties, so they hold for the whole sequence $T_k$.
\end{proof}

\begin{proposition}\label{r:prop:model}
Let $K,K'\in\cC$, let $\partial K$ be connected and not compact, and let $I\colon\partial K\to\partial K'$ be an orientation-preserving isometry. There is a $q_0$-quasiconformal homeomorphism $\phi\colon U_K\to U_{K'}$ that is $C_0$-close to $I$. The constants $q_0,C_0$ are universal. $K$ and $K'$ may be flat, and nothing is supposed on their ideal boundaries.
\end{proposition}
\begin{proof}
If both sets have interior points, this is~\eqref{r:eq:phi}; the diameter of $K$ is infinite, since $\partial K$ is closed in $\HH^3$, complete and not compact. In the general case let $K_k=K$ and $X_k=\id$ if $K$ has interior points, and let $K_k=P_k$, $X_k$ be as in Lemma~\ref{r:lem:flatapprox} otherwise. Let $K_k',X_k'$ be defined in the same way for $K'$, for the same numbers $T_k$, after passing to a common subsequence, which is possible since the proof of Lemma~\ref{r:lem:flatapprox} may begin with any sequence tending to zero. Then $I_k=X_k'IX_k^{-1}\colon\partial K_k\to\partial K_k'$ multiplies the path metric by a number in $[1/\sqrt2,\sqrt2]$ that tends to $1$, and it preserves the orientation. By Lemma~\ref{r:lem:flatapprox}
\begin{equation}\label{r:eq:Ik}
q_k\to q\in\partial K\ \Rightarrow\ I_k(q_k)\to I(q),\qquad q'_k\to q'\in\partial K'\ \Rightarrow\ I_k^{-1}(q'_k)\to I^{-1}(q') .
\end{equation}
Let $\phi_k\colon U_{K_k}\to U_{K_k'}$ be the $q_0$-quasiconformal homeomorphism~\eqref{r:eq:phi} that is $C_0$-close to $I_k$. Compact subsets of $U_K$ are contained in $U_{K_k}$ for large $k$, and the same holds for $K'$.

\emph{Three points.} The surface $\partial K$ is complete, connected and not compact, so it contains points at every distance from a given point. Hence there are $z_1,z_2,z_3\in U_K$ such that the points $r_K(z_i)$ have mutual distances at least $2C_0+3$. For large $k$ the points $r_{K_k'}(\phi_k(z_i))$ are bounded in $\HH^3$ and have mutual path distances at least $1$, by~\eqref{r:eq:Ik} and the closeness. By Lemma~\ref{r:lem:paths}(b) the points $\phi_k(z_i)$, $i=1,2,3$, have mutual distances at least $d>0$ for the metric $c_o$ of a fixed point $o$, with $d$ independent of $k$.

\emph{Convergence.} A family of $q_0$-quasiconformal embeddings of a domain into $\Sph$ is equicontinuous on compact sets if each of them omits two values whose distance is bounded from below~\cite[Ch.~II.5]{LV73}. On $U_K\setminus\{z_1,z_2\}$ the map $\phi_k$ omits $\phi_k(z_1)$ and $\phi_k(z_2)$, and the same holds for the other pairs. So the maps $\phi_k$ are equicontinuous on compact subsets of $U_K$, and for a subsequence they converge locally uniformly to $\phi\colon U_K\to\Sph$. Let $z\in U_K$. The points $r_{K_k'}(\phi_k(z))$ are bounded by~\eqref{r:eq:Ik} and the closeness, so $\phi(z)\in U_{K'}$ by \cite[Lemma~3.9]{TomE}.

Let $z_k'\to z'\in U_{K'}$ and $\psi_k=\phi_k^{-1}$. The point $I_kr_{K_k}(\psi_k(z_k'))$ has distance at most $C_0$ from $r_{K_k'}(z_k')\to r_{K'}(z')$. By~\eqref{r:eq:Ik} the points $r_{K_k}(\psi_k(z'_k))$ are bounded, so the limit points of $\psi_k(z'_k)$ belong to $U_K$. Moreover $\psi_k$ takes the values $z_i$ at the points $\phi_k(z_i)\to\phi(z_i)\in U_{K'}$, which are different. As before the $\psi_k$ are equicontinuous on compact subsets of $U_{K'}$ and converge for a subsequence to $\psi\colon U_{K'}\to U_K$, locally uniformly. From $\psi_k\phi_k=\id$ and $\phi_k\psi_k=\id$ we get $\psi\phi=\id$, $\phi\psi=\id$. So $\phi$ is a homeomorphism onto $U_{K'}$, and it is $q_0$-quasiconformal as a locally uniform limit. Finally $r_{K'_k}(\phi_k(z))\to r_{K'}(\phi(z))$ and $I_kr_{K_k}(z)\to Ir_K(z)$, so the path distances converge by \cite[Lemma~3.9]{TomE}, and $\phi$ is $C_0$-close to $I$.
\end{proof}

\begin{lemma}\label{r:lem:norm}
Let $K,K'\in\cC$, let $\partial K$ be connected and not compact, let $I\colon\partial K\to\partial K'$ be an isometry, and let $F$ be a $q$-quasiconformal homeomorphism of $\Sph$ with $F(U_K)=U_{K'}$ whose restriction to $U_K$ is $C$-close to $I$. If $W_F$ belongs to $F$, then $d(W_F(p),I(p))\le C'$ for all $p\in\partial K$, where $C'$ depends only on $q$ and $C$.
\end{lemma}
\begin{proof}
Let $m=2C+1$ and $p=p_1\in\partial K$. There are $p_2,p_3\in\partial K$ at distances $m$ and $2m$ from $p$, so the mutual distances of $p_1,p_2,p_3$ are in $[m,3m]$. Let $p_l=r_K(z_l)$. By the closeness the points $r_{K'}(F(z_l))$ have mutual distances at least $1$. Moreover $d(x_K(z_l),p)\le2m+1$ and $d(x_{K'}(F(z_l)),I(p))\le2m+C+1$. By Lemma~\ref{r:lem:paths}(b) the mutual $c_p$-distances of the $z_l$ and the mutual $c_{I(p)}$-distances of the $F(z_l)$ are at least $d=d(C)>0$. So $F$ is $d$-normalized at $(p,I(p))$, and \cite[Lemma~25.3]{TomE}(b) gives the claim.
\end{proof}
The bound is uniform over $\partial K$ although $\partial K$ may contain points at arbitrarily large distance from $\hull(\bi K)$.

\section{Uniqueness}\label{r:sec:unique}

\subsection{From a boundary map to an isometry}
\begin{proposition}\label{r:prop:ind}
Let $K,K'\in\cC$ have interior points and ideal boundaries $X\ne\emptyset$, $X'$ of circle type, and let neither of them be a closed half-space. Let $I\colon\partial K\to\partial K'$ be an orientation-preserving isometry, and let $F$ be an $X$-admissible quasiconformal homeomorphism of $\Sph$ with $F(X)=X'$ and
\begin{equation}\label{r:eq:bound}
\sup_{p\in\partial K}d(W_F(p),I(p))<\infty .
\end{equation}
Then $I$ is induced by an isometry $A$ of\/ $\HH^3$ with $A(K)=K'$.
\end{proposition}
\begin{proof}
Let $\widetilde N,\widetilde N'$ be the sets of Proposition~\ref{r:prop:tilde} for $K,K'$. For $g\in G_X$ let $g'=FgF^{-1}\in G_{X'}$. The isometry $g'$ preserves the orientation if and only if $g$ does. Let $\widetilde I(gp)=g'I(p)$ for $p\in\partial K$, $g\in G_X$. By Proposition~\ref{r:prop:tilde} for $K$ and $K'$ this is a well-defined bijection $\partial\widetilde N\to\partial\widetilde N'$. It is an isometry of the path metrics and preserves the orientation.

\emph{The bound on $\partial\widetilde N$.} For $x\in\HH^3$ the map $F$ is $1$-normalized at $(gx,W_F(gx))$, and $g$ maps $c_x$ to $c_{gx}$. So $Fg$ is $1$-normalized at $(x,W_F(gx))$. In the same way $g'F$ is $1$-normalized at $(x,g'W_F(x))$. Since $Fg=g'F$, \cite[Lemma~25.3]{TomE}(b), applied to this map or to its composition with a reflection, gives $d(W_F(gx),g'W_F(x))\le C$, where $C$ depends only on the dilatation of $F$ and not on $g$. For $p\in\partial K$ we get
\[
d(W_F(gp),\widetilde I(gp))\le C+d(g'W_F(p),g'I(p))=C+d(W_F(p),I(p)) ,
\]
and the right side is bounded.

\emph{Conclusion.} By Proposition~\ref{r:prop:tilde} and~\eqref{r:eq:vL} $\bi\widetilde N=L_X$ and $F(L_X)=L_{X'}=\bi\widetilde N'$. The set $L_X$ has no interior points by Lemma~\ref{r:lem:noint}, and $F$ is conformal on it. So all hypotheses of Theorem~\ref{u:thm:main} are satisfied for $\widetilde N,\widetilde N',F,\widetilde I$, and there is an isometry $A$ with $A(\widetilde N)=\widetilde N'$ and $A=\widetilde I$ on $\partial\widetilde N$. In particular $A=I$ on $\partial K$. The closed convex sets $K$ and $A^{-1}(K')$ have the same boundary $\partial K$, and both contain $\widetilde N$, which has interior points. By the last argument in the proof of Lemma~\ref{r:lem:fill} they are equal. Note that nothing is transferred to a quotient here, since $\widetilde I$ is defined on all of $\partial\widetilde N$ and the conclusion is read on $\partial K\subset\partial\widetilde N$.
\end{proof}

\subsection{Hyperbolic boundaries}
\begin{lemma}\label{r:lem:hyphull}
Let $K\in\cC$, and let $\partial K$ have curvature $-1$, that is, let $\partial K$ be locally isometric to the hyperbolic plane. Then $K=\hull(\bi K)$.
\end{lemma}
\begin{proof}
By the theorem of Minkowski it suffices that no extreme point of the closure $\overline K$ in the projective model lies in $\HH^3$. Let first $K$ be flat. The curvature measure of the double on an arc of the relative boundary is twice the turn of this arc. It is zero, so the relative boundary consists of complete geodesics and contains no extreme points.

Let $K$ have interior points, and suppose that there is an extreme point in $\HH^3$. By the theorem of Straszewicz the exposed points are dense in the extreme points. So there is an exposed point $p\in\HH^3$, that is, a plane $\mathsf P$ with $\mathsf P\cap\overline K=\{p\}$. After an isometry $p$ is the origin of the model. In suitable orthonormal coordinates $(y,x_3)$ the set $K$ is near $0$ the set above the graph of a convex function $u$ on a neighbourhood $V\subset\{|y|<\frac14\}$ of $0\in\R^2$ with a Lipschitz constant $M$ and values in $[-\frac14,\frac14]$. The $x_3$-direction points into $K$, so $\mathsf P$ is not vertical. It is the graph of an affine function $\ell$ with $u>\ell$ on $V\setminus\{0\}$ and $u(0)=\ell(0)$. Let $V_0\subset V$ be a closed disc around $0$. As $u-\ell\ge\delta>0$ on $\partial V_0$, for every affine function $\ell'$ with $\nabla\ell'$ close to $\nabla\ell$ the function $u-\ell'$ attains its minimum over $V_0$ at an interior point. Hence the set of the subgradients of $u$ at points of $\inte V_0$ contains an open set, and the Monge--Amp\`ere measure of $u$ on $\inte V_0$ is positive.

We show that this measure is zero. Let $Q=K\cap\overline{B(0,r)}$, where $r$ is so large that $\partial Q=\partial K$ over $V$, and let $Q_j\to Q$ be compact convex sets with smooth strictly convex boundaries~\cite[Sec.~5.4]{TomZ}. Over a smaller disc $V_1\supset V_0$ they are bounded by graphs of convex functions $u_j\to u$, and for large $j$ the Lipschitz constant of $u_j$ on $V_1$ is at most $M+1$, since convex functions that converge uniformly on $V$ have this property. By the formulas in the proof of \cite[Lemma~23.1]{TomE}(b) the measure $\omega_{Q_j}+da=K_e\,da$ is comparable, for $|x|\le\frac34$, to the Euclidean Gauss curvature measure, which is $\det D^2u_j\,(1+|\nabla u_j|^2)^{-3/2}dy$. So the Monge--Amp\`ere measure of $u_j$ on $V_1$ is at most $C(M)$ times the image of $\omega_{Q_j}+da$. Both sides converge weakly, the first by the continuity of the Monge--Amp\`ere measure, the second by \cite[Lemma~23.1]{TomE}(a). The curvature measure depends only on the path metric, so $\omega_Q+da=0$ over $V_1$ by hypothesis. This is a contradiction.
\end{proof}

\subsection{Proof of Theorem~\texorpdfstring{\ref{r:thm:A}}{A}}
Let $X=\bi K$, $X'=\bi K'$. The surfaces $\partial K$ and $\partial K'$ are connected by Corollary~\ref{r:cor:ends}. If $I$ reverses the orientation, we replace $K'$ by its image under a reflection $R$ of $\HH^3$ and $I$ by $RI$. So we may assume that $I$ preserves the orientation.

\emph{Compact sets.} If $X=\emptyset$ or $X'=\emptyset$, both surfaces are compact, and $X=X'=\emptyset$. The empty set is NED, and the claim is \cite[Thm.~1.2]{TomE}, which contains flat sets. From now on $X$ and $X'$ are not empty.

\emph{Half-spaces.} Let one of the sets be a closed half-space. By symmetry, since the claims for $I$ and $I^{-1}$ are equivalent, let it be $K$. By Corollary~\ref{r:cor:ends} $X'$ has exactly one component. If it were a point, \cite[Cor.~22.1]{TomE}(b), applied to $I^{-1}$, would give an isometry that maps the point $X'$ onto the disc $X$. So $X'$ is a closed round disc, and $\partial K'$ is isometric to the hyperbolic plane. By Lemma~\ref{r:lem:hyphull} $K'=\hull(X')$ is a closed half-space. An isometry between two hyperbolic planes in $\HH^3$ is the restriction of exactly two isometries of $\HH^3$, and one of them maps $K$ onto $K'$.

\emph{Sets with interior points that are not half-spaces.} Let $\phi\colon U_K\to U_{K'}$ be the map of Proposition~\ref{r:prop:model} for $I$. As $U_K=U_X$ is rigid, $\phi$ is by Lemma~\ref{r:lem:ext} the restriction of an $X$-admissible quasiconformal homeomorphism $F$ with $F(X)=X'$. By Lemma~\ref{r:lem:norm} the bound~\eqref{r:eq:bound} holds, and Proposition~\ref{r:prop:ind} gives the claim. The hypothesis of rigidity has been used for $U_K$ itself, and the target has been deformed.

\emph{Flat sets.} Let $K$ or $K'$ be flat. Let $\phi$ and $F$ be as before; Proposition~\ref{r:prop:model}, Lemma~\ref{r:lem:ext} and Lemma~\ref{r:lem:norm} apply to flat sets. One of the sets $X$, $X'=F(X)$ is totally disconnected and of zero area by~\eqref{r:eq:flat}, and so is the other one. Theorem~\ref{u:thm:main} requires interior points, so we use the approximation and the uniqueness for $K_e\ge T$ (see~\ref{u:thm:null}) in the following form.
\begin{enumerate}[label=\textup{(F\arabic*)}]
\item\label{r:F1} (Proposition~\ref{u:prop:first}) \emph{Let $M\in\cC$, flat or not, let $\bi M$ be null and not empty and $\partial M$ connected. For $T\in(0,\frac12]$ there are $M_T\in\cC$ with interior points and $K_e\ge T$, an orientation-preserving homeomorphism $X_T\colon\partial M\to\partial M_T$ that multiplies the path metric by $(1-T)^{-1/2}$, and a quasiconformal homeomorphism $w_T$ of $\Sph$ with $w_T(\bi M)=\bi M_T$ and $\sup d(W_{w_T},X_T)<\infty$ on $\partial M$. Every regular point $p\in\partial M$ has a neighbourhood $\mathcal E_p$ with $\int_{\mathcal E_p}d(X_T(q),q)\,da(q)\le C_pT^{1/4}$, where $\mathcal E_p,C_p$ do not depend on $T$.}
\item\label{r:F2} (Theorem~\ref{u:thm:UT}) \emph{In the situation of Theorem~\ref{u:thm:main} with $K_e\ge T>0$ on $\partial N$, the isometry is induced by an isometry of $\HH^3$.}
\end{enumerate}
Let $(K_T,X_T,w_T)$ and $(K_T',X_T',w_T')$ be as in~\ref{r:F1} for $K$ and $K'$, and $I_T=X_T'IX_T^{-1}\colon\partial K_T\to\partial K'_T$, an orientation-preserving isometry. Let $F_T=w_T'Fw_T^{-1}$. This is a quasiconformal homeomorphism with $F_T(\bi K_T)=\bi K_T'$. The set $\bi K_T=w_T(X)$ is null, so it has no interior points and $F_T$ is conformal on it. For $p=X_T(x)$, $x\in\partial K$, the points
\[
W_{F_T}(p),\quad W_{w_T'}W_F(x),\quad W_{w_T'}(I(x)),\quad X_T'(I(x))=I_T(p)
\]
have mutual distances that are bounded uniformly in $x$ for fixed $T$, by \cite[Lemma~25.3]{TomE}(c). So~\ref{r:F2} applies to $K_T,K'_T,F_T,I_T$, and there is an isometry $E_T$ of $\HH^3$ with $X_T'I=E_TX_T$ on $\partial K$.

For $q\in\partial K$ we have $d(E_T(q),I(q))\le d(q,X_T(q))+d(X'_T(I(q)),I(q))$. The points $p$ for which $p$ and $I(p)$ are regular are open and dense in $\partial K$, and $I$ preserves the area. By~\ref{r:F1} each of them has a neighbourhood $\mathcal E$ with $\int_{\mathcal E}d(E_T,I)\,da\le CT^{1/4}$, where $C$ does not depend on $T$. So $E_T$ stays in a compact set, and for a sequence $T\to0$ it converges to an isometry $A$ with $A(q)=I(q)$ in $\HH^3$ for all $q\in\partial K$. Let $|\partial K|\subset\HH^3$ be the image of $\partial K$. Then $A(|\partial K|)=|\partial K'|$. A set in $\cC$ whose boundary is connected and contained in a plane is flat or a half-space, and $X$ and $X'$ contain no disc. Hence both sets are flat, and $A(K)=A(|\partial K|)=|\partial K'|=K'$. Let $A_*\colon\partial K\to\partial K'$ be induced by $A$. The isometry $A_*^{-1}I$ of $\partial K$ covers the identity of $K$, so it is the identity or the exchange of the sheets, as in the proof of Lemma~\ref{r:lem:flatapprox}. In the first case $I$ is induced by $A$, in the second case by the composition of $A$ with the reflection in the plane of $K$, applied first.\qed

\section{Existence of a realization and independence}\label{r:sec:exist}
\begin{theorem}[Alexandrov~{\cite[Ch.~XII, Sec.~2]{Ale06}}]\label{r:thm:alex}
Every complete planar surface $S$ of curvature at least $-1$ is isometric to $\partial K_0$ for some $K_0\in\cC$.
\end{theorem}
In this generality the theorem is stated in~\cite[Sec.~1.1]{Zha26b}. After a reflection the isometry preserves the orientation. If $S$ is the boundary of a given set $K$, as in Theorems~\ref{r:thm:C} and~\ref{r:thm:unmarked}, we take $K_0=K$, and Theorem~\ref{r:thm:alex} is not used.

\begin{proposition}\label{r:prop:indep}
Let $S$ be a complete planar surface of curvature at least $-1$ that is not compact, let $(K_0,I_0)$ and $(K_1,I_1)$ be realizations of $S$, and let $r_0,r_1$ be the maps~\eqref{r:eq:cstar}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a $q_0$-quasiconformal homeomorphism $\phi\colon U_{K_0}\to U_{K_1}$ with $d_S(r_1\phi(z),r_0(z))\le C_0$ for $z\in U_{K_0}$.
\item $U_{K_0}$ is conformal to a circle domain if and only if $U_{K_1}$ is.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) is Proposition~\ref{r:prop:model} for $I=I_1I_0^{-1}$. (b) Let $i\colon U_{K_0}\to W$ be conformal onto a circle domain, and let $v$ be the map of Lemma~\ref{r:lem:solve} for $\Sph\setminus W$ and the coefficient of $\phi i^{-1}\colon W\to U_{K_1}$. Then $v\,i\,\phi^{-1}\colon U_{K_1}\to v(W)$ is conformal onto a circle domain. The other direction is the same.
\end{proof}

\section{Realization over a given circle domain}\label{r:sec:real}
In this section we prove Theorem~\ref{r:thm:R}. Tame metrics are defined in~\cite[Def.~1.2]{TomB}, bounded geometry and hull type before~\cite[Thm.~1.5]{TomB}. Let $U_0=U_{K_0}=(S,c^*)$, $X_0=\bi K_0$, $W'=U_{X'}$, $G=G_{X'}$ and $L'=L_{X'}$. Since $S$ is connected and not compact, $U_0$ is connected and $X_0,X'$ are not empty.

\emph{At most two points.} Let $X_0$ or $X'$ have at most two points. Then one of the domains $U_0$, $W'$ is the complement of one or two points. Isolated singularities of injective holomorphic maps are removable or poles, so $i$ or $i^{-1}$ extends to a M\"obius map. Let $w$ be the M\"obius map that extends $i^{-1}$. Then $w$, $K'=K_0$ and $J=I_0$ have all properties, with $C=0$. From now on $X_0$ and $X'$ have at least three points. $L'$ has at least three points, too: it contains $\fr X'$, which contains a circle if $X'$ has a disc, and is $X'$ otherwise.

\subsection*{Step 1: truncation and smoothing}
Let $H=\hull(X_0)$ and $K_{(R)}=\{x\in K_0:d(x,H)\le R\}$. The function $d(\cdot,H)$ is convex, so $K_{(R)}$ is closed and convex. It contains $H$, $\bi K_{(R)}=X_0$, and $\overline{K_{(R)}}\to\overline{K_0}$ for $R\to\infty$. The truncation is necessary, since a tame metric belongs only to sets in a bounded neighbourhood of the hull (\cite[Thm.~1.5]{TomB}), and $K_0$ need not have this property.

\begin{lemma}\label{r:lem:smooth}
For $P\in\cC$ let $P_s=\{d(\cdot,P)\le s\}$. For every $\eps\in(0,1]$ there are a closed convex set $N$ with smooth boundary and $P_{\eps/2}\subset N\subset P_{2\eps}$ and constants $b_0,b_1>0$ and $\beta_k$, $k\ge1$, that depend only on $\eps$, such that the shape operator $B$ of $\partial N$ satisfies $b_0\le B\le b_1$ and $|\nabla^kB|\le\beta_k$.
\end{lemma}
\begin{proof}
Let $\rho=d(\cdot,P)$ and $g=\frac12\rho^2$. As in the proof of \cite[Lemma~3.5]{TomE}(a) the boundary of $P_s$ lies at each of its points between a ball of radius $s$ and an equidistant surface at distance $s$ from a plane. So $\rho$ is of class $C^{1,1}$ on $\{\frac\eps4\le\rho\le3\}$, and almost everywhere $\tanh\rho\le\Hess\rho\le\coth\rho$ on $(\nabla\rho)^\perp$. As $\Hess g=d\rho\otimes d\rho+\rho\Hess\rho$, almost everywhere
\[
c_\eps\le\Hess g\le4\ \text{ on }\{\tfrac\eps4\le\rho\le3\},\qquad c_\eps=\tfrac\eps4\tanh\tfrac\eps4,\qquad|\nabla g|=\rho\le3 .
\]
For $0<s\le\frac\eps{16}$ let $g_s(x)=\int_{T_x\HH^3}g(\exp_xv)\chi_s(|v|)\,dv$, where $\chi_s$ is smooth, constant near $0$, supported in $[0,s]$, and $\int\chi_s(|v|)dv=1$. This is an integral of $g$ against a smooth kernel that depends only on the distance and has bounded support. By homogeneity $|\nabla^kg_s|\le C(k,s)$ on $\{\rho\le\frac52\}$.

\emph{The Hessian of $g_s$ on $\{\frac\eps2\le\rho\le\frac52\}$.} Let $\gamma$ be a unit speed geodesic, and let $\tau_t$ be the parallel transport along it. Then $g_s(\gamma(t))=\int g(\gamma_v(t))\chi_s(|v|)\,dv$ with $\gamma_v(t)=\exp_{\gamma(t)}(\tau_tv)$. For $v=0$ this is $\gamma$. By smooth dependence and homogeneity $\bigl||\gamma_v'|-1\bigr|\le Cs$ and $|\nabla_t\gamma_v'|\le Cs$ for $|v|\le s$. By the theorem of Rademacher and Fubini's theorem $g$ is twice differentiable at $\gamma_v(t)$ for almost all $(t,v)$, and for almost all $v$ the function $(g\circ\gamma_v)'$ is Lipschitz with the derivative $\Hess g(\gamma_v',\gamma_v')+dg(\nabla_t\gamma'_v)$ for almost all $t$. So $\frac12c_\eps\le\Hess g_s\le5$ if $s=s(\eps)$ is small. In the same way $|g_s-g|\le Cs$ and $|\nabla g_s-\nabla g|\le Cs$, and for small $s(\eps)$ we have $|\nabla g_s|\ge\frac\eps4$ and $dg_s(\nabla\rho)>0$ on $\{\frac\eps2\le\rho\le2\eps\}$, and $g_s<\frac{\eps^2}2$ for $\rho=\frac\eps2$, $g_s>\frac{\eps^2}2$ for $\rho=2\eps$.

\emph{The set.} Let $N=P_{\eps/2}\cup\{\frac\eps2\le\rho\le2\eps,\ g_s\le\frac{\eps^2}2\}$. It is closed, and $\partial N=\{g_s=\frac{\eps^2}2\}\subset\{\frac\eps2<\rho<2\eps\}$ is smooth with the shape operator $\Hess g_s/|\nabla g_s|$, restricted to the tangent planes. The bounds of $B$ and of its derivatives follow. $N$ is locally convex. It is connected, because $g_s$ decreases on the shortest segment from a point of $N\setminus P_{\eps/2}$ to $P_{\eps/2}$. By the theorem of Tietze and Nakajima it is convex.
\end{proof}
Let $R_j\to\infty$, $\eps_j\to0$, and let $N_j$ be the set of Lemma~\ref{r:lem:smooth} for $P=K_{(R_j)}$ and $\eps_j$. Then $\bi N_j=X_0$, $N_j\subset\{d(\cdot,H)\le R_j+2\}$ and $\overline N_j\to\overline{K_0}$. For fixed $j$ the set $N_j$ has bounded geometry and hull type in the sense of Paper B. The bounds depend on $j$, and they are used only in Step~2, for fixed $j$. Let $\cG_j\colon\partial N_j\to U_0$ be the normal map, a quasiconformal diffeomorphism, so $r_{N_j}=\cG_j^{-1}$.

\subsection*{Step 2: a tame metric over the new domain}
Here $j$ is fixed and constants depend on $j$. Let $m_0=(\cG_j)_*g_{\partial N_j}$, a smooth Riemannian metric on $U_0$, and let $m=(ai)_*m_0$ on $aW'$, $a\in G$. By Lemma~\ref{r:lem:pingpong} the open sets $aW'$ are disjoint for different $a\in G$, and their union is $\Sph\setminus L'$. So this defines a smooth metric on $\Sph\setminus L'$, and every $b\in G$ is an isometry of it. Its conformal structure has a bounded dilatation with respect to $\Sph$, because $i$ is conformal and the elements of $G$ are conformal or anticonformal. Let $p$ be a quasiconformal homeomorphism of $\Sph$ with the coefficient of this structure on $\Sph\setminus L'$ and $0$ on $L'$, and let $V=p(\Sph\setminus L')$. Then $h=p_*m$ is a smooth conformal metric on $V$.

\emph{The maps $b_p=p\,b\,p^{-1}$, $b\in G$.} With a reflection $c$ and $c_b$ as in the proof of Lemma~\ref{r:lem:solve}, $c_bpb$ and $p$ have the same coefficient almost everywhere: on $\Sph\setminus L'$ since $b$ preserves $m$, on $L'$ since $bL'=L'$ and $b$ preserves null sets. So $b_p$ is a M\"obius or anti-M\"obius map, as $b$ is, with $b_p(V)=V$, and it is an isometry of $h$.

\begin{lemma}\label{r:lem:koebe}
Let $f\colon\Omega\to\Omega'$ be a conformal homeomorphism of domains in $\Sph$ whose complements have at least two points. Then $\frac18t_\Omega\le f^*t_{\Omega'}\le8t_\Omega$.
\end{lemma}
\begin{proof}
We choose coordinates with $\infty\notin\Omega$, $\infty\notin\Omega'$, and let $\delta,\delta'$ be the Euclidean distances from the finite parts of the complements. By \cite[(T2)]{TomE} $|dz|/\delta\le t_\Omega$. Since the disc of radius $\delta(z)$ around $z$ belongs to $\Omega$, $t_\Omega\le2|dz|/\delta$. The same holds for $\Omega'$. By the theorem of Koebe on this disc $\delta'(f(z))\ge\frac14|f'(z)|\delta(z)$. So $f^*t_{\Omega'}\le2|f'||dz|/\delta'\le8|dz|/\delta\le8t_\Omega$. The other inequality is that for $f^{-1}$.
\end{proof}

\emph{$h$ is tame.} The curvature of $h$ is $-1+\det B\ge-1+b_0^2$, and it is bounded with all its covariant derivatives. It remains to compare $h$ with $t_V$. The maps $b_p$ are isometries of $h$ and of $t_V$ and permute the components $p(bW')$ of $V$, so it suffices to consider $V_1=p(W')$, where $t_V=t_{V_1}$. Let $p_0$ be a quasiconformal homeomorphism of $\Sph$ for which $p_0\cG_j$ is conformal, and $h_0=(p_0)_*m_0$ on $\Omega_0=p_0(U_0)$. By \cite[Thm.~1.5]{TomB} $h_0$ is tame, since $N_j$ has bounded geometry and hull type; in particular $h_0$ is comparable to $t_{\Omega_0}$. The map $f=p\,i\,p_0^{-1}\colon\Omega_0\to V_1$ is conformal, and $f_*h_0=h$ on $V_1$. By Lemma~\ref{r:lem:koebe} $h$ is comparable to $t_{V_1}$. All conditions of \cite[Def.~1.2]{TomB} are satisfied, including the comparability with $t_V$.

\subsection*{Step 3: realization and invariance}
The set $p(L')\ne\Sph$ is closed and has at least three points. By \cite[Thm.~1.17]{TomB}(b) there are a closed convex set $N_j'$ with interior points and smooth boundary and a homeomorphism $\gamma\colon\bd N_j'\to\Sph$ that maps $\partial N_j'$ isometrically onto $(V,h)$, such that $\widehat w=\widehat\cG_{N_j'}\gamma^{-1}$ is quasiconformal and preserves the orientation, and $\mu_{\widehat w}=0$ almost everywhere on $p(L')$. Here $\widehat\cG_{N_j'}$ is the normal map, extended by the identity on $\bi N_j'$. Let $F_j=\widehat wp$. This is a quasiconformal homeomorphism of $\Sph$ with $F_j(L')=\bi N_j'$ that is conformal on $L'$. For $a\in G$ let
\[
J_j^a=\gamma^{-1}p\,a\,i\,\cG_j\colon\partial N_j\to\partial N_j',\qquad\text{so that}\quad\cG_{N_j'}J^a_j=F_j\,a\,i\,\cG_j .
\]
The maps $J_j^a$ are isometries onto the components of $\partial N_j'$, and $J_j:=J_j^1$ preserves the orientation.

\emph{Invariance.} Let $b\in G$, let $R=\id$ if $b$ preserves the orientation, and let $R$ be a reflection of $\HH^3$ otherwise. We compare the realizations $(N_j',\gamma)$ and $(R(N_j'),\gamma_1)$, $\gamma_1=b_p\gamma R^{-1}$, of $(V,h)$. For the second one $\widehat w_1=\widehat\cG_{R(N_j')}\gamma_1^{-1}=R\,\widehat w\,b_p^{-1}$. This map is quasiconformal and preserves the orientation, and $\mu_{\widehat w_1}=0$ almost everywhere on $p(L')$, because $b_p^{-1}$ is conformal or anticonformal and preserves $p(L')$ and null sets. The metric $h$ is tame. So \cite[Prop.~13.1]{TomB} gives an isometry $A$ of $\HH^3$ with $A(N_j')=R(N_j')$, $\gamma_1A=\gamma$ and $\widehat w_1=A\widehat w$. Let $b_j=A^{-1}R$. Then $\widehat w\,b_p\,\widehat w^{-1}=b_j$ and $\gamma b_j=\gamma_1R=b_p\gamma$, hence
\begin{equation}\label{r:eq:inv}
F_j\,b\,F_j^{-1}=b_j,\qquad b_j(N_j')=N_j',\qquad J_j^{ba}=b_jJ_j^a .
\end{equation}
By the first equation $b\mapsto b_j$ is a homomorphism.

\subsection*{Step 4: universal dilatation}
Let $\Sigma_j=J_j(\partial N_j)$, and let $P_j$ be the set of Lemma~\ref{r:lem:fill} for $N_j'$ and $\Sigma_j$. Then $U_{P_j}=\cG_{N'_j}(\Sigma_j)=F_j(W')$. The sets $N_j$ and $P_j$ have interior points and connected boundaries that are not compact, and $J_j\colon\partial N_j\to\partial P_j$ is an orientation-preserving isometry. By~\eqref{r:eq:phi} there is a $q_0$-quasiconformal homeomorphism $\phi_j\colon U_0\to F_j(W')$ that is $C_0$-close to $J_j$, with universal constants (see Remark~\ref{r:rem:far}). Since $J_jr_{N_j}=\cG_{N_j'}^{-1}F_ji=r_{P_j}F_ji$, we have
\[
d_{\partial P_j}\bigl(r_{P_j}(\phi_j(z)),r_{P_j}(F_ji(z))\bigr)\le C_0\qquad(z\in U_0) .
\]
By Lemma~\ref{r:lem:paths}(a) $\phi_j(z)$ and $F_ji(z)$ are joined in $F_j(W')$ by a curve whose $t$-length is at most a universal constant. We define
\[
w_j=b_j\,\phi_j\,i^{-1}\,b^{-1}\ \text{ on }bW',\ b\in G,\qquad w_j=F_j\ \text{ on }L' .
\]
On $\Sph\setminus L'$ this is a homeomorphism onto $F_j(\Sph\setminus L')$ that is $q_0$-quasiconformal on each component and preserves the orientation. By~\eqref{r:eq:inv} $w_j(z)$ and $F_j(z)$ are joined in $F_j(\Sph\setminus L')$ by a curve of universally bounded $t$-length for all $z\in\Sph\setminus L'$. By \cite[Lemma~4.1]{TomE} $w_j$ is a quasiconformal homeomorphism of $\Sph$, and by \cite[Lemma~4.3]{TomE} its coefficient on $L'$ is that of $F_j$, that is $0$ almost everywhere. So $w_j$ is $q_0$-quasiconformal, and by~\eqref{r:eq:inv}
\begin{equation}\label{r:eq:wj}
w_j\,b=b_j\,w_j\quad(b\in G),\qquad w_ji=\phi_j\ \text{ on }U_0,\qquad w_j(X')=\bi P_j .
\end{equation}

\subsection*{Step 5: normalization}
All statements in Steps~3 and~4 remain true if $N_j'$ is replaced by its image under an orientation-preserving isometry. As in the proof of Proposition~\ref{r:prop:model} there are $z_1,z_2,z_3\in U_0$ such that the points $r_{K_0}(z_l)$ have mutual distances at least $2C_0+3$ in $\partial K_0$. By \cite[Lemma~3.9]{TomE} the distances of $r_{N_j}(z_l)$, $l=1,2,3$, in $\partial N_j$ converge to these numbers. We normalize by $J_j(r_{N_j}(z_1))=o$. As $J_j$ is an isometry, the points $r_{P_j}(\phi_j(z_l))$ are bounded in $\HH^3$, uniformly in $j$, and have mutual path distances at least $1$ for large $j$. By Lemma~\ref{r:lem:paths}(b) the points $w_j(i(z_l))=\phi_j(z_l)$ have mutual $c_o$-distances at least $d>0$, where $d$ does not depend on $j$. So a subsequence of $w_j$ converges uniformly to a $q_0$-quasiconformal homeomorphism $w$ of $\Sph$ by \cite[(Q2)]{TomE}, and $w$ is conformal on $L'$ by \cite[Lemma~4.4]{TomE}. Note that this step uses no bound of the distance of $P_j$ from the hull of its ideal boundary.

\subsection*{Step 6: the limit}
\emph{The map $w$.} For $D\in\cD(X')$ and $b=r_D$ the maps $b_j=w_jbw_j^{-1}$ converge uniformly to the homeomorphism $wbw^{-1}$. A homeomorphism that is a uniform limit of anti-M\"obius maps is anti-M\"obius. By Lemma~\ref{r:lem:fix} $w(D)$ is a closed round disc and $w\,r_D\,w^{-1}=r_{w(D)}$. So~\ref{r:A1} holds, and $Y=w(X')$ is of circle type.

\emph{The set $K'$.} Since $o\in\partial P_j$, for a subsequence $\overline P_j\to\overline{K'}$ with a closed convex set $K'\ne\HH^3$, $o\in K'$. By \cite[Lemma~3.10]{TomE}(b), applied to $N_j\to K_0$ and the points $r_{N_j}(z_1)$, the path discs of radius one around $o$ in $\partial P_j$ have areas that are bounded from below. If $K'$ had dimension less than two, the area of $\partial P_j\cap B(o,1)$ would tend to $0$. So $K'\in\cC$.

\emph{$\bi K'=Y$.} For $x\in X'$ we have $w_j(x)\in\bi P_j$ and $w_j(x)\to w(x)$, so $w(x)\in\bi K'$. Let $z\in U_0$. The path distance of $r_{P_j}(\phi_j(z))$ from $o=J_jr_{N_j}(z_1)$ is at most $C_0+d_{\partial N_j}(r_{N_j}(z),r_{N_j}(z_1))$, which is bounded. So the points $x_{P_j}(\phi_j(z))$ are bounded, and by \cite[Lemma~3.9]{TomE} the limit points of $\phi_j(z)=w_j(i(z))$ do not belong to $\bi K'$. Hence $w(W')\cap\bi K'=\emptyset$. Since $\Sph=w(W')\cup w(X')$, we get $\bi K'=w(X')=Y$ and $U_{K'}=w(W')$, which is connected. Hence $\partial K'=r_{K'}(U_{K'})$ is connected.

\emph{The isometry.} Lemma~\ref{r:lem:limit} applies to $J_j\colon\partial N_j\to\partial P_j$, $\overline N_j\to\overline{K_0}$, $\overline P_j\to\overline{K'}$ and the points $r_{N_j}(z_1)$. We obtain an orientation-preserving isometry $J_\infty$ from $\partial K_0$ onto $\partial K'$. Let $J=J_\infty I_0$. This is~\ref{r:A2}. For $z\in U_0$ we have $\phi_j(z)\to w\,i(z)\in U_{K'}$, so $r_{P_j}(\phi_j(z))\to r_{K'}(w\,i(z))$, and $J_jr_{N_j}(z)\to J_\infty r_{K_0}(z)=Jr_0(z)$. By \cite[Lemma~3.9]{TomE} the path distances converge, and~\ref{r:A3} holds with $C=C_0$. This proves Theorem~\ref{r:thm:R}. The sets $K_0$ and $K'$ may be flat, and $X'$ may be a disc.\qed

\section{The bijection and the criterion}\label{r:sec:bij}
Let $S$ be as in Theorem~\ref{r:thm:B}, with a fixed realization $(K_0,I_0)$.
\begin{proposition}\label{r:prop:exi}
For every pair $(K',J)$, $K'\in\cC$ of circle type, $J\colon S\to\partial K'$ an orientation-preserving isometry, there are a conformal homeomorphism $i$ from $(S,c^*)$ onto a circle domain and a map $w$ such that $(w,K',J)$ is adapted to $i$.
\end{proposition}
\begin{proof}
Let $\phi\colon U_{K_0}\to U_{K'}$ be the map of Proposition~\ref{r:prop:model} for $JI_0^{-1}$, and let $v$ be the map of Lemma~\ref{r:lem:solve} for $\bi K'$ and the coefficient of $\phi^{-1}$ on $U_{K'}$. Then $i=v\phi$ is conformal onto the circle domain $v(U_{K'})$, and $w=v^{-1}$ satisfies~\ref{r:A1} for $X'=v(\bi K')$ by~\eqref{r:eq:comp}. As $wi=\phi$ is $C_0$-close to $JI_0^{-1}$,~\ref{r:A3} holds.
\end{proof}

\begin{proposition}\label{r:prop:cmp}
Let $(w_k,K_k,J_k)$ be adapted to $i_k\colon(S,c^*)\to U_{X_k}$, $k=1,2$, and let $J_2=AJ_1$ with an isometry $A$ of\/ $\HH^3$, $A(K_1)=K_2$. Then $i_2i_1^{-1}$ is the restriction of a M\"obius map.
\end{proposition}
\begin{proof}
$J_1$ and $J_2$ preserve the orientation, so $A$ is a M\"obius map on $\Sph$ by~\eqref{r:eq:orient}. Let $m=i_2i_1^{-1}\colon U_{X_1}\to U_{X_2}$. If $X_1$ has at most two points, $m$ extends to a M\"obius map. Let $X_1$ have at least three points; the same holds for $X_2$, and for $L_1=L_{X_1}$ as in Section~\ref{r:sec:real}. Let $Y_2=\bi K_2=A(\bi K_1)$ and $L_2=L_{X_2}$.

Let $z=i_1(\zeta)\in U_{X_1}$. By~\ref{r:A3} for $k=1$, transported by $A$, and for $k=2$, the points $r_{K_2}(Aw_1(z))$ and $r_{K_2}(w_2m(z))$ have bounded path distance from $AJ_1r_0(\zeta)=J_2r_0(\zeta)$. By Lemma~\ref{r:lem:paths}(a) $Aw_1(z)$ and $w_2m(z)$ are joined in $U_{Y_2}$ by a curve of $t$-length at most $C'$, where $C'$ does not depend on $z$.

For $a\in G_{X_1}$ let $a^\flat=(Aw_1)a(Aw_1)^{-1}\in G_{Y_2}$ and $a^\sharp=w_2^{-1}a^\flat w_2\in G_{X_2}$. These maps all preserve or all reverse the orientation. Let $\omega=Aw_1$ on $L_1$ and $\omega=a^\flat w_2\,m\,a^{-1}$ on $aU_{X_1}$. On $aU_{X_1}$ this is a quasiconformal homeomorphism onto $a^\flat U_{Y_2}=Aw_1(aU_{X_1})$, with a dilatation at most that of $w_2$. Since $Aw_1a=a^\flat Aw_1$, the points $Aw_1(z)$ and $\omega(z)$ are joined by curves of $t$-length at most $C'$ for all $z\in\Sph\setminus L_1$. By \cite[Lemma~4.1]{TomE} $\omega$ is a quasiconformal homeomorphism of $\Sph$, and by \cite[Lemma~4.3]{TomE} it is conformal on $L_1$.

Let $M=w_2^{-1}\omega$. On $aU_{X_1}$ we have $M=a^\sharp\,m\,a^{-1}$, which is conformal, and $M=m$ on $U_{X_1}$. Further $\omega(L_1)=L_{Y_2}=w_2(L_2)$, and $w_2^{-1}$ is conformal on this set. So $M$ is conformal almost everywhere, and it is a M\"obius map. We remark that homotopy classes do not enter, since~\ref{r:A3} is a bound in the path metric and $M$ is equal to $m$ on $U_{X_1}$ by construction.
\end{proof}

\begin{proposition}\label{r:prop:inj}
Let $(w_k,K_k,J_k)$, $k=1,2$, be adapted to the same $i\colon(S,c^*)\to U_{X'}$. Then $J_2J_1^{-1}\colon\partial K_1\to\partial K_2$ is induced by an isometry of\/ $\HH^3$.
\end{proposition}
\begin{proof}
Let $I=J_2J_1^{-1}$. If one of the sets is flat or a closed half-space, its circle domain is rigid, by~\eqref{r:eq:flat} or~\cite{HS93}, and Theorem~\ref{r:thm:A} applies to $I$ or $I^{-1}$. Otherwise let $F=w_2w_1^{-1}$. By~\eqref{r:eq:comp} $F$ is $\bi K_1$-admissible, and $F(\bi K_1)=\bi K_2$. Let $z\in U_{K_1}$, $z=w_1i(\zeta)$ and $p=J_1r_0(\zeta)$. By~\ref{r:A3} $r_{K_1}(z)$ has bounded path distance from $p$, so $Ir_{K_1}(z)$ has bounded path distance from $I(p)=J_2r_0(\zeta)$, and so has $r_{K_2}(F(z))=r_{K_2}(w_2i(\zeta))$. Hence $F|_{U_{K_1}}$ is $C$-close to $I$ for some $C$. By Lemma~\ref{r:lem:norm} $d(W_F,I)$ is bounded on $\partial K_1$, and Proposition~\ref{r:prop:ind} gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:B}]
By Proposition~\ref{r:prop:exi} each pair $(K',J)$ has an $i$. If $(K_2,J_2)=(A(K_1),AJ_1)$ and $(w_k,K_k,J_k)$ is adapted to $i_k$, then $i_2i_1^{-1}$ is M\"obius by Proposition~\ref{r:prop:cmp}, also for $A=\id$. So the map $\mathcal R(S)\to\mathcal S(S)$ is well defined. It is onto by Theorem~\ref{r:thm:R}. Let $(K_1,J_1)$, $(K_2,J_2)$ have the same image. If $(w,K',J)$ is adapted to $i$ and $M$ is a M\"obius map, $(wM^{-1},K',J)$ is adapted to $Mi$. Hence we may assume that both triples are adapted to the same $i$. By Proposition~\ref{r:prop:inj} $J_2=AJ_1$ with an isometry $A$, $A(K_1)=K_2$, which preserves the orientation by~\eqref{r:eq:orient}. The classes are equal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:C}]
(ii) implies (i) by Theorem~\ref{r:thm:A}. Let $U_K=U_X$ be not rigid. Then $X\ne\emptyset$ by~\cite{HS93}, and $S=\partial K$ is not compact. We take the realization $K_0=K$, $I_0=\id$, so $(S,c^*)=U_X$, and $(\id,K,\id)$ is adapted to $\id\colon U_X\to U_X$. Let $i\colon U_X\to U_{X'}$ be conformal onto a circle domain and not M\"obius. Theorem~\ref{r:thm:R} gives a triple $(w,K',J)$ adapted to $i$, and $J\colon\partial K\to\partial K'$ is an isometry onto the boundary of a set of circle type. If $J$ were induced by $A$, Proposition~\ref{r:prop:cmp} with $J_1=\id$, $J_2=J$ would show that $i$ is M\"obius. So (i) is false.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:exist}]
If $(S,c^*)$ is conformal to a circle domain, Theorem~\ref{r:thm:R} gives $K'$. Conversely let $S$ be isometric to $\partial K'$. After a reflection of $K'$ the isometry preserves the orientation, and Proposition~\ref{r:prop:exi} gives a conformal homeomorphism of $(S,c^*)$ onto a circle domain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:countable}]
If $S$ is compact, it is a sphere. $K$ exists by Theorem~\ref{r:thm:alex}, its ideal boundary is empty, and the uniqueness is Theorem~\ref{r:thm:A}. Let $S$ be not compact, and let $(K_0,I_0)$ be a realization. By Corollary~\ref{r:cor:ends} the components of $\bi K_0$ correspond to the ends of $S$. So the complement of the domain $(S,c^*)=U_{K_0}$ has countably many components. By the theorem of He and Schramm~\cite{HS93} it is conformal to a circle domain, and Theorem~\ref{r:thm:exist} gives $K$. If $K'$ is another such set, $\bi K$ has countably many components by Corollary~\ref{r:cor:ends}, so $U_K$ is rigid by~\cite{HS93}, and every isometry $\partial K\to\partial K'$ is induced by Theorem~\ref{r:thm:A}. The last claim is the case $K'=K$.
\end{proof}

\begin{remark}[curvature $-1$]\label{r:rem:hyp}
Let $S$ be a complete planar hyperbolic surface. By Lemma~\ref{r:lem:hyphull} every $K\in\cC$ with $\partial K$ isometric to $S$ is the hull of its ideal boundary, so the theorems are statements on $\partial\hull(X)$, $X$ of circle type. Let $g^*$ be the metric \cite[(34.1)]{TomE} on $S$, which is $h$ outside thin necks and is determined by $h$. For $K_0=\hull(X_0)$ \cite[Thm.~34.1]{TomE} gives a quasiconformal homeomorphism with a universal dilatation from $S_1(K_0)$ onto $(S,g^*)$. With $\cG^1_{K_0}$ and the argument of Proposition~\ref{r:prop:indep}(b) it follows that $(S,c^*)$ is conformal to a circle domain if and only if $(S,g^*)$ is. In this case $c^*$ can be replaced by the explicit structure of $g^*$. Luo and Wu~\cite[Theorem~1.1]{LW24} proved that the conjecture of Koebe is equivalent to the statement that every such $S$ is isometric to $\partial\hull(X)$ with $X$ of circle type, and that a circle domain with its hyperbolic metric is realized in this way. Theorem~\ref{r:thm:exist} gives again that the conjecture of Koebe implies the realization, and Theorem~\ref{r:thm:B} describes all realizations.
\end{remark}

\section{Sets without a marking}\label{r:sec:unmarked}
\begin{lemma}\label{r:lem:isom}
Let $S$ be a complete planar surface of curvature at least $-1$ with at least three ends. Then the group of all isometries of $S$ is countable.
\end{lemma}
\begin{proof}
$S$ carries a conformal structure given by isothermal coordinates, and isometries of $S$ are conformal or anticonformal for it~\cite[Thm.~7.3.1]{Res93}. The fundamental group of $S$ is free and not cyclic, so the universal covering is the disc, and all isometries of $S$ are isometries of the complete hyperbolic metric of this conformal structure. By \cite[Lemma~2.2]{TomE}, where the group of deck transformations may contain parabolic elements, the group of these isometries is countable.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:unmarked}]
Let $S=\partial K$, $K_0=K$, $I_0=\id$, so $(S,c^*)=U_X$. In both cases $X$ has uncountably many components: in the first case since the circles $\partial D$ are countably many null sets, in the second one since countable closed sets are removable. By Corollary~\ref{r:cor:ends} and Lemma~\ref{r:lem:isom} the group of the isometries of $S$ is countable.

\emph{$\mathcal S(S)$ is uncountable.} (a) Let $\area(\fr X)>0$, and let $\mathsf Q=\fr X\setminus\bigcup\partial D$, a Borel set with the same area. As in Lemma~\ref{r:lem:pingpong} the sets $a\mathsf Q$, $a\in G_X$, are pairwise disjoint, because $\mathsf Q$ does not meet any $D\in\cD(X)$. Let $\infty\in U_X$. For $s\in(0,\frac12)$ let $u_s(z)=z+s\bar z$. Let $\mu_s$ be the coefficient of $c_au_sa^{-1}$ on $a\mathsf Q$, $a\in G_X$, and $\mu_s=0$ elsewhere, and let $f_s$ be a quasiconformal homeomorphism of $\Sph$ with the coefficient $\mu_s$. As in the proof of Lemma~\ref{r:lem:solve} $c\,f_s\,r_D$ has the same coefficient for $D\in\cD(X)$, so $f_sr_Df_s^{-1}$ is anti-M\"obius. By Lemma~\ref{r:lem:fix} $f_s(X)$ is of circle type. As $f_s$ is conformal on $U_X$, $i_s=f_s|_{U_X}$ is a conformal map onto a circle domain. If $i_s=Mi_{s'}$ with a M\"obius map $M$, then $f_s=Mf_{s'}$ on $\overline{U_X}\supset\mathsf Q$. By \cite[Lemma~4.3]{TomE} the coefficients agree almost everywhere on $\mathsf Q$, so $s=s'$.

(b) Let $X$ be totally disconnected and not removable. If $\area(X)>0$, this is~(a). Otherwise there are by \cite[Lemma~37.2]{TomE} uncountably many homeomorphisms $f_\iota$ of $\Sph$, conformal on $U_X$, for which $f_\iota f_{\iota'}^{-1}$ is not quasiconformal for $\iota\ne\iota'$. The sets $f_\iota(X)$ are totally disconnected, so $f_\iota|_{U_X}$ is a conformal map onto a circle domain. Since $U_X$ is dense, the classes in $\mathcal S(S)$ are different.

\emph{Conclusion.} For each class in $\mathcal S(S)$ let $i_\iota$ be a representative and $(w_\iota,K_\iota,J_\iota)$ a triple as in Theorem~\ref{r:thm:R}. Fix $\iota'$. If $A(K_\iota)=K_{\iota'}$ with an isometry $A$ of $\HH^3$, then $\sigma=J_{\iota'}^{-1}AJ_\iota$ is an isometry of $S$. If $\iota_1,\iota_2$ with $A_1,A_2$ give the same $\sigma$, then $J_{\iota_2}=A_2^{-1}A_1J_{\iota_1}$, and $\iota_1=\iota_2$ by Proposition~\ref{r:prop:cmp}. So $K_{\iota'}$ is related to $K_\iota$ for at most countably many $\iota$, and there are uncountably many classes of sets $K_\iota$. If $K=\hull(X)$, these sets are hulls by Lemma~\ref{r:lem:hyphull}, since $\partial\hull(X)$ is hyperbolic by \cite[Lemma~3.11]{TomE}.
\end{proof}

\section{Jordan curves: gluing maps and conformal weldings}\label{jw:sec:jordan}

In this section we prove Theorem~\ref{jw:thm:main}. We use the notation of Section~\ref{jw:sec:intro}. The injectivity of $\kappa$ in part~(b) follows from Theorem~\ref{u:thm:main} (Lemma~\ref{jw:lem:key}), and the existence from a theorem of~\cite{TomE}.

\subsection{A lemma of Rickman}
The following lemma is due to Rickman, see~\cite[Lemma~2]{DH85}. We include a short proof.

\begin{lemma}\label{jw:lem:rickman}
Let $V\subset\C$ be open, $E\subset V$ relatively closed, $G\colon V\to\C$ a qc embedding and $\phi\colon V\to\C$ a homeomorphism onto an open set that is qc on $V\setminus E$, with $\phi=G$ on $E$. Then $\phi$ is qc, and $D\phi=DG$ almost everywhere on $E$.
\end{lemma}
\begin{proof}
Let $\psi=\phi G^{-1}$ on $V'=G(V)$ and $F=G(E)$. Then $\psi$ is a homeomorphism onto $\phi(V)$, $\psi=\id$ on $F$, and $\psi$ is $q$-qc on $V'\setminus F$ for some $q$. Let $u=\psi-\id$, a continuous function that vanishes on $F$. Let $B\subset V'$ be open with compact closure in $V'$. On $B\setminus F$ we have $|D\psi|^2\le q\det D\psi$ almost everywhere, so $\int_{B\setminus F}|D\psi|^2\le q\area(\psi(B))<\infty$, and $u\in W^{1,2}(B\setminus F)$ with finite norm. For $\eps>0$ let $T_\eps(\zeta)=(1-\eps/|\zeta|)_+\,\zeta$. This map is $1$-Lipschitz, so $u_\eps=T_\eps\circ u$ belongs to $W^{1,2}(B\setminus F)$ with $|Du_\eps|\le|Du|$; it vanishes on the open neighbourhood $\{|u|<\eps\}$ of $F$, hence $u_\eps\in W^{1,2}(B)$ and $Du_\eps=0$ almost everywhere on $F$. As $\eps\to0$, $u_\eps\to u$ uniformly and $Du_\eps$ is bounded in $L^2(B)$. A weak limit shows $u\in W^{1,2}(B)$, and $Du=0$ almost everywhere on $F$, since $\int_F Du\cdot\chi=\lim\int_F Du_\eps\cdot\chi=0$ for $\chi\in L^2(B)$. Hence $\psi\in W^{1,2}_{\mathrm{loc}}(V')$, $D\psi=I$ almost everywhere on $F$, and $|\bar\partial\psi|\le\frac{q-1}{q+1}|\partial\psi|$ almost everywhere on $V'$. By the analytic definition $\psi$ is qc, and so is $\phi=\psi G$. Since $G$ is qc, $G^{-1}$ maps null sets to null sets \cite[(Q8)]{TomE}, and $D\phi=D\psi(G)\,DG=DG$ almost everywhere on $E$.
\end{proof}

\begin{corollary}\label{jw:cor:twin}
Let $Z\subset\Sph$ be closed, $H$ a qc homeomorphism of\/ $\Sph$ that is conformal on $Z$, and $\widetilde H$ a homeomorphism of\/ $\Sph$ that is conformal on $\Sph\setminus Z$ and equal to $H$ on $Z$. Then $\widetilde H$ is a M\"obius transformation.
\end{corollary}
\begin{proof}
Quasiconformality is a local property. For $x\in Z$ take M\"obius coordinates in which $x$ and $H(x)=\widetilde H(x)$ are finite, and a small neighbourhood $V$ of $x$. By Lemma~\ref{jw:lem:rickman} $\widetilde H$ is qc and $\mu_{\widetilde H}=\mu_H=0$ almost everywhere on $Z$. It is conformal on $\Sph\setminus Z$, so $\mu_{\widetilde H}=0$ almost everywhere, and $\widetilde H$ is a M\"obius transformation~\cite[(Q1)]{TomE}.
\end{proof}
If $Z$ is removable, this is the definition. Without the condition $\widetilde H=H$ on $Z$ the conclusion fails for every closed set that is not removable.

\subsection{Corrected welding curves}
Let $Y$ be an oriented Jordan curve, $N=\hull(Y)$, and $S=\partial N$ with its path metric $h$, oriented as in~\cite[Sec.~3.1]{TomE}: $\widehat r_N$ has degree~$1$, and $S_1(N)$ is oriented by $\cG^1_N$. This convention is the same for all convex sets. The surface $(S,h)$ consists of two hyperbolic planes, so it has no necks and $g^*=h$ \cite[(34.1)]{TomE}, and $(S,h,N,\id)$ is admissible \cite[Sec.~34.1]{TomE}. Let $e\colon S_1(N)\to S$ be a homeomorphism as in~\cite[Thm.~34.1]{TomE}, and let
\[
e_Y=e\,x_N\colon\Sph\setminus Y\to S .
\]
Since $\pi_N$ is $1$-Lipschitz and $e^{-1}(y)$ is joined to $\pi_N^{-1}(y)$ by a curve of length at most $C_1$, we have $d_S(e_Y(z),r_N(z))\le C_1$ for $z\in\Sph\setminus Y$. So $e_Y(\Omega^\pm)=\partial^\pm N$, and by~\cite[Lemma~4.2]{TomE} the map $\widehat e_Y$ that is $e_Y$ on $\Sph\setminus Y$ and the identity on $Y$ is a homeomorphism of\/ $\Sph$ onto $\bd N$. The map $e_Y$ preserves the orientation and is $q_4$-qc for the conformal structure of $h$, with $q_4=2q_1$ universal: $e$ is $q_1$-qc by~\cite[Thm.~34.1]{TomE}, and $\cG^1_N$ is $2$-qc, since its differential is $\id+B_1$ with $\tanh1\le B_1\le\coth1$ \cite[Lemma~3.5(a)]{TomE}. The isometry $\iota^+$ preserves and $\iota^-$ reverses the orientation, because $\theta^\pm$ preserve the orientations of $\partial\Delta$ and $Y$, and $Y$ is oriented as the boundary of $\Omega^+$ and against the boundary orientation of $\Omega^-$.

Let $c(\zeta)=\bar\zeta$. Let $\mu_Y$ be the Beltrami coefficient on $\Sph$ that is that of $(\iota^+)^{-1}e_Y$ on $\Omega^+$, that of $c\,(\iota^-)^{-1}e_Y$ on $\Omega^-$, and $0$ on $Y$. Then $\norm{\mu_Y}_\infty\le\frac{q_4-1}{q_4+1}$. A qc homeomorphism $p$ of\/ $\Sph$ with $\mu_p=\mu_Y$ \cite[(Q1)]{TomE} is called a \emph{correcting map} of $Y$, and $p(Y)$, oriented by $p$, a \emph{corrected welding curve} of $Y$. Let $P=p\,e_Y^{-1}\colon S\to\Sph\setminus p(Y)$.

\begin{lemma}\label{jw:lem:correct}
Let $p$ be a correcting map of $Y$. Then $p$ is $q_4$-qc and conformal on $Y$, $P$ is an orientation-preserving conformal homeomorphism, and
\begin{equation}\label{jw:eq:close}
d_S\bigl(r_N(z),P^{-1}p(z)\bigr)\le C_1\qquad(z\in\Sph\setminus Y).
\end{equation}
The maps $P\iota^+$ and $P\iota^-$ are conformal and anticonformal maps of $\Delta$ onto the components of $\Sph\setminus p(Y)$ on the left and on the right of $p(Y)$, with the boundary maps $p\,\theta^\pm$. In particular the conformal welding of $p(Y)$ is $\Phi_Y$.
\end{lemma}
\begin{proof}
On $\Omega^+$ the maps $p$ and $(\iota^+)^{-1}e_Y$ have the same coefficient, so $P\iota^+=p\,((\iota^+)^{-1}e_Y)^{-1}$ is conformal; in the same way $P\iota^-c$ is conformal. Hence $P$ is conformal and preserves the orientation. Since $P^{-1}p=e_Y$, \eqref{jw:eq:close} is the bound for $e_Y$. If $\zeta\in\Delta$ tends to $\xi\in\partial\Delta$, then $\iota^\pm(\zeta)\to\theta^\pm(\xi)$ in $\bd N$, and $\widehat e_Y^{-1}\iota^\pm(\zeta)\to\theta^\pm(\xi)$, so $P\iota^\pm(\zeta)\to p\,\theta^\pm(\xi)$. The boundary maps $p\,\theta^\pm$ preserve the orientations, so $P\iota^\pm$ are the maps $R^\pm$ for the oriented curve $p(Y)$, and its welding is $(p\theta^-)^{-1}p\theta^+=\Phi_Y$.
\end{proof}

\subsection{The key lemma}
\begin{lemma}\label{jw:lem:key}
For $k=1,2$ let $Y_k$ be an oriented Jordan curve, $N_k=\hull(Y_k)$, $S_k=\partial N_k$, let $p_k$ be a qc homeomorphism of\/ $\Sph$ that is conformal on $Y_k$, and suppose that $p_1(Y_1)=p_2(Y_2)=C'$ as oriented curves. Let $P_k\colon S_k\to\Sph\setminus C'$ be orientation-preserving conformal homeomorphisms with
\begin{equation}\label{jw:eq:H0}
d_{S_k}\bigl(r_{N_k}(z),P_k^{-1}p_k(z)\bigr)\le C_0\qquad(z\in\Sph\setminus Y_k).
\end{equation}
Then there is an orientation-preserving isometry $A$ of\/ $\HH^3$ with $A(Y_1)=Y_2$, $A=P_2^{-1}P_1$ on $S_1$ and $A=p_2^{-1}p_1$ on $Y_1$.
\end{lemma}
\begin{proof}
Let $F=p_2^{-1}p_1$. It is a qc homeomorphism of\/ $\Sph$ with $F(Y_1)=Y_2$, and it is conformal on $Y_1$, because $p_1$ is conformal on $Y_1$ and $p_2^{-1}$ is conformal on $p_2(Y_2)=p_1(Y_1)$. Let $I=P_2^{-1}P_1\colon S_1\to S_2$. This is a conformal homeomorphism between surfaces that consist of two hyperbolic planes, hence an isometry, and it preserves the orientation. By~\eqref{jw:eq:H0} for $k=1$, applied with the isometry $I$, and for $k=2$ at the point $F(z)$,
\begin{equation}\label{jw:eq:comm}
d_{S_2}\bigl(I\,r_{N_1}(z),\,r_{N_2}F(z)\bigr)\le2C_0\qquad(z\in\Sph\setminus Y_1),
\end{equation}
since $IP_1^{-1}p_1(z)=P_2^{-1}p_2F(z)$. If $z\to\xi\in Y_k$ in $\Sph\setminus Y_k$, then $r_{N_k}(z)\to\xi$ \cite[Lemma~3.3]{TomE}, and by~\eqref{jw:eq:H0} also $P_k^{-1}p_k(z)\to\xi$. So $P_k^{-1}$ extends continuously by $p_k^{-1}$ on $C'$, $P_1$ extends by $p_1$ on $Y_1$, and $I$ extends continuously by $F$ on $Y_1$.

\emph{The bound~\eqref{u:eq:H}.} Let $x\in\partial N_1$. Choose $z\in\Sph\setminus Y_1$ with $r_{N_1}(z)=x$ \cite[Lemma~3.3]{TomE}, let $x_1=x_{N_1}(z)$, so that $d(x_1,x)=1$, and $y=r_{N_2}F(z)$. We have $\hull(Y_2)\in\mathcal N_0(Y_2)$ in the notation of~\cite{TomE}. By~\cite[Lemma~9.5]{TomE}, applied to $w=F$ with $C=0$, the map $F$ is $d$-normalized at $(x_1,y)$ with $d$ depending only on the dilatation of $F$, and by~\cite[Lemma~25.3(b)]{TomE} $d(W_F(x_1),y)\le C$. As $W_F$ is a quasi-isometry with constants that depend only on the dilatation \cite[(T4)]{TomE}, and by~\eqref{jw:eq:comm},
\[
d(W_F(x),I(x))\le d(W_F(x),W_F(x_1))+d(W_F(x_1),y)+d(y,I(x))\le C+2C_0 .
\]

\emph{Conclusion.} If neither $Y_1$ nor $Y_2$ is a round circle, both hulls have interior points and $Y_1$ has none, and Theorem~\ref{u:thm:main} gives an isometry $A$ of\/ $\HH^3$ with $A(N_1)=N_2$ and $A=I$ on $S_1$. If one of them is a round circle, its hull is flat, and Theorem~\ref{u:thm:null} applies, since Jordan curves contain no disc. In both cases $A=F$ on $Y_1$, as $I$ extends by $F$, so $A(Y_1)=Y_2$. The points $r_{N_k}(z)$ and $P_k^{-1}p_k(z)$ lie in the same component of $S_k$ by~\eqref{jw:eq:H0}, so $P_k$ maps $\partial^+N_k$ onto the left side of $C'$. Since $A$ therefore maps $\partial^+N_1=r_{N_1}(\Omega_1^+)$ onto $\partial^+N_2$ and $A\,r_{N_1}=r_{N_2}A$, it maps the left side of $Y_1$ onto the left side of $Y_2$, so $A$ preserves the orientation of\/ $\HH^3$ and of the curves.
\end{proof}

\subsection{Proof of Theorem~\ref{jw:thm:main}}
\emph{(a), gluing implies welding.} This is the last statement of Lemma~\ref{jw:lem:correct}.

\emph{(a), welding implies gluing.} Let $C'$ be an oriented Jordan curve with $\varphi_{C'}=f$, with maps $R'^\pm$ onto its sides. Let $X$ be any oriented Jordan curve, with isometries $\iota_X^\pm$ onto $\partial^\pm\hull(X)$ as above, and let $\psi=R'^\pm(\iota_X^\pm)^{-1}$ on $\partial^\pm\hull(X)$. This is an orientation-preserving conformal homeomorphism from $(\partial\hull(X),g^*)$ onto $\Sph\setminus C'$. By~\cite[Thm.~35.1]{TomE} there are a $q_2$-qc homeomorphism $w$ of\/ $\Sph$ with $\mu_w=0$ almost everywhere on $C'$ and an isometry $J$ from $\partial\hull(X)$ onto $\partial\hull(Y)$, $Y=w(C')$, with
\begin{equation}\label{jw:eq:real}
d_{\partial\hull(Y)}\bigl(J(y),\,r_{\hull(Y)}(w\psi(y))\bigr)\le C_1\qquad(y\in\partial\hull(X)) ,
\end{equation}
because $\pi_{\hull(Y)}$ is $1$-Lipschitz. Let $Y$ be oriented by $w$. The map $r_{\hull(Y)}w\psi$ maps $\partial^\pm\hull(X)$ onto $\partial^\pm\hull(Y)$, and by~\eqref{jw:eq:real} $J$ does the same. Let $\iota_Y^\pm=J\iota_X^\pm$. If $\zeta\to\xi\in\partial\Delta$, then $w\psi\iota_X^\pm(\zeta)=wR'^\pm(\zeta)\to wR'^\pm(\xi)$, and by~\eqref{jw:eq:real} $\iota_Y^\pm(\zeta)$ has the same limit. So $\theta_Y^\pm=wR'^\pm$ on $\partial\Delta$. These maps preserve the orientations, so $J$ preserves the orientation, and $\Phi_Y=(wR'^-)^{-1}wR'^+=f$.

\emph{(b), the map $\kappa$.} For $[Y]\in\mathcal Y(f)$ let $\kappa([Y])$ be the class of $p(Y)$, where $p$ is a correcting map of $Y$. By Lemma~\ref{jw:lem:correct} it lies in $\mathcal W(f)$, and $p$ is $q_4$-qc and conformal on $Y$, so $q_3=q_4$. Let $(\tilde p,\widetilde P)$ be any pair as in~(b). Since $r_N(z)\to\xi$ if $z\to\xi\in Y$ \cite[Lemma~3.3]{TomE}, the bound for $d_S(r_N(z),\widetilde P^{-1}\tilde p(z))$ shows that $\widetilde P^{-1}$ extends continuously by $\tilde p^{-1}$ to $\tilde p(Y)$. The extension is a continuous bijection from\/ $\Sph$ onto the Hausdorff space $\bd N$, hence a homeomorphism, and $\widetilde P$ extends continuously by $\tilde p$ to $Y$. The same holds for $P=p\,e_Y^{-1}$ and $p$ by~\eqref{jw:eq:close}. Let $H=\tilde p\,p^{-1}$; it is qc and conformal on $p(Y)$. Let $\widetilde H=\widetilde PP^{-1}$ on $\Sph\setminus p(Y)$ and $\widetilde H=H$ on $p(Y)$. This is a homeomorphism of\/ $\Sph$ that is conformal on $\Sph\setminus p(Y)$. By Corollary~\ref{jw:cor:twin} it is a M\"obius transformation, and $\tilde p(Y)=\widetilde H(p(Y))$. So the class of $p(Y)$ does not depend on the pair, nor on the choice of $e$. If $M$ is a M\"obius transformation, then $p\,M^{-1}$ is a correcting map of $M(Y)$ for the choice $M e M^{-1}$, so $\kappa([Y])$ depends only on $[Y]$.

\emph{(b), $\kappa$ is injective.} Let $\kappa([Y_1])=\kappa([Y_2])$, with correcting maps $p_1,p_2$. After composition of $p_2$ with a M\"obius transformation, $p_1(Y_1)=p_2(Y_2)$ as oriented curves. By Lemma~\ref{jw:lem:correct} the maps $P_k=p_k\,e_{Y_k}^{-1}$ satisfy the hypotheses of Lemma~\ref{jw:lem:key} with $C_0=C_1$. So $[Y_1]=[Y_2]$.

\emph{(b), $\kappa$ is onto.} Let $[C']\in\mathcal W(f)$, and let $w,J,Y,\psi$ be as in the proof of~(a), so that $[Y]\in\mathcal Y(f)$. Let $p$ be a correcting map of $Y$ and $P=p\,e_Y^{-1}$. Let $H=p\,w$; it is qc and conformal on $C'$, since $w$ is conformal on $C'$ and $p$ on $Y=w(C')$. Let $\widetilde H=PJ\psi^{-1}$ on $\Sph\setminus C'$ and $\widetilde H=H$ on $C'$. On $\Sph\setminus C'$ it is conformal, as a composition of conformal maps. If $\zeta\to\xi\in C'$ in $\Sph\setminus C'$, then $J\psi^{-1}(\zeta)\to w(\xi)$ by~\eqref{jw:eq:real}, and $P$ extends continuously by $p$ to $Y$, so $\widetilde H(\zeta)\to p\,w(\xi)=H(\xi)$. Hence $\widetilde H$ is a homeomorphism of\/ $\Sph$, by Corollary~\ref{jw:cor:twin} a M\"obius transformation, and $p(Y)=\widetilde H(C')$. So $\kappa([Y])=[C']$.

\emph{(c).} Let $f=\Phi_Y$ and let $p$ be a correcting map of $Y$. By~(b), $Y$ is determined by its gluing class up to M\"obius transformations if and only if $\mathcal W(f)$ has one element. Hu and Liu consider curves without orientation. By~\cite[Lemma~9.2]{HL26} the curves with the same welding as $C'=p(Y)$ are the images $F(C')$ under homeomorphisms $F$ of\/ $\Sph$ that are conformal on $\Sph\setminus C'$. With the orientation given by $F$, the curve $F(C')$ has the welding class of $C'$. So the map from $\mathcal W(f)$ to the classes of curves without orientation is onto the set considered in~\cite{HL26}, and at most two elements have the same image. If $C'$ is removable, all $F$ are M\"obius transformations, and $\mathcal W(f)$ has one element. If not, the set has more than one element by~\cite[Thm.~1.1]{HL26}. Therefore $\mathcal W(f)$ has one element if and only if $p(Y)$ is removable, and by~\cite[Lemma~2.3(c)]{TomE}, applied to $p$ and $p^{-1}$, if and only if $Y$ is removable. If $Y$ is not removable, $\mathcal W(f)$ has continuum many elements~\cite[Thm.~1.6]{HL26}, and so has $\mathcal Y(f)$ by~(b). M\"obius transformations are the orientation-preserving isometries of\/ $\HH^3$, so this is the claim.\qed

\begin{remark}\label{jw:rem:scope}
(a) The inverse of $\kappa$ is given by the realizations of~\cite[Thm.~35.1]{TomE}: the proof shows that $\kappa^{-1}([C'])$ is the class of $w(C')$ for every map $w$ as there, so this class does not depend on the choices.

(b) The general version for closed sets without interior points and hull boundaries of genus zero, with the metric $g^*$ near short geodesics and cusps, is not treated here.
\end{remark}

\section{Surfaces homeomorphic to the plane}\label{d:sec:disc}
In this section we prove Theorem~\ref{r:thm:type} and Corollary~\ref{r:cor:disc}. The conformal structure of a surface of curvature at least $-1$ is that of isothermal coordinates: the metric is $e^\sigma|dz|$, the distance of two points is at most $\int e^\sigma|dz|$ along any arc of a circle or a line, and the area is $e^{2\sigma}dx\,dy$, which is locally finite~\cite{Res93}. By Fubini's theorem $\int e^\sigma|dz|$ is finite on compact parts of almost every circle about $0$ and almost every ray from $0$.

We use the ball model, with the Euclidean norm $|\cdot|$ and centre $0$. The Euclidean length element is $\lambda_0$ times the hyperbolic one, where $\lambda_a(x)=(1+\cosh d(a,x))^{-1}$ for $a\in\HH^3$. If $K$ is flat, areas on $\partial K$ count both sheets.

\begin{lemma}\label{d:lem:area}
Let $K\in\cC$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int_{\partial K}\lambda_a^2\,dA\le16\pi$ for every $a\in\HH^3$.
\item If $\xi\in\Sph$ and $0<\rho\le1$, the Euclidean area of $\partial K\cap\{|x-\xi|\le\rho\}$ is at most $1024\pi\rho^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $s>0$ let $S_s$ be the boundary of the closed $s$-neighbourhood of $K$. It is of class $C^{1,1}$ and has a shape operator $B\ge0$ almost everywhere. Let $\sG\colon S_s\to\Sph$ map $x$ to the end of the exterior normal ray at $x$. It is locally Lipschitz. It is injective: let $x_t,x'_t$ be the points at distance $t$ from $x,x'\in S_s$ on normal rays with the same end. There is $\tau$ with $d(x_t,x'_{t+\tau})\to0$ as $t\to\infty$, and $\tau=0$, because $x_t$ and $x'_t$ have the distance $s+t$ from $K$. The projection to the $s$-neighbourhood of $K$ maps $x_t,x'_t$ to $x,x'$ and does not increase distances, so $x=x'$. A Jacobi field along the ray with the initial value $e$ and the initial derivative $Be$ is $\cosh t\,e+\sinh t\,Be$, so for the visual metric seen from $x$ the vector $d\sG(e)$ has the length $|(1+B)e|\ge|e|$. The visual metric seen from $a$ is at $\sG(x)$ at least $e^{-d(a,x)}$ times the one seen from $x$, and $\lambda_a\le2e^{-d(a,\cdot)}$. Hence $\sG$ expands lengths for the metric of $S_s$ multiplied by $\lambda_a$ at least by the factor $\frac12$, and the area formula gives $\int_{S_s}\lambda_a^2\,dA\le4\cdot4\pi$. The nearest point map $S_s\to\partial K$ is onto, does not increase the lengths of curves and moves points by $s$. So $\int_{\partial K}\lambda_a^2\,dA\le16\pi e^{2s}$. Let $s\to0$.

(b) Let $a=(1-\rho)\xi$ and let $M$ be an isometry of the ball with $M(a)=0$. Then $\lambda_a=|M'|\lambda_0$ with
\[
 |M'(x)|=\frac{1-|a|^2}{|x-a|^2+(1-|a|^2)(1-|x|^2)} .
\]
If $|x-\xi|\le\rho$, the numerator is at least $\rho$, and the denominator is at most $(2\rho)^2+2\rho\cdot2\rho=8\rho^2$. Hence $\lambda_0\le8\rho\lambda_a$ there, and (b) follows from~(a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{r:thm:type}]
Let $X=\bi K$. The surface $\partial K$ has one end, so $X$ is nonempty and connected by Corollary~\ref{r:cor:ends}. Let $z$ be a conformal coordinate on $\partial K$ with values in $\C$ or in the unit disc, and let $x(z)\in\HH^3$ be the point of $\partial K$ with the coordinate $z$.

\emph{Let $X$ have more than one point.} Suppose that $\partial K$ is conformal to $\C$. Let $A$ be the image of $\{|z|\le1\}$ and $\gamma_t$ the image of $\{|z|=t\}$, $t>1$. We claim that the Euclidean length of $\gamma_t$ is at least a constant $c>0$, which may depend on $K$. The set $Q=\partial K\cup X$ is a sphere: if $K$ has interior points, this follows from the radial projection in the projective model, and if $K$ is flat, $Q$ is the double of the closed disc $K\cup X$. We give $Q$ the Euclidean metric in the first case and the metric induced by the Euclidean metric of the two sheets in the second. If the lengths of the curves $\gamma_t$ were not bounded from below, the diameters in $Q$ of a sequence of these curves would tend to $0$. By uniform continuity of a homeomorphism from $Q$ to $\Sph$ and of its inverse, one of the two components of $Q\setminus\gamma_t$ would then have a small diameter. But one component contains $A$ and the other one contains $X$. This proves the claim. By the Cauchy--Schwarz inequality
\[
 c^2\le2\pi t\int_0^{2\pi}\lambda_0^2e^{2\sigma}\,t\,d\theta\qquad\text{for almost every }t>1 .
\]
We divide by $t$, integrate over $1<t<T$, and get $c^2\log T\le32\pi^2$ from Lemma~\ref{d:lem:area}(a). This is false for large $T$.

\emph{Let $X=\{\xi\}$.} Suppose that $\partial K$ is conformal to the unit disc. For $0<\eps<\frac14$ let $\ell=\log(1/\eps)$, and let $f(\rho)$ be equal to $1$ for $\rho\le\eps^2$, to $\ell^{-1}\log(\eps/\rho)$ for $\eps^2\le\rho\le\eps$ and to $0$ for $\rho\ge\eps$. Put $u(z)=f(|x(z)-\xi|)$. The set $\{x\in\partial K:|x-\xi|\ge\eps^2\}$ is compact, since $\xi$ is the only limit point of $\partial K$ at infinity. So $u=1$ near the unit circle. For small $\eps$ we have $u=0$ for $|z|\le\frac12$. Let $g$ be the function that is $\lambda_0e^\sigma/(\ell|x(z)-\xi|)$ where $\eps^2\le|x(z)-\xi|\le\eps$, and $0$ elsewhere. On almost every ray $1\le\int_{1/2}^1g\,dr$, and so $\int_{1/2}^1g^2r\,dr\ge1/\log2$. Hence
\[
 \frac{2\pi}{\log2}\le\int g^2\,dx\,dy=\frac1{\ell^2}\int_{\partial K\cap\{\eps^2\le|x-\xi|\le\eps\}}\frac{dA_0}{|x-\xi|^2},
\]
where $A_0$ is the Euclidean area. On the part with $2^{-k-1}\eps\le|x-\xi|\le2^{-k}\eps$ the integrand is at most $4^{k+1}\eps^{-2}$, and by Lemma~\ref{d:lem:area}(b) the area is at most $1024\pi4^{-k}\eps^2$. At most $\ell/\log2+1$ values of $k$ occur, so the right side is at most $4096\pi(\ell/\log2+1)/\ell^2$. This tends to $0$ as $\eps\to0$, a contradiction.

By the uniformization theorem $\partial K$ is conformal either to $\C$ or to the disc.
\end{proof}

\begin{lemma}\label{d:lem:proper}
Let $\Sigma\subset\HH^3$ be the image of a proper $C^2$ isometric embedding of a smooth complete metric on the disc with curvature larger than $-1$. Then $\Sigma=\partial W$ for exactly one $W\in\cC$. If the set $\Lambda(\Sigma)\subset\Sph$ of limit points of $\Sigma$ is a round circle, then $\bi W$ is one of the two closed discs bounded by it. If $\Lambda(\Sigma)$ is a point, then $\bi W=\Lambda(\Sigma)$.
\end{lemma}
\begin{proof}
The complement of $\Sigma$ has two components, both with the boundary $\Sigma$. By the Gauss equation the second fundamental form is definite. Let $W$ be the closure of the component towards which $\Sigma$ curves. It is locally convex, closed and connected. Two of its points are joined by a shortest path in $W$, which is locally a geodesic of $\HH^3$, so $W$ is convex. The closure of the other component is not convex, and a flat set is excluded because the second fundamental form is definite.

A frontier point of $\bi W$ in $\Sph$ is a limit of points of $W$ and of points of $\HH^3\setminus W$, hence of points of $\partial W$. So $\fr\bi W\subset\Lambda(\Sigma)\subset\bi W$. If $\Lambda(\Sigma)$ is a point, $\bi W$ is this point, since it is not $\Sph$. Let $\Lambda(\Sigma)$ be the circle at infinity of a plane $P$. Each of the two open discs of $\Sph\setminus\bi P$ is contained in $\bi W$ or disjoint from it, and not both are contained in $\bi W$. Suppose that both are disjoint from $\bi W$. Then $P\subset W$. If $P$ contains a point of $\partial W$, then $P$ is a support plane there and $P\subset\partial W=\Sigma$, so $\Sigma=P$, which has curvature $-1$. If $P\cap\Sigma=\emptyset$, then $\Sigma$ lies on one side of $P$. The open half-space on the other side contains points of $W$ and no point of $\partial W$, so it is contained in $W$, and $\bi W$ contains a disc. Both cases are impossible.
\end{proof}
Conversely, if $\bi W$ is a closed round disc or a point and $\partial W$ is not compact, then $\Lambda(\partial W)$ is the boundary circle of the disc or the point, respectively. For a disc $\overline E$, a point of the open disc $E$ is not a limit of points of $\partial W$, because the hull of $\overline E$ is contained in $W$.

\begin{proof}[Proof of Corollary~\ref{r:cor:disc}]
By Theorem~\ref{r:thm:countable} there is exactly one $K\in\cC$ of circle type, up to isometries, such that $\partial K$ is isometric to $S$, and all isometries between the boundaries of such sets are induced. Since $S$ has one end, $\bi K$ is a point or a closed round disc by Corollary~\ref{r:cor:ends}, and Theorem~\ref{r:thm:type} decides which. This proves the first part.

Let the metric be smooth with curvature larger than $-1$. Then $K$ is not flat, and $\partial K$ is smooth by Pogorelov's regularity theorem~\cite[Ch.~V, Sec.~8, Thm.~1]{Pog73}. The isometry $S\to\partial K$ is smooth, and it is proper because $\partial K$ is closed. The limit points of $\partial K$ form a circle or a point as described after Lemma~\ref{d:lem:proper}. Let $f_1,f_2$ be two proper $C^2$ isometric embeddings with this property, and let $W_1,W_2$ be the sets of Lemma~\ref{d:lem:proper}. They are of circle type, and $f_2f_1^{-1}\colon\partial W_1\to\partial W_2$ is an isometry, so it is induced by an isometry of $\HH^3$.
\end{proof}
\begin{remark}
A complete embedded surface need not be proper, even if its curvature is larger than $-1$: in Fermi coordinates $(r,\varphi,t)$ about a geodesic, the surface $r=1+\eps\arctan\varphi$, $(\varphi,t)\in\R^2$, with small $\eps>0$ is complete and embedded and accumulates on two tubes. It is conformal to $\C$ and has two limit points at infinity, so Theorem~\ref{r:thm:type} does not extend to surfaces that are not proper. We do not know whether the uniqueness in Corollary~\ref{r:cor:disc} holds for embeddings that are complete but not proper.
\end{remark}

\subsection*{Acknowledgement}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.

\end{document}